\PassOptionsToPackage{hyphens}{url}
\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage[paper=a4paper,textwidth=155mm,textheight=231mm,centering]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{26,65,112}
\usepackage[unicode,colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Cuspidal Occurrence and Multiplicity of Unramified Langlands Parameters over Function Fields},pdfauthor={},pdfsubject={Integral Spectral Geometry, Paper 1}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{conjecture}{Conjecture}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Spec}{Spec}

\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\RHom}{RHom}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\IndCoh}{IndCoh}
\DeclareMathOperator{\Bun}{Bun}
\DeclareMathOperator{\LocSys}{LocSys}
\DeclareMathOperator{\Funct}{Funct}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\id}{id}
\newcommand{\F}{\mathbf F}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}

\newcommand{\Gm}{\mathbf G_m}
\newcommand{\Dcal}{\mathcal D}
\newcommand{\Hcal}{\mathcal H}

\newcommand{\Bcal}{\mathcal B}
\newcommand{\Sph}{\mathrm{sph}}
\newcommand{\cusp}{\mathrm{cusp}}
\newcommand{\geom}{\mathrm{geom}}

\newcommand{\cl}{\mathrm{cl}}

\newcommand{\frd}{\mathfrak d}
\newcommand{\frh}{\mathfrak h}
\newcommand{\frt}{\mathfrak t}
\newcommand{\frz}{\mathfrak z}
\newcommand{\frm}{\mathfrak m}

\newcommand{\frq}{\mathfrak q}

\newcommand{\wh}{\widehat}
\newcommand{\xto}[1]{\xrightarrow{#1}}

\newcommand{\bfdelta}{\boldsymbol\delta}
\newcommand{\bfgamma}{\boldsymbol\gamma}
\newcommand{\gmma}{\Gamma^{\IndCoh}}
\newcommand{\isom}{\simeq}

\newcommand{\ka}{\overline{\mathbf Q}_{\ell}}
\newcommand{\msp}{m_{\Sph}}
\newcommand{\RH}{\mathrm{R}\Gamma}
\newcommand{\llg}{\mathfrak{sl}_2}

\title[Integral Spectral Geometry I \enspace$\cdot$\enspace Cuspidal occurrence and multiplicity]
{Cuspidal Occurrence and Multiplicity\\
of Unramified Langlands Parameters\\
over Function Fields}
\author{}
\date{}

\newcommand{\contentsgroup}[1]{%
  \addtocontents{toc}{\protect\par\protect\addvspace{.55em}%
    \protect\noindent\protect\textit{#1}\protect\par\protect\nobreak}}

\begin{document}
\raggedbottom

\begin{abstract}
Given an unramified Langlands parameter on a smooth projective
curve over a finite field, we compute its cuspidal multiplicity
without assuming automorphic occurrence. For split connected
reductive groups at hyperspecial level and fixed central character
under the full-support arithmetic trace hypotheses, the joint
generalized eigenspace for excursions is zero or a single eigenline.
It is a line precisely when the parameter admits a pure elliptic
Arthur enhancement and the raising kernels along the boundary
divisors of the open orbit have vanishing central \(L\)-values.
We derive this test from the dualizing complex of the derived
arithmetic fixed point by reducing occurrence to divisibility
between two determinants.

We also classify the degrees of constant-field extensions over
which an occurring parameter remains cuspidal. The possible
sets are exactly \(\{n\ge1:\ker(w^n-1\mid A)=0\}\), where \(w\)
is a Weyl element preserving a root flat \(A\) and acting on it
without nonzero fixed vectors. For each group, finite-image
tempered parameters on a single curve realize all these sets.
We determine the sharp minimum densities by dual type and the
sharp testing bound in every rank. In type \(E_8\) a genus-one
cusp survives precisely when \(30\nmid n\).
\end{abstract}
\maketitle

\begin{quotation}
\small\noindent
AI use: This paper was written by GPT-6.3 Astra through interactive prompting by Roelof van Dijk. All mathematical novelty should be attributed to the LLM.
\end{quotation}

\section{Introduction}

Let \(X/\F_q\) be a smooth projective geometrically connected curve
and \(G/\F_q\) split connected reductive under the four hypotheses
of Section~\ref{sec:geoinput}. Write \(D=\wh G\) over \(k=\ka\),
\(\ell\nmid q\). Fix a compatible unramified central character.
Given a continuous semisimple parameter \(\sigma:\pi_1(X)\to D(k)\),
let \(C_\sigma\) be its joint generalized eigenspace for excursions
on everywhere hyperspecial cuspidal functions.

A pure elliptic enhancement consists of a pure weight-zero
semisimple arithmetic parameter \(\rho\) and an algebraic
\(\phi:\SL_2\to D\) commuting with it, with common centralizer
finite modulo \(Z(D)^\circ\), such that
\[
 \sigma(\gamma)=\rho(\gamma)
  \phi\!\left(\operatorname{diag}
       (q^{\deg\gamma/2},q^{-\deg\gamma/2})\right).
\]
We use the central normalization of Section~\ref{sec:centralcharacter}.
Write \(\frd_i\) for the diagonal weight spaces of
\(\frd=\Lie D_{\rm der}\) with Weil action through \(\rho\).
Put \(Z=Z_D(\sigma)/Z(D)^\circ\). In \(E=(\frd_2)^\rho\)
there is an open \(Z^\circ\)-orbit. For each irreducible divisor
\(D_0\) in its complement choose \(e_0\) in the dense orbit of
\(D_0\) and put \(K_{D_0}=\ker([e_0,-]:\frd_{-1}\to\frd_1)\).

\begin{theorem}[Occurrence]\label{thm:reverse}
The space \(C_\sigma\) is a single eigenline if and only if
\(\sigma\) admits a pure elliptic enhancement and
\[
                  L(X,K_{D_0},1/2)=0
                   \quad\text{for every boundary divisor }D_0 .
\]
In every other case \(C_\sigma=0\). The enhancement, when it
exists, is unique up to \(Z^\circ\)-conjugacy.
\end{theorem}

The condition is empty when there are no boundary divisors.
Section~\ref{sec:arth} constructs the enhancement from the
parameter. Section~\ref{sec:centralvalues} proves the test.

The forward problem starts with a cusp. Raskin
\cite[Theorem~C]{Raskin} announces ellipticity in the unramified
case, and the construction of \cite[Theorem~1.2]{Enhance}
gives pure enhancements including inertia at full finite level.
In the reverse direction, even a pure elliptic enhancement can
give zero cuspidal multiplicity. The distinction matters when
\(Z\) has positive dimension.

We take centralizers modulo \(Z(D)^\circ\) in the occurrence
formulas and use the derived Lie algebra for adjoint cohomology.
Purity is understood after a central degree twist making the
abelian parameter finite. For semisimple groups these conventions
change nothing.

\subsection{Two outcomes for the same Arthur string lengths}\label{sec:opening}
For split \(\mathrm{SO}_5\) take an irreducible rank-two system
\(\tau\) of determinant one. With \(\chi(F)=q^{-1/2}\) constant,
the parameter
\[
  \sigma=\chi\oplus\tau\oplus\chi^{-1}:\pi_1(X)\longrightarrow
               \mathrm{Sp}_4(k)
\]
has centralizer \(\Gm\times\mu_2\). Its enhancement has a
length-two string on the trivial Weil system and the
length-one string \(\tau\).
The only boundary test is \(L(X,\tau,1/2)=0\).
Here are two examples over \(\F_5\).

\emph{One cusp.}
Let \(B:x^6+y^6+z^6=0\) and take its genus-four quotient \(X\)
by the free action
\([x:y:z]\mapsto[\epsilon x:\epsilon^{-1}y:z]\), \(\epsilon^3=1\).
Twist the trace-zero summand of the permutation system of
\(B\to X\) by the constant character with geometric Frobenius
value \(i\), \(i^2=-1\), to obtain \(\tau\).
The count \(\#B(\F_{25})=126\) gives \(F^2=-5\,\id\) on
\(H^1(B_{\bar{\F}_5},k)\). The twist reverses this sign,
leaving six fixed directions after normalization by \(\chi\).
Thus the central value vanishes and \(C_\sigma\) is a line
(Section~\ref{sec:sextic}).

\emph{One residue.}
On \(y^2=x^3+1\) quotient by the order-three subgroup on which
Frobenius acts by \(-1\). The same trace-zero construction and
twist give \(\tau\) on a genus-one curve. Its geometric characters
are nontrivial, so all their cohomology vanishes and
\(L(X,\tau,s)=1\). Here \(C_\sigma=0\). The ordinary discrete
line is an Eisenstein residue (Example~\ref{ex:genusonecover}).

The two discrete multiplicities agree. The boundary test
distinguishes their cuspidal contributions.

\paragraph{Other dual groups.} Assume ellipticity. Write
\(S_j=\Sym^{j-1}k^2\). The exceptional contact row concerns
only the highest long root.
\[
\begin{array}{ll}
 \text{Dual group or enhancement}&\text{Condition for occurrence}\\ \hline
 \mathrm{PGL}_n & \phi=1\\
 \mathrm{Sp},\ \mathrm{SO} &
  \text{each }R\boxtimes S_j,\ j>1,\text{ has a predecessor }
       T\boxtimes S_{j-1}\\[-2pt]
 &\text{with }L(X,R\otimes T,1/2)=0\\
 G_2\text{ long, short} &
 L(X,\Sym^3\rho,1/2)=0,\quad L(X,\rho,1/2)=0
       \text{ respectively}\\
 F_4,E_6,E_7,E_8\text{ contact}&
 L(X,V_{\rm H}\circ\rho,1/2)=0,\quad
      \dim V_{\rm H}=14,20,32,56
\end{array}
\]

The symbols \(\rho\) in the exceptional rows denote the pure
factor in the corresponding root centralizer. For the precise
hypotheses see Theorem~\ref{thm:strings},
Corollary~\ref{cor:longroot} and Theorem~\ref{thm:g2}.

\subsection{Two determinants from adjoint cohomology}

Write \(\msp(\sigma)=\dim_k C_\sigma\) and \(l=\rk Z^\circ\).
Put \(H^j=H^j(X_{\overline{\F}_q},\Ad\sigma)\). For geometric
Frobenius \(F\) write
\[
  U=(H^1)^F,\qquad W_1=(H^1)_F,\qquad W_2=(H^2)^F,\qquad N=(H^2)_F.
\]
Superscripts and subscripts mean fixed vectors and coinvariants.
Set \(r=\dim U\), \(s=\dim N\), \(d=\dim Z\) and
\(\frz=\Lie Z\). The distinction between \(d\) and \(l\) is
essential for nonabelian centralizers.

Define \(E=N^\vee\) even before testing for an enhancement.
Corollary~\ref{cor:roots} identifies it with the space above
when an enhancement exists. For \(e\in E\) the infinitesimal action and
the geometric cup bracket give
\[
  L_e:\frz\longrightarrow E,\quad x\longmapsto x\cdot e,
  \qquad
  \beta_e:W_1\longrightarrow U^\vee,\quad
  \beta_e(w)(u)=\langle e,[u,\widetilde w]_{\rm cup}\rangle .
\]
Here \(\widetilde w\) represents the coinvariant \(w\).
Both matrices have entries linear in \(e\).
Write \(k[E]_i\) for homogeneous polynomials of degree \(i\),
taken to be zero for \(i\notin\Z_{\ge0}\).

\begin{theorem}[Cuspidal multiplicity]\label{thm:det}
Under the hypotheses of Section~\ref{sec:inputs}, every
simultaneous generalized cuspidal block is zero or a single
eigenline. One has \(s\le d\), and occurrence requires \(s=d\).
This equality is equivalent to existence of a pure elliptic
Arthur enhancement of \(\sigma\), unique up to \(Z^\circ\)-conjugacy.

When \(s=d\), put \(J(e)=\det L_e\) and
\(\Delta(e)=\det\beta_e\) in any bases. Both are nonzero polynomials,
with empty determinants equal to one. Then
\begin{equation}\label{eq:introdet}
 \boxed{\quad C_\sigma\isom
       \big(\det U^\vee\otimes J\,k[E]_{r/2-d}\big)^Z .\quad}
\end{equation}
The polynomial \(\Delta\) is a square in \(k[E]\).
The multiplicity is one exactly when \(J\mid\sqrt{\Delta}\).
Each excursion then acts by evaluation at \(\sigma\).
\end{theorem}

Thus occurrence requires even \(r\ge2d\). For the sextic quotient
\(d=s=1\), and in a coordinate \(e\) we have \(J=e\) and
\(\Delta=e^6\) up to constants. The quotient \(\sqrt{\Delta}/J=e^2\)
accounts for the surviving column of the two matrices in
Section~\ref{sec:sextic}.

\subsection{Proof of occurrence in outline}
We give the steps in the order in which the hypotheses enter.

\emph{Isolate the parameter.}
The excursion-equivariant arithmetic trace theorem and full support
identify compactly supported functions with dualizing sections on
the derived arithmetic stack \(Y\) (Section~\ref{sec:inputs}).
At one closed point a spherical operator has a unique extreme
translation on every proper Levi. Its locally finite vectors are
cuspidal. Simultaneous evaluations then isolate the chosen label.
Sections~\ref{sec:kernel}--\ref{sec:bound} implement these two
steps by derived equations on \(Y\). The Weyl coinvariant bound
permits powers in the second step, so no reducedness assumption
enters the calculation.

\emph{Compute the part supported at the parameter.}
In Section~\ref{sec:local} the matching variables \(x\) vary
the arithmetic identification of the geometric system with its
Frobenius pullback. Proposition~\ref{prop:localtorsion} identifies
\(C_\sigma\) with the torsion supported at the origin of the
matching quotient. Theorem~\ref{thm:matrix} computes it from two
finite matrices, retaining the actual Frobenius Jordan blocks.
In one resonant direction the line is dual, up to the determinant
of the matching equation, to the primitive middle cohomology of
a smooth quadric (Theorem~\ref{thm:primitivequadric}).

\emph{Read off the enhancement and the line.}
Filter the dualizing complex by geometric deformation degree.
The first differential gives the incidence equation \([x,e]=0\).
Support over the origin forces an orbit with nilpotent Lie
stabilizer. Completing \(e\) to a triple makes that stabilizer
zero and constructs the enhancement (Section~\ref{sec:arth}).
The torsion of the incidence ring contributes \(J\). Contraction
by \(\beta_e\) leaves exactly \eqref{eq:introdet}. In particular
only the linearized matching and the mixed cup obstruction enter
this last calculation (Proposition~\ref{prop:weak}).

\emph{Test the boundary.}
The open orbit determines the possible invariant polynomial up
to scale. Triviality of the symplectic root number makes it a
square root of \(\Delta\). Its divisibility by \(J\) is exactly
the central-zero condition of Theorem~\ref{thm:reverse}.
This also removes the powers from the arithmetic fibre
(Corollary~\ref{cor:allstrict}).

\subsection{From simultaneous labels to ordinary types}
We will use four multiplicities. Only the third row requires
the additional announced comparison of Section~\ref{sec:graded}.
\[
\begin{array}{lll}
 \text{Space}&\text{Data held fixed}&\text{What is counted}\\ \hline
 C_\sigma&\text{simultaneous label}&\text{generalized cuspidal vectors}\\
 C[t]&\text{all local Satake classes }t&\text{all matching cuspidal lines}\\
 \text{Arthur-graded}&\text{elliptic enhancement}&\text{graded contribution}\\
 \text{discrete}&t&\text{cusps and residues}
\end{array}
\]

For the classical groups a string \(R\boxtimes S_j\), \(j>1\),
needs a predecessor as in the table above. Removing the shortest
of four consecutive lengths on the genus-\(19\) curve in
Section~\ref{sec:nonab} preserves ellipticity and destroys
cuspidality. For split symplectic groups, odd special orthogonal
groups and \(G_2\), standard traces away from any finite set
determine a spherical cuspidal line (Corollary~\ref{cor:strong}).
For split \(\mathrm{SO}_8\) two lines can agree at every place.
For split \(\SL_n\) the ordinary multiplicity is unbounded even
in genus one. Paper II \cite{ISGII} studies the simultaneous
operators that distinguish these labels.

The actual discrete space includes residues. For split symplectic
and odd special orthogonal groups Theorem~\ref{thm:height}
proves the following formula through string length two and
determines the inducing blocks from the failed boundary tests.

\begin{conjecture}[Spherical discrete multiplicity]\label{conj:discrete}
For split \(\mathrm{Sp}_{2N}\) and \(\mathrm{SO}_{2N+1}\)
over the function field of \(X\), every pure elliptic
Arthur enhancement unramified everywhere contributes exactly
one hyperspecial discrete line. More precisely, for the
ordinary spherical type \(t\) of its diagonal specialization,
\[
                 m_{\rm cusp}(t)+m_{\rm res}(t)=1
\]
for arbitrary string lengths.
\end{conjecture}

For longer strings the missing calculation is the rank of the
simultaneous residues where several polar hyperplanes meet zeros
of intertwining factors. The graded line obtained under the
additional comparison in Section~\ref{sec:graded} does not give
this rank. The discrete calculations in
Sections~\ref{sec:residual}--\ref{sec:supports} are independent
of that comparison. They include all maximal-Levi spherical
residues for split \(G_2\) and the contact parabolics through \(E_8\).

\subsection{Persistence on finite covers}

For a connected finite \'etale Galois cover,
Theorem~\ref{thm:fixedboundary} tests the pulled-back systems
on the original boundary divisors, even when the raising space
grows. The proof uses optimal instability to descend a relative invariant. For symplectic and special orthogonal dual groups
we can remove both restrictions on the cover. On any finite
separable cover an occurring label survives exactly when its
enhancement stays elliptic (Theorem~\ref{thm:sepclassical}).
The key is a cohomology injection for \emph{each} constituent
of a pulled-back system. For the two non-tempered \(G_2\)
families even the full discrete space vanishes on loss of
ellipticity (Theorem~\ref{thm:sepg2}).

\newpage
\subsection{Classification in the constant-field tower}
Put \(m_n=\msp(\sigma|_{\Pi_n})\),
where \(\Pi_n\) consists of the arguments of degree divisible
by \(n\). Assume \(m_1=1\). Let \(V_D\) be the rational
cocharacter space of a maximal torus of \(D\) modulo the
connected centre, and let \(W_D\) act on \(V_D\).
A root flat is an intersection of root hyperplanes, including
the empty intersection \(V_D\) and the zero flat.

\begin{theorem}[Classification of survival in the tower]\label{thm:allpatterns}
For fixed split \(G\), as the curve, finite field and initially
occurring label vary, the possible sequences are exactly
\[
  \boxed{\quad m_n=\mathbf1_{\,\ker(w^n-1\mid A)=0},\quad n\ge1,\quad}
\]
where \(A\) is a root flat, \(w\in W_D\) preserves \(A\),
and \(w|_A\) has no nonzero fixed vector. In each admissible
characteristic one curve realizes all these sequences by
finite-image tempered parameters.

For an irreducible dual root system the sharp minimum natural
density of degrees with \(m_n=1\) is given by the table.
Every minimum is attained in genus one.
\[
\begin{array}{c|c}
 \text{Dual type}&\text{Minimum density}\\ \hline
 A_{m-1}&\varphi(m)/m\\
 B_s,\ C_s,\ D_s,\ G_2,\ F_4&1/2\\
 E_6,\ E_7,\ E_8&1/3
\end{array}
\]
\end{theorem}

Section~\ref{sec:classification} proves the theorem and gives
the product rule. The minimization for a product takes account
of coincidences between the primes excluded by different
factors. For symplectic and special orthogonal duals loss occurs at
multiples of one power of two if it occurs at all
(Theorem~\ref{thm:dyadic}). In contrast a tempered \(E_8\)
cusp in genus one has \(m_n=\mathbf1_{30\nmid n}\).
It survives every degree with at most two distinct prime
factors. Through semisimple rank eight the first thirty
values always determine the entire sequence, and twenty-nine
do not suffice. In general let \(B(R)\) be the least length of an
initial interval that determines all the values in semisimple
rank at most \(R\). Theorem~\ref{thm:sharpwindows} gives
\[
\begin{array}{c|ccccc}
 R & 1 & 2\text{--}3 & 4\text{--}7 & 8\text{--}15 & R\ge16\\ \hline
 B(R)&2&6&12&30&2^{1+\lfloor\log_2 R\rfloor}.
\end{array}
\]
The bound is sharp even for deciding whether the label
survives forever. The examples witnessing sharpness and
the labels persisting forever can be taken on the same curve.

There is a separate question about pairs of surviving labels.
How many simultaneous arguments distinguish them? Paper II
\cite[Corollary~8.2]{ISGII} combines the realization here with
the orthogonal orientation construction. On a product group
any of the survival sets in Theorem~\ref{thm:allpatterns}
can accompany any prescribed separating arity \(r\ge2\),
with the same geometric tuple working at every surviving degree.

\clearpage
\tableofcontents

\contentsgroup{From the arithmetic trace to the occurrence criterion}

\section{Arithmetic parameters and ambient trace}\label{sec:inputs}

\subsection{Groups, Frobenius and coefficients}
We use geometric Frobenius. The degree map of the Weil group
\[
  1\longrightarrow\pi_1(X_{\overline{\F}_q})
    \longrightarrow\Pi\xto{\deg}\Z\longrightarrow1
\]
sends a lift of geometric Frobenius on the constants to \(1\).
Thus the eigenvalue on \(k(-1)\) is \(q\). A parameter is a continuous
homomorphism into \(D(k)\) with reductive Zariski closure, taken up to
\(D(k)\)-conjugacy. We use continuous arithmetic parameters defined over
finite extensions of \(\Q_\ell\), restricted to \(\Pi\). The arithmetic
fixed stack also allows Weil matchings. All equations below are evaluations
on Weil arguments. We fix a square root of \(q\) and use normalized
Satake throughout, so evaluation of the character of \(V\) at
\(\sigma(F_u)\) is the corresponding Hecke eigenvalue.

A choice of geometric base point fixes the groups in these expressions.
Changing it transports all arguments simultaneously. By smooth proper
lifting of a curve and specialization of the geometric fundamental group
\cite[Expos\'e~X]{SGA1}, one may take \(b\le 2g+1\) if \(X\) has genus
\(g\). Indeed the geometric group is a quotient of the profinite
fundamental group of a compact Riemann surface of genus \(g\), and we
adjoin a degree-one lift.

Write
\[
  \Hcal=\Funct_c(\Bun_G(\F_q),k),\qquad C=\Hcal_{\cusp}.
\]
Functions are on isomorphism classes. We use the usual integration
pairing, with the reciprocal automorphism weights. Equivalently these
are everywhere hyperspecial automorphic functions. The local torsors
extend over the integer rings and the global kernel of localization is
trivial here. For the latter assertion, use the simply connected cover,
the Hasse principle for simply connected groups over function fields
and the Brauer local-global injection for the split multiplicative
kernel. For a split reductive group one may use the central cover by
the simply connected derived cover times the split central
torus, using Hilbert 90 for the latter. At this stage
\(\Hcal\) has compact support before any central quotient.
From Section~\ref{sec:kernel} on, \(\Hcal,C\) denote their
central specializations when required.

For a finite set of arguments \(\bfgamma=(\gamma_i)_{i\in I}\) and
\(f\in k[D^I]^D\), write \(f_{\bfgamma}\) for its evaluation. In the
two-sided convention for excursions one adds an identity leg and uses
the function \(f((g_i g_0^{-1})_{i\in I})\). The algebra on \(C\)
generated by these operators is denoted by \(\Bcal\). For any candidate
\(\sigma\), \(C_\sigma\) is the joint generalized space for all the
values \(f(\sigma(\bfgamma))\), with the zero space allowed.
On a central lattice quotient the commuting operators admit
the decomposition by semisimple parameters of
\cite[Theorem~12.3]{VL}. We keep the full generalized spaces.
A spherical irreducible representation has one line of hyperspecial
invariants. Thus dimensions on the unit count multiplicities, with
the simultaneous label retained.

\subsection{Geometric input}\label{sec:geoinput}
Throughout we assume the following hypotheses on \(G_{\overline{\F}_q}\).
\begin{enumerate}
\item Its Lie algebra admits a nondegenerate invariant symmetric form
whose restriction to the Lie algebra centre of each Levi is nondegenerate.
\item Chevalley restriction on Lie algebra invariants is an isomorphism
for every Levi, including the group itself.
\item The scheme-theoretic centralizer of every semisimple Lie algebra
element is a Levi.
\item Over every extension of the geometric ground field, each nilpotent
Lie algebra element belongs to the Lie algebra of the unipotent radical
of a parabolic defined over the extension.
\end{enumerate}
These are the common hypotheses and the finite-field regime of
\cite[Hypotheses~1.1 and 1.2]{Full}. They refer to the group in
characteristic \(p=\operatorname{char}\F_q\). The dual group \(D\) used
for the invariant calculations is over the characteristic-zero field \(k\).
Call a characteristic satisfying these hypotheses \emph{admissible}.
Appendix~\ref{sec:checks} gives the following sufficient ranges.
\[
\begin{array}{lll}
 G & \text{sufficient condition}&\text{verification}\\ \hline
 \mathrm{SO}_{2n+1}&p\text{ odd},\ p>n&\text{Appendix~\ref{sec:grouphyp}}\\
 G_2&p>3&\text{Appendix~\ref{sec:g2hyp}}\\
 \text{fixed split root datum}&p\text{ sufficiently large}&
 \text{Appendix~\ref{sec:spread}}
\end{array}
\]

Let \(\mathscr L=\LocSys_D^{\rm restr}(X_{\overline{\F}_q})\) and set
\[
  Y=\mathscr L\times^{\mathbf R}_{\mathscr L\times\mathscr L}\mathscr L,
  \qquad\text{with maps }\Delta,\ (\id,\operatorname{Frob}).
\]
In particular a matching with the Frobenius transform is part of the
point. For a derived stack \(S\) of the kind used below let
\(\Dcal(S)=\gmma(S,\omega_S)\), in the convention of
\cite[\S24.6]{AG}. Equivalently take ordinary global sections of the
quasi-coherent image of its ind-coherent dualizing object.

Our input is the following excursion-equivariant comparison.
\begin{equation}\label{eq:trace}
        \Dcal(Y)\ \isom\ \Hcal[0].
\end{equation}
Gaitsgory--Raskin \cite[Theorem~0.2.2 and Corollary~1.5.6]{GR}
give the comparison on the union of components selected by their
geometric equivalence. The comparison intertwines the excursion
operators and in particular the spherical Hecke operators. The
full-support theorem \cite[Theorem~1.4 and Corollary~8.2]{Full}
identifies that union with the whole stack, with the same Frobenius.
This is how the equivariance in \eqref{eq:trace} is used here. On full
functions we use the extension of the excursion action described in
\cite[\S3.4]{Trace}. Its restriction to \(C\) is the action above.
All comparisons in the paper are over \(k\). The results can also be
read with the equivariant comparison \eqref{eq:trace} as a single
hypothesis in place of its geometric proof.

We recall three structural facts about \(Y\) to specify the details
of this input.
\begin{enumerate}
\item On the summand coming from a Frobenius-stable geometric component,
rigidification at the base point gives a derived affine chart. The
summand is its quotient by \(D\), locally almost of finite type
\cite[Theorem~24.1.4 and \S25.1, especially (25.2)]{AG}.
In particular the classical ring of the chart is of finite type.
\item The classical invariant functions on the arithmetic chart are
obtained from the discrete Weil excursion algebra
\cite[\S24.2.4]{AG}. The orbit of a semisimple point is closed, and
two points of the same affine quotient have isomorphic semisimplifications
\cite[Theorem~4.6.5 and \S24.2]{AG}. In particular the quotient fibre of
a semisimple parameter contains just one closed orbit.
\item The tangent complex at \(\sigma\) is
\begin{equation}\label{eq:tangent}
       \mathbb T_{Y,\sigma}=
       \operatorname{fib}\!\left(F-1:
       \RH(X_{\overline{\F}_q},\Ad\sigma)
                   \longrightarrow \RH(X_{\overline{\F}_q},\Ad\sigma)\right)[1].
\end{equation}
We use the cohomological convention in which this has amplitude
\([-1,2]\). This is the fixed-point tangent calculation of
\cite[\S24.5]{AG}. In particular the derived stack can have unbounded
structure sheaf in negative degrees.
\end{enumerate}
On an affine chart modulo \(D\), taking global sections of a
quasi-coherent complex amounts to taking the invariants of its module
of sections on the chart. This is exact on rational \(D\)-modules.
We will use the statement degree by degree.

\subsection{Relation to the forward problem}

Raskin \cite[Theorem~C]{Raskin} announces the unramified
enhancement theorem with irreducibility of the Arthur parameter.
At full finite level, the orbit decomposition of
\cite[Theorems~1.1 and 5.1]{Decomp} and the global construction
of \cite[Theorem~1.2]{Enhance} start with an occurring cuspidal
character. The latter constructs a pure commuting pair whose
diagonal specialization recovers the original global parameter,
including inertia at the level points. That finite-level result
does not require ellipticity in its conclusion.

Here the proposed label is fixed before any automorphic
constituent is chosen. We compute its actual cuspidal block,
including the zero case, using \eqref{eq:trace}. Our calculation
concerns cuspidal functions at hyperspecial level. The discrete
spectrum including residual representations poses a different
multiplicity question. For the relation with the graded trace
and its line of signs, see \cite[\S\S4.6 and 5.1.3]{Raskin}.

For the geometric deformation model, Frobenius-equivariant
quadraticity with the moment map and the actual Frobenius
operators is already established in \cite[Lemma~3.3 and
Theorem~3.4]{Filtration}. In Section~\ref{sec:quad} we give the
local coordinates we need and compute the derived arithmetic
equalizer. Its degree \(-2\) term and the support of the
dualizing module enter the reverse occurrence calculation.

\subsection{Comparison with the irreducible case}
For semisimple \(G\) and a Weil-irreducible parameter,
the arithmetic component is the
classifying stack of its finite automorphism group by
\cite[Theorem~24.1.6]{AG}. Its dualizing sections give a line.
The resulting occurrence follows from \cite[Corollary~1.5.8 and
Remark~1.5.9]{GR} and full support. The elliptic decomposition of
V.~Lafforgue--Zhu \cite[Theorem~1.1 and Remarks~1.4--1.5]{VLZ}
also gives strict eigenspaces on its elliptic locus. Our use of the
derived fibre concerns the whole generalized space, particularly
when \(Z^\circ\) has positive dimension. For the structure
of the abstract excursion algebra see \cite{GLiR}. The reducedness
assertion here concerns its image on the cusp space, since a
quotient of a reduced ring need not be reduced.

\section{Dualizing sections and cuspidal kernel}\label{sec:kernel}

\subsection{The arithmetic fibre}\label{sec:arithfibre}
We now specify the derived fibre whose dualizing sections recover \(C_\sigma\). The two sets of
equations play different roles. A spherical condition forces
cuspidality, and simultaneous evaluations select one label
among the cusps with those spherical values.

Choose a tuple \(\bfdelta=(\delta_1,\ldots,\delta_b)\) generating
a dense subgroup of the Weil group \(\Pi\) of the curve. Choose
algebra generators \(f_1,\ldots,f_m\) of \(k[D^b]^D\) for
simultaneous conjugation, and \(a_i\) of \(k[D]^D\). Fix any closed
point \(u\). Write \(a_{i,u}\) and \(f_{j,\bfdelta}\) for the
universal evaluations. For \(n\ge1\) define \(Y_{\sigma,n}^*\)
as the derived zero locus of
\begin{equation}\label{eq:firstfibre}
 a_{i,u}-a_i(\sigma(F_u)),\qquad
 \big(f_{j,\bfdelta}-f_j(\sigma(\bfdelta))\big)^n.
\end{equation}

\begin{theorem}[Arithmetic fibre]\label{thm:main}
For each \(n\ge1\) there is a canonical identification of excursion modules
\[
             C_\sigma\ \isom\
                   H^0\gmma(Y_{\sigma,n}^*,\omega_{Y_{\sigma,n}^*}).
\]
For reductive \(G\) the sections on the right are taken
after the central tensor specialization of
Proposition~\ref{prop:centre}. The counit identifies the
images for all choices in
\eqref{eq:firstfibre}. Over \(k(t)\), a single equation suffices
to recover \(C_\sigma\otimes_k k(t)\). In both constructions
first powers suffice for every group in the theorem.
\end{theorem}

We first prove this for \(n\ge1+|\Phi_D^+|\)
in Section~\ref{sec:bound}. The occurrence calculation in
Section~\ref{sec:det} then gives the assertion for every \(n\).

\subsection{Fixing the central character}\label{sec:centralcharacter}

We give the reduction for a split connected reductive group.
Write \(T_c=Z(D)^\circ\), \(D_a=D/D_{\rm der}\), and
\[
  Z^{\rm abs}=Z_D(\sigma),\qquad Z=Z^{\rm abs}/T_c,\qquad
  \frd_{\rm rel}=\Lie D_{\rm der}.
\]
In the occurrence and determinant formulas use \(Z\), its rank
and dimension, and the adjoint cochains on \(\frd_{\rm rel}\).
A fixed unramified central character is read with the translation
convention of normalized Satake. On the central cocharacter
\(z\) at \(v\) it must have value \(z^\vee(\sigma(F_v))\),
where \(z^\vee\) is the corresponding character of \(D_a\).
These translations generate the unramified central action:
the valuation of a central local point lies in the central
cocharacter lattice, and its unit part acts trivially.
Incompatibility gives zero.

\begin{proposition}[Central specialization]\label{prop:centre}
Choose a full central degree lattice \(\Lambda\) and its
character \(\omega\) compatible with the candidate. Put
\(A_c=k[\Lambda]\). The appropriate trace for
\eqref{eq:hom}--\eqref{eq:kernel} is
\[
        \Dcal_\omega(Y)=
          k_\omega\otimes^{\mathbf L}_{A_c}\Dcal(Y).
\]
Its degree-zero cohomology is the space of functions
compactly supported modulo \(\Lambda\) with the prescribed
transformation law, and all other cohomology vanishes.
The same specialization on cusps gives the full cuspidal
kernel there. In the completed dualizing calculation the
operation removes precisely the smooth central matching
variables and their central automorphism factor.
\end{proposition}

\begin{proof}
\emph{Functions and constant terms.}
One may take translations \(z_i(\varpi_v)\) for a basis of
central cocharacters at a single closed point. Their degrees
generate a sublattice of finite index in
\(X_*(G/G_{\rm der})\), since the map from the connected
central torus to the abelianization is an isogeny. More
generally take a lattice mapping injectively with finite
index to this degree group. Grade the entire constant-term
diagram by abelian degree, measuring a Levi bundle by its
induced \(G\)-bundle. Central translations identify all rows
above a given coset. A function of finite support has finitely
many degrees, and the same is true of its constant terms
in this grading. We may therefore take the direct sum of
the corresponding target rows, retaining their one-sided
support conditions within each row. Choosing representatives
of the degree cosets writes the diagram as \(A_c\) tensored
with the diagram on those representatives. This proves
freeness, base change of kernels and the claimed description
by equivariant functions. The remaining central action modulo
the lattice is finite by finiteness of the degree-zero class
group. Its character projections are exact.

In Proposition~\ref{prop:extreme} take the rays orthogonal
to the split centre, possible over the rationals by projecting
off the central summand. This preserves strict positivity
on the radical roots. The highest-degree argument descends
unchanged since central translations have relative degree zero.
For finite dimensionality and spherical semisimplicity reduce
to trivial lattice character by twisting by a character of
abelian degree. Such an extension exists by finite index and
divisibility of \(k^\times\). Its values may be taken to be
\(\ell\)-adic units since they are roots of unit values of
the arithmetic candidate. Twisting rescales each homogeneous
Hecke correspondence and transports excursions by the
corresponding central degree twist, as follows on each weight
of the dual centre by additivity of modification degrees.
This gives the setting of \cite[Theorems~0.1 and 11.11]{VL}.
The twist can be chosen to make the abelian parameter finite:
its geometric part is finite by the determinant argument of
Lemma~\ref{lem:weights}, and the lattice equations then force
a power of every remaining degree character to have finite order.

\emph{Matching and duality.}
The comparison \eqref{eq:trace} is \(A_c\)-linear by central
Satake. On each side use the finite Koszul \emph{tensor}
complex for the central translations minus their values.
Only after this operation do we use the dual Koszul complex
for the prescribed eigenvalues. In particular at the centre
we take a quotient of a free translation module. Taking a
kernel there on compactly supported functions would give zero.

At the specified lift, the central isogeny
\[
                    D\longrightarrow D_{\rm ad}\times D_a
\]
identifies the rigidified formal chart with the product of
the two formal charts. Indeed its kernel is finite \'etale
in characteristic zero, so lifts with fixed reduction are
unique over nilpotent thickenings and preserve all product
identities. On derived square-zero layers the differential
identifies the adjoint cochains, splitting off the trivial
central complex with zero bracket. The full stabilizer of
the specified lift still acts. Replacing it by the centralizer
of the projected adjoint parameter could add components.

On the central complex the Frobenius absolute values on
geometric cohomology in degrees one and two are
\(q^{1/2}\) and \(q\). Thus the fixed-point differential
is invertible there. Degree zero leaves the formal matching
torus and the classifying stack of \(T_c\). The dualizing
complex on their product is a free matching line in degree
zero: the smooth shift and determinant cancel those of
the classifying stack by the isogeny \(T_c\to D_a\).
The central stabilizer acts trivially, and taking its
invariants is exact. In logarithmic matching coordinates
the central equations, up to units, are linear forms given
by the degrees of the lattice generators. Their matrix is
invertible over \(k\). Koszul tensor thus leaves the unit line
and the entire relative complex with its \(Z\)-action.

This computation commutes with the completion used below.
Indeed the central complex is finite free before tensoring,
so one may complete its finitely many terms and maps using
Lemma~\ref{lem:affineduality} and \eqref{eq:completionchain}.
Equivalently, on the full formal model the central parameter
ring is an independent power series factor with zero
differential. Its variables are a regular sequence on each
cochain term. The relative matching variables now range in
\(\Lie Z^{\rm abs}\cap\frd_{\rm rel}=\Lie Z\), using the
canonical Lie splitting. This proves the assertion.
\end{proof}

Accordingly for a positive-dimensional centre the right sides
of the fibre identities in Theorem~\ref{thm:main} use central
tensor specialization, which commutes with their finite dual
Koszul operations. The counit lands in the specialized trace.
Any further central character projection selects the same
compatible block, since the central translations are spherical
operators. In Sections~\ref{sec:germ}--\ref{sec:det} we write
\(Y\) for the ambient stack, using this specialization on its
dualizing sections, and use relative notation for its remaining
formal variables. The acting group on the rigidified atlas
before specialization is always the original \(D\).
In the enhancement argument use the central degree twist above
and undo it at the end. Purity before undoing the twist follows
from finiteness of the abelian image and ellipticity modulo
\(T_c\). Equivalently require weight zero on the adjoint
representation and the prescribed abelian character. The
grading is determined in \(D_{\rm ad}\) and lifts uniquely
as the diagonal of the integrated triple in \(D_{\rm der}\).
The comparison with the Arthur-graded trace in
Section~\ref{sec:graded} is stated for semisimple groups.

\begin{lemma}[Equations on the arithmetic stack]\label{lem:koszul}
In the following identities \(\Dcal\) includes tensor
specialization at \(\omega\) on both sides when a lattice
is present. Let \(b_1,\ldots,b_e\) be degree-zero functions
on \(Y\), and let
\(i:Y(\mathbf b)\to Y\) be their derived zero fibre. Then
\begin{align}
  \Dcal(Y(\mathbf b))
    &\isom \RHom_{k[t_1,\ldots,t_e]}(k,\Dcal(Y)),
                       \qquad t_j\longmapsto b_j ,                    \label{eq:hom}\\
 H^0\Dcal(Y(\mathbf b))
    &\isom\bigcap_{j=1}^e\ker(b_j:\Hcal\to\Hcal).                     \label{eq:kernel}
\end{align}
The second map to \(\Hcal\) is the one induced by the counit.
\end{lemma}

\begin{proof}
The morphism \(i\) is the base change of the origin in affine \(e\)-space.
Its algebra is the Koszul algebra on the \(b_j\), perfect over the
base. The identity \(i^!\omega_Y=\omega_{Y(\mathbf b)}\) expresses
the pushed-forward dualizing object by the action of the dual of this
Koszul complex on \(\omega_Y\). For one equation this is the fibre of
\(b:\omega_Y\to\omega_Y\). Indeed the pushforward forgets the module
over the Koszul algebra, and its right adjoint is coinduction by this
finite perfect algebra. The description is local and compatible with
descent. Iterating and taking ind-coherent global sections proves
\eqref{eq:hom}, since the complex of operations is finite. Under
\eqref{eq:trace} the dual Koszul complex starts in degree zero with
\(\Hcal\) and has initial differential \(v\mapsto (b_jv)_j\).
This gives \eqref{eq:kernel}. In particular, no regular-sequence
assumption on the \(b_j\) is needed.
\end{proof}

\subsection{One operator for all proper Levi subgroups}

Fix a split maximal torus \(T_0\) in \(G\), a positive system and a
positive-definite rational Weyl-invariant form \((\, ,\,)\) on
\(X_*(T_0)_\Q\). At the place \(u\) use the normalized Satake
isomorphism. The ring \(k[X_*(T_0)]^{W_G}\) is also \(k[D]^D\).

\begin{proposition}[Cuspidality test]\label{prop:extreme}
There is a Weyl-invariant Laurent polynomial, depending only on the
split root datum and the above choices, with associated spherical
operator \(H_u\) such that every nonzero \(P\in k[z]\) acts by
\(P(H_u)\) injectively on \(\Hcal/C\).
\end{proposition}

\begin{proof}
For each proper standard parabolic \(M V\), choose a rational ray
in \(X_*(Z_M^\circ)_\Q\) strictly positive on all the roots of \(V\).
Write \(\nu_M\) for its real unit vector. Take the union of the
Weyl orbits of these directions and their negatives. For a common
large real \(R_0\), replace each direction \(\nu\) by a lattice
point \(\lambda_\nu\) on the same ray with
\(\|\lambda_\nu-R_0\nu\|\) bounded independently of \(R_0\).
Use one choice per orbit under the Weyl group and sign, transported
to the other directions. This is well defined since a stabilizer of
a direction fixes its ray pointwise.

For any two distinct unit directions \(\nu,\nu'\) in the finite
set, \(1-(\nu,\nu')>0\). Thus for large enough \(R_0\) the unique
maximum of \((\nu_M,\lambda_\nu)\) occurs at \(\nu_M\), and the
unique minimum at \(-\nu_M\). Use each lattice point just once in
\[
                        h_{\rm ext}=\sum_\nu e^{\lambda_\nu}.
\]
Take \(H_u\) with this Satake transform. If there are no proper
parabolics the assertion is vacuous.

Under normalized constant term to \(M\), the same polynomial is
read in \(k[X_*(T_0)]^{W_M}\). Its extremal monomials are fixed
by \(W_M\) and are translations by central cocharacters of \(M\).
The central grading of the Levi Hecke algebra is preserved by Satake,
since the unipotent integration leaves every rational character of
\(M\) unchanged. Rescale the functional in the direction \(\nu_M\)
to give an integral grading. Choose the sign of the extremal monomial
that raises this degree. For \(P\) of positive degree \(d\), the
unique highest part of \(P(H_u)\) on the Levi is therefore translation
by \(d\) times the chosen extremal cocharacter, with nonzero scalar
coefficient. The highest degree of \(H_u\) is strictly positive,
so lower powers cannot contribute.

By \cite[Lemma~8.25 and Remark~8.26]{VL}, the constant term of a
compactly supported function is supported in a translate of the
cone spanned by the negatives of the projected coroots of \(V\).
Our functional is strictly negative on each of those generators.
Consequently a nonzero constant term has a highest nonzero degree.
The central translation is invertible on this row. All other terms
land strictly below its translated degree. Thus a nonzero constant
term stays nonzero under \(P(H_u)\). The assertion for constant
\(P\ne0\) is immediate. Intertwining of constant terms with the
Levi action gives the result.
\end{proof}

\begin{lemma}[One spherical place]\label{lem:place}
The kernel for the first list in \eqref{eq:firstfibre} is the finite
space of cuspidal functions with the prescribed spherical character
at \(u\). Every single-argument class operator on \(C\) is semisimple.
\end{lemma}

\begin{proof}
Every vector in this kernel is an eigenvector of \(H_u\), so its
image in the quotient is zero by Proposition~\ref{prop:extreme}.
More generally, any vector with finite-dimensional spherical orbit at
\(u\) is killed by a nonzero polynomial in \(H_u\) and is cuspidal.
This recovers the single-place criterion of
\cite[Proposition~8.23 and Lemmas~8.24--8.25]{VL}.

The cusp space is finite-dimensional. Its spherical operators
commute with their Hilbert adjoints, hence are simultaneously
diagonalizable after passage to complex coefficients. Their image
algebra in characteristic zero is therefore reduced.
At Frobenius arguments the class operator is the spherical
operator by \cite[Proposition~6.2 and Lemma~10.2]{VL}.
On the cusp space the excursion action is continuous for the
arithmetic fundamental group. Chebotarev and conjugation
invariance place every single-argument class operator in the same
finite-dimensional, hence closed, image algebra.
\end{proof}

\subsection{Separating simultaneous labels}
Write \(h_u\) for the universal evaluation of \(h_{\rm ext}\) at \(u\).
Fix \(n\ge1\). Use an indeterminate \(t\), and on the arithmetic stack with
coefficients extended to \(K=k(t)\) form
\begin{equation}\label{eq:one}
    L(t)=h_u+\sum_{j=1}^m t^j f_{j,\bfdelta},\qquad
    B_{\sigma,n}(t)=\big(L(t)-L(t)(\sigma)\big)^n.
\end{equation}
The powers of \(t\) keep the values of the different invariants
separate.

\begin{lemma}\label{lem:generic}
On \(\Hcal\otimes_k K\) the kernel of \(B_{\sigma,n}(t)\)
lies in \(C_\sigma\otimes_k K\). Equality holds if \(C_\sigma=0\)
or the \(n\)-th power of the maximal ideal of the excursion
image on \(C_\sigma\) is zero.
\end{lemma}

\begin{proof}
The excursion functions act on the quotient \(\Hcal/C\).
If \(L(t)-L(t)(\sigma)\) kills a nonzero vector there over \(K\),
clear denominators and write the resulting vector as a polynomial
in \(t\). Its lowest nonzero coefficient is killed by
\(H_u-h_u(\sigma)\), contradicting Proposition~\ref{prop:extreme}.
Thus every positive power is also injective on the quotient.

On the generalized block of \(\tau\ne\sigma\) the scalar polynomial
\(L(t)(\tau)-L(t)(\sigma)\) is nonzero. Indeed the tuples of the two
parameters have closed orbits since their generated subgroups have
reductive closure. Equality of the values of all \(f_j\) would give
one conjugation on the tuple, and hence by density and continuity on
all of \(\Pi\). A nonzero scalar in \(K\) plus a nilpotent is invertible.
On the prescribed block the difference belongs to the extended maximal
ideal. The stated power kills it under the indicated hypothesis.
\end{proof}

The remaining task for the single equation is a uniform bound on that
power. We give the proof on the parameter side. The argument also
identifies the completed ring used in the two matrices.

\section{Invariant germs of semisimple parameters}\label{sec:germ}

Let \(P_\sigma\subset D\) be the Zariski closure of the parameter and
write \(Z=Z_D(P_\sigma)/Z(D)^\circ\). These are reductive,
allowing components. We give the formulas for semisimple \(D\).
For reductive \(D\) apply Proposition~\ref{prop:centre}:
in the orbit, tangent and duality computations before central
specialization use the full Lie algebra and stabilizer, then
remove the two central factors as proved there. More precisely,
every assertion about a completed invariant ring or dualizing
module in these sections refers in this case to its central
fibre. A formula for the ambient formal stack restores the
independent matching torus and central automorphisms before
taking that fibre. The map to \(D_{\rm ad}\) is used only
on formal coordinates. All evaluations, including those
separating distinct lifts, are in \(D\).
Retain \(U,W_1,W_2,N\) from the introduction.
Use \(k[[V^\vee]]\) for the ring of the formal neighbourhood of the
origin of a vector space \(V\). In particular put
\[
                            R=k[[\frz^\vee]] .
\]
As \(Z\)-modules, the cohomology groups in \eqref{eq:tangent} are
\begin{equation}\label{eq:tangentsplit}
\begin{array}{c|cccc}
 i & -1&0&1&2\\ \hline
 H^i(\mathbb T_{Y,\sigma}) & \frz & \frz\oplus U
                                  &W_1\oplus W_2&N .
\end{array}
\end{equation}
The summand \(\frz\) in degree zero denotes the change of matching.
In fact \(H^0=\frh\) is the geometric centralizer Lie algebra, with
\(F\) acting semisimply. The geometric algebraic image is normal in
\(P_\sigma\) and its quotient is the algebraic closure of a cyclic group.
This quotient is reductive and commutative, hence diagonalizable. It
acts on \(\frh\), so invariants map isomorphically to coinvariants
there. The other short exact sequences of the fibre split as \(Z\)-modules
by linear reductivity. We will not assume that \(U\to W_1\) is an
isomorphism.

\begin{lemma}[Central grading]\label{lem:weights}
There is a cocharacter in the centre of \(P_\sigma\), central also in
\(Z\), acting with weights
\[
        0,\quad -1,\quad -1,\quad -2,\quad -2
           \qquad\text{on }\frz,\ U,\ W_1,\ W_2,\ N,
\]
respectively, up to a common positive integer multiple.
\end{lemma}

\begin{proof}
A simple \(P_\sigma\)-module is an irreducible lisse representation on
the curve. Its determinant on the geometric group has finite image.
Indeed the logarithm of a sufficiently divisible power of the
determinant is an additive character, and every such character factors
through degree. The latter follows from the absence of fixed vectors in
geometric \(H^1\) of the constant sheaf. The logarithm is injective on
a sufficiently small principal unit group. Taking a root of a unit
therefore permits a constant-field twist making the determinant finite.

Fix an embedding of the coefficient field into \(\mathbf C\).
The normalized simple is pure of weight zero by Laurent Lafforgue
\cite[Theorem~VII.6(ii)]{LL}. Its geometric cohomology in degree \(i\)
is pure of weight \(i\) by Weil II and proper duality
\cite[Theorem~3.3.1 and Corollary~3.3.5]{Weil}.
Restoring the constant twist shifts this weight by a real number
\(w\), the same for every eigenvalue of the simple system in the
normalization \(|\alpha_v|=q^{w\deg v/2}\).
If the simple contributes to a kernel or cokernel of \(F-1\) in
degree \(i\), then \(w=-i\).

To realize the prescribed weights simultaneously, take a power of
the semisimple part of one Frobenius lying in a maximal torus of
\(P_\sigma^\circ\). Logarithmic absolute value on its characters,
normalized by the degree of the power and by \((\log q)/2\), gives
a real cocharacter. Require equal pairings with the weights of each
simple summand of a faithful \(P_\sigma\)-module. Require also the
values \(-i\) on the weights of the contributing simple constituents
of \(\frd\). This is a finite rational linear system with the
real solution just described. Take a rational solution and clear
denominators. The equalities on a faithful representation force
scalarity on every simple summand, hence centrality even in the
disconnected group. Elements of this central torus belong to \(Z\)
and commute with \(Z\). This proves the assertion.
\end{proof}

We divide the weights by the common factor from now on. The grading
allows the trivial cocharacter if only the weight-zero spaces occur.

\subsection{Invariant completion}
Let \(A_{\cl}\) be the classical coordinate ring of the rigidified
chart containing \(\sigma\), with framed point \(x_0\).
Let \(I\) be the ideal of \(D x_0\) and \(\frm\) its maximal ideal in
\(A_{\cl}^D\).
For a finite equivariant \(A_{\cl}\)-module \(M\), one has
\begin{equation}\label{eq:invcomp}
              (M^D)^\wedge_{\frm}
                 \ \isom\ \varprojlim_n(M/I^nM)^D .
\end{equation}
Indeed, use the invariant Rees module over the invariant Rees algebra.
Both are finite in the sense of finite generation, by reductivity.
Let \(c_0\) bound the degrees of the module generators and \(h_0\ge1\)
bound the degrees of the algebra generators. Every positive-degree
invariant algebra generator belongs to \(\frm\) on forgetting its
degree. Thus
\[
 \frm^n M^D\subset (I^nM)^D\subset
      \frm^{\max(0,\lceil(n-c_0)/h_0\rceil)} M^D .
\]
Exactness of invariants proves \eqref{eq:invcomp}.

Choose \(Z\)-equivariant orbit coordinates, meaning a lift in the
maximal ideal at \(x_0\) of coordinates dual to the orbit tangent
and annihilating a chosen complement. Such lifts exist by splitting
finite-dimensional translation modules. Their zero locus gives a
formal slice \(S\). With a \(Z\)-stable complement \(\mathfrak b\)
to \(\frz\) in \(\frd\), the action gives
\begin{equation}\label{eq:slice}
       \wh{\mathfrak b}_0\times S
          \longrightarrow \wh{\Spec A_{\cl}}_{x_0},\qquad
                   (v,s')\longmapsto\exp(v)s' .
\end{equation}
For an infinitesimal test solve the orbit equations on \(\exp(-v)x'\)
for \(v\). The derivative in \(v\) is an isomorphism by construction.
Induction over square-zero extensions gives a unique solution, even
for a singular target. Translating \eqref{eq:slice} along the orbit
identifies its completion with \(D\times^Z S\). Thus the right side
of \eqref{eq:invcomp} can be calculated by \(Z\)-invariants on the
completed slice.

\begin{proposition}[Degree family]\label{prop:degree}
The completed invariant ring at \(\sigma\) is \(R^Z\).
Under this identification every simultaneous function acts by the
formal series
\begin{equation}\label{eq:degree}
        f\big((\sigma(\gamma_i)
                  \exp(\deg(\gamma_i)x))_{i\in I}\big),
                        \qquad x\in\wh{\frz}_0 .
\end{equation}
\end{proposition}

\begin{proof}
Keep the geometric system fixed and multiply its matching by
\(\exp x\). These are honest formal Weil systems, since the
multiplying element centralizes the geometric image and the original
matching. This defines a \(Z\)-equivariant map from \(\wh{\frz}_0\)
to the slice by \eqref{eq:slice}. Its derivative is exactly the first
degree-zero summand of \eqref{eq:tangentsplit}.

The ring of \(S\) is a quotient of the power series ring on
\(\frz^\vee\oplus U^\vee\). Choose equivariant lifts of its
cotangent generators, successively at finite order. By
Lemma~\ref{lem:weights}, the first set of variables has weight zero
and every variable in the second set has positive weight.
Thus all weight-zero elements are represented by series in the
first variables alone. This follows at each finite order by taking
weight zero, hence in the limit. Substitution of the family on those
variables has invertible derivative, so the resulting power series
substitution is invertible. This proves that the weight-zero ring is
exactly \(R\), equivariantly. Now use \eqref{eq:invcomp} and take
\(Z\)-invariants. Multiplication of the matching gives
\eqref{eq:degree}.
\end{proof}

For example, the action of a tuple of geometric arguments on any
generalized space \(C_\sigma\) is already its scalar value at
\(\sigma\), since every degree in \eqref{eq:degree} vanishes. The
assertion uses one frame for the entire tuple.

\section{A single place and the arithmetic fibre}\label{sec:bound}

Write \(h=|\Phi_D^+|\). The key point for the local calculation
is that the spherical equations at one place generate a primary
ideal at the proposed label. We first keep the resulting bound
on nilpotence, so that the argument applies before we know
the dimension of the cuspidal block.

\begin{lemma}[Single-place quotient]\label{lem:coin}
Put \(A_\sigma=R^Z\) and let \(J_u\) be the ideal of \(A_\sigma\)
generated by the first list in \eqref{eq:firstfibre}. Then
\[
       \dim_k A_\sigma/J_u\le |W_D|,\qquad
       \big(\rad(A_\sigma/J_u)\big)^{h+1}=0 .
\]
\end{lemma}

\begin{proof}
Choose a Cartan \(\frt_Z\) of \(Z^\circ\) inside a Cartan
\(\frt_D\) of \(D\) whose torus contains the semisimple part \(s_u\)
of \(\sigma(F_u)\). This is possible since the torus of \(Z^\circ\)
commutes with \(s_u\). The unipotent part also centralizes that
torus and drops out of class evaluations. By Chevalley restriction,
\(A_\sigma=k[[\frt_Z^\vee]]^{W'}\), where \(W'\) is the finite group
induced by the normalizer of the Cartan in \(Z\). This includes the
component action. The class map on this Cartan is induced by
\[
                         x\longmapsto s_u\exp((\deg u)x).
\]

The formal ring of the ambient class quotient at \([s_u]\) is
\(k[[\frt_D^\vee]]^{(W_D)_{s_u}}\) in logarithmic coordinates.
In fact the completion above that orbit is the product over the
finitely many points of the orbit, and invariants of the product
are the invariants of one factor under its stabilizer. The logarithm
at \(s_u\) intertwines the stabilizer action with the linear action.
Consequently every positive-degree homogeneous \(W_D\)-invariant
polynomial on \(\frt_D\), restricted to \(\frt_Z\), belongs to \(J_u\).
Indeed it belongs to the completed maximal ideal of the ambient
quotient, which is generated by the \(a_i-a_i(s_u)\), and scaling
the logarithm by \(\deg u\) gives a nonzero scalar in each degree.
These restrictions are \(W'\)-invariant, equivalently by adjoint
invariance on \(\frd\).

The quotient by just these restrictions is the \(W'\)-invariant part of
\[
         k[[\frt_Z^\vee]]/
                   \big(k[\frt_D]^{W_D}_+\big).
\]
Here \(k[\frt_D]\) denotes polynomial functions on \(\frt_D\)
and the subscript \(+\) denotes the positive-degree ideal.
Exactness follows by averaging the coefficients of relations over
\(W'\). Before taking invariants this is a quotient of the Weyl
coinvariant algebra, since restriction of the polynomial rings is
surjective and the coinvariant algebra is artinian. Its Hilbert
series is
\(\prod_i(1+t+\cdots+t^{d_i-1})\) for the basic invariant degrees
\(d_i\), of total dimension \(|W_D|\) and top degree
\(\sum_i(d_i-1)=h\) \cite[Ch.~V]{Bourbaki}.
The positive ideal, and hence the maximal ideal in the invariant
quotient, has zero \((h+1)\)-st power. The assertions pass to
\(A_\sigma/J_u\).
\end{proof}

\begin{proof}[Theorem~\ref{thm:main} for \(n\ge h+1\)]
By Lemmas~\ref{lem:koszul} and~\ref{lem:place}, the first list cuts
out the prescribed spherical eigenspace in the cusp space.
On each generalized block the invariant ring acts through its
completion at the corresponding character. Indeed the action of
the maximal ideal is nilpotent there by finite dimensionality and
generation by the excursion evaluations. On \(C_\sigma\) the ideal
\(J_u\) acts by zero, since the spherical action is semisimple.
Hence Lemma~\ref{lem:coin} bounds the nilpotence index of its
excursion image by \(h+1\).

In particular all the powered equations of \eqref{eq:firstfibre}
kill the full \(\sigma\)-block. On any different block at least one
of the differences is invertible, by the separation argument of
Lemma~\ref{lem:generic}. This proves the assertion over \(k\)
by \eqref{eq:kernel}. The counit always identifies the answer with
the same subspace of the ambient trace.

For the single equation let \(Y_{\sigma,n,t}\) be the derived zero
fibre of \(B_{\sigma,n}(t)\) on \(Y_K\). With coefficients extended
from \(k\) to \(K\), \eqref{eq:hom} becomes the fibre of
multiplication by \(B_{\sigma,n}(t)\) on \(\Hcal\otimes_k K\).
Here base change is on the given stack and its coefficient complexes.
On each affine presentation it follows by flat scalar extension
of the bounded truncation duals, which stabilize degree by degree
as in Section~\ref{sec:duality}. Invariants commute with this
extension by linear reductivity. Thus Lemma~\ref{lem:generic} gives
\begin{equation}\label{eq:onefibre}
        H^0\gmma(Y_{\sigma,n,t},\omega_{Y_{\sigma,n,t}})
                                 \isom C_\sigma\otimes_k K .
\end{equation}
All the original excursion functions act by restriction. The one
equation separates the blocks, without any requirement that \(L(t)\)
generate the algebra on a block.
\end{proof}

\begin{corollary}\label{cor:rad}
On the entire cusp space one has \((\rad\Bcal)^{h+1}=0\).
The image algebra on each generalized space has dimension at most
\(|W_D|\).
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:coin} to the image on each block and use the
joint generalized decomposition.
\end{proof}

\section{The derived germ and its cuspidal torsion}\label{sec:local}

We now calculate the intersection without computing global sections on
the full stack. Keep the notation \(R,\frz,U,W_1,W_2,N\) of
Section~\ref{sec:germ}, with \(d=\dim Z\) and \(l=\rk Z^\circ\).
Choose \(l\) linear combinations \(q_1,\ldots,q_l\) of the series
\begin{equation}\label{eq:parameters}
      a_i\big(\sigma(F_u)\exp((\deg u)x)\big)-a_i(\sigma(F_u))
\end{equation}
forming a system of parameters in \(R^Z\).
This is possible since the ideal they collectively generate is primary
for the maximal ideal by Lemma~\ref{lem:coin}. Successively avoid the
finitely many minimal primes of maximal dimension in each quotient.
Write \(P=k[[q_1,\ldots,q_l]]\), \(\frq=(q_1,\ldots,q_l)\). For
\(l=0\) take \(P=k\).

\subsection{Matrix construction}
For \(j\in\Z\) form the \(P\)-module
\begin{equation}\label{eq:matrix}
\begin{split}
 C^j=\Bigg(R\otimes\det U^\vee\otimes
 \bigoplus_{\substack{a,c,b\ge0,\ a+c+2b=r+j\\ j+c\ge0}}
    &\Sym^{j+c}U^\vee\otimes\bigwedge^a W_1\\[-2pt]
    &{}\otimes\bigwedge^c W_2\otimes\Sym^b N\Bigg)^Z .
\end{split}
\end{equation}
We will define the maps \(C^j\to C^{j+1}\) by transposing the
differential of an explicit local presentation of the parameter
stack. Put \(\overline C^j=C^j/\frq C^j\), with differential
\(\delta_j\). Covariants in \eqref{eq:matrix} are taken before
reducing by the parameters.

\begin{theorem}[Local multiplicity matrix]\label{thm:matrix}
The terms \(C^j\) are finite free over \(P\). With the differential
defined in \eqref{eq:model}--\eqref{eq:dual}, one has
\begin{align}
  C_\sigma\otimes\det_k(\frq/\frq^2)
      &\isom\ker(\delta_{-l})/\im(\delta_{-l-1}),                  \label{eq:module}\\
  \msp(\sigma)
      &=\dim_k\overline C^{-l}-\rk\delta_{-l}-\rk\delta_{-l-1}.
                                                                         \label{eq:ranks}
\end{align}
Here the ordered equations trivialize the determinant line.
Each simultaneous operator acts by multiplication by
\eqref{eq:degree} on these terms.
\end{theorem}

Only degrees \(-l-1,-l,-l+1\) enter \eqref{eq:matrix}.
The next construction derives their differentials from Frobenius
and the cup bracket on the geometric adjoint cohomology.

\subsection{Quadratic presentation with Frobenius}\label{sec:quad}

We give all the entries needed for \eqref{eq:matrix}. We use
universal vectors, so a displayed variable with values in \(V\)
stands for generators in \(V^\vee\). Write \(V_i\) for the
generalized \(1\)-eigenspace of \(F\) on \(H^i\), \(i=1,2\), and set
\[
 D_i=\log(F|_{V_i}),\qquad T_i(x)=D_i+\operatorname{ad}(x)|_{V_i}.
\]
The logarithm is a finite sum. By duality and the semisimplicity on
\(H^0\) proved in Section~\ref{sec:germ}, \(D_2=0\) and
\(V_2=W_2=N\). Denote by \(B:V_1\otimes V_1\to V_2\) the symmetric
cup bracket. It takes values in \(V_2\) by Frobenius equivariance.

\begin{theorem}[Quadratic arithmetic germ]\label{thm:quad}
The formal neighbourhood of the residual gerbe of \(\sigma\) in
\(Y\) is the quotient by \(Z\) of the completed free
graded-commutative algebra with the following generators and
differential, in the sense of formal spectra:
\begin{equation}\label{eq:quad}
\begin{array}{c|ccccc}
       &x&y&\xi&\eta&\zeta\\ \hline
 \text{values}&\frz&V_1&V_1&V_2&V_2\\
 \text{degree}&0&0&-1&-1&-2
\end{array}
\qquad
\begin{aligned}
 dx=dy&=0,\\
 d\xi&=T_1(x)y,\\
 d\eta&=\tfrac12 B(y,y),\\
 d\zeta&=[x,\eta]-B(y,\xi).
\end{aligned}
\end{equation}
The locus with only \(x\) varying is the degree family of
Proposition~\ref{prop:degree}. No semisimplicity on \(H^1\) is required.
\end{theorem}

\begin{proof}
\emph{Normalization.}
Write \(H\) for the full stabilizer of the geometric parameter.
First choose a pure matching for the same geometric system. In the
proof of Lemma~\ref{lem:weights}, keep the real weight functional
on the character lattice of the chosen torus in \(P_\sigma^\circ\).
Its image \(\Lambda\subset\mathbf R\) is free abelian of finite rank.
For each basis element choose a character mapping to it. Evaluate
the character at the chosen semisimple Frobenius power and take
a root of order the degree of that power. The results are
\(\ell\)-adic units, since eigenvalues of elements of the compact
arithmetic image are units and the weights of a faithful
representation generate the character lattice. Extend multiplicatively
on \(\Lambda\). Composition with the weight functional defines
a torus element \(c_0\). On each simple summand of the faithful
representation it acts by one scalar of absolute value \(q^{w/2}\)
for the corresponding weight \(w\). Thus \(c_0\) is central in
\(P_\sigma\), in particular it belongs to \(H\).
Twisting by \(c_0^{-\deg}\) gives a semisimple system pure of weight
zero. Its adjoint system is pure of weight zero by tensor generation.
The twist extends continuously over the constant-field group since
the chosen units lie in a finite extension of \(\Q_\ell\).

\emph{Geometric deformation and matching.}
We recall the deformation model to specify the equivariance being
used. At the geometric point, over nilpotent test algebras the
controlling differential graded Lie algebra is
\[
       L=\RH(X_{\overline{\F}_q},\Ad\sigma)
\]
with its cochain Lie structure. Indeed, after trivializing the
torsor, the kernel of reduction of the gauge group is the
exponential of its Lie algebra tensored with the nilpotent ideal.
Descent twists the Lie algebra by the adjoint cocycle. Taking
homotopy descent of the resulting Maurer--Cartan spaces gives the
Maurer--Cartan space of the totalized Lie algebra. One may use
commutative Thom--Sullivan totalization in characteristic zero.
The comparison follows successively for central square-zero layers,
where both descent constructions are descent for the shifted
adjoint complex. This calculation uses the formal neighbourhood
with fixed residual local system, so every deformation has the
same residual constituents. It applies to restricted variation.
See \cite[\S\S3.5.1--3.5.2]{PriD} for the cochain model and
\cite[Corollary~2.12]{Pri} for quadraticity of the classical pure
deformation hull. We need the derived equations together with the
specific automorphism giving the matching.

For the Frobenius-compatible geometric quadratic model see also
\cite[Lemma~3.3 and Theorem~3.4]{Filtration}. We spell out
the linearization before imposing the arithmetic matching.
The geometric closure is normal in \(P_\sigma\), hence reductive,
and \(H\) is reductive. Choose an \(H\)-equivariant contraction onto
cohomology by splitting the multiplicity complexes for the finitely
many \(H\)-types of the coefficient system. Homotopy transfer
\cite[Theorem~22]{Val} gives a minimal \(L_\infty\)-algebra on
\(H^\bullet\). Transfer the pure matching \(F_0\) by the inclusion
and projection of the contraction. Its linear term \(F_{0,1}\) is
invertible, so the resulting coalgebra map is an automorphism,
intertwining the action of \(H\) with its Frobenius transform.
There is just one matching to transport. On \(H^i\) its eigenvalues
have absolute value \(q^{i/2}\).

We linearize the matching in increasing arity on the completed
formal space, or dually on the cofree coalgebra on \(H^\bullet[1]\).
In arity \(n\ge2\) its Taylor term takes inputs of unshifted
degrees \(i_j\) to degree \(\sum i_j+1-n\). Hence on the space of
these maps the operator
\[
          T\longmapsto F_{0,1}^{-1}T F_{0,1}^{\otimes n}-T
\]
is invertible. Before subtraction of the identity its eigenvalues
have absolute value \(q^{(n-1)/2}\), including in the presence of
Jordan blocks. The operator preserves the \(H\)-equivariant
subspace. Its inverse supplies the change of coordinates killing
this Taylor term, without changing smaller arities. The changes
converge in the arity filtration. Now every bracket commutes with
\(F_{0,1}\). In arity \(n\ge3\) the output degree is
\(\sum i_j+2-n\), so purity forces that bracket to vanish.
The binary bracket is the original cup bracket.

Degree zero of this Lie model is \(\Lie H\), acting by the given
infinitesimal action. Concretely, the Maurer--Cartan equation on
degree one is \(Q(y)=B(y,y)/2\) in degree two, here still on the
full cohomology. The derived equation contributes a degree \(-1\)
coordinate \(\eta\). The formal gauge action integrates the
degree-zero bracket, and retaining the residual automorphisms
gives the quotient of this derived zero locus by \(H\). Equivalently
the Chevalley--Eilenberg model has the indicated equation variables
together with the Lie cochains for that action. All changes were
\(H\)-equivariant, so the original matching \(c_0 F_0\) is linear
in these same coordinates.

\emph{Derived matching.}
A lift of the matching in this quotient is \(hF\) with \(h\) near
\(1\) in \(H\). Twisted conjugation has derivative \(1-\Ad F\)
on \(\Lie H\). It is invertible off its fixed summand, as in
Section~\ref{sec:germ}. The formal inverse function theorem on a
\(Z\)-stable complement gives representatives \(\exp(x)F\),
\(x\in\frz\), with residual action of \(Z\). This is the orbit
calculation of \eqref{eq:slice} applied to the matching coordinate.
Put \(P_i=\exp(\operatorname{ad}x)F|_{H^i}\). Before cancelling
any eigenspaces the differential of the derived equalizer is
\[
 d\xi_0=(P_1-1)y,\quad d\eta=Q(y),\quad
 d\zeta_0=(P_2-1)\eta-B((P_1+1)y/2,\xi_0).
\]
Indeed a free resolution of the diagonal for the two copies with
variables \(y,u\) adjoins a homotopy for \(u-y\), then a homotopy
for the difference of the equation variables corrected by
\(B((u+y)/2,\xi_0)\). The identity
\(Q(u)-Q(y)=B((u+y)/2,u-y)\) makes the differential square to zero.
Successive elimination of the two differences and their partners
resolves the diagonal. Substitution of the two matching maps gives
the displayed formula.

Since \(x\) centralizes Frobenius, every generalized eigenspace is
preserved. Where the eigenvalue differs from one, \(P_1-1\) is
invertible formally, and the corresponding \(y,\xi_0\) cancel.
Products of the remaining inputs lie in \(V_2\), so \(P_2-1\)
cancels the complementary \(\eta,\zeta_0\) as well.
On \(V_i\) we have \(P_i=\exp T_i\). The \(D_i\) act derivationally
on \(B\), since the equivariance for all integral powers of a
unipotent matrix is polynomial in the power and can be
differentiated at zero.

\emph{Removing the exponential.}
Set \(g(z)=(e^z-1)/z\), substitute \(\xi_0=g(T_1)\xi\), and put
\(\zeta_1=g(T_2)^{-1}\zeta_0\). The mixed term in \(d\zeta_1\)
is now \(-B(K(a,b)(y,\xi))\), where \(a,b\) denote \(T_1\) acting
on the two tensor factors and
\[
 K(a,b)=\frac{(e^a+1)g(b)}{2g(a+b)},\qquad
 b(K(a,b)-1)+a(K(b,a)-1)=0.
\]
Here \(a+b\) acts through the bracket as \(T_2\). Setting \(a=0\)
and then cancelling \(ab\) gives \(K(a,b)-1=aJ_0(a,b)\)
with \(J_0\) skew. Thus
\[
 \zeta=\zeta_1+\tfrac12 B(J_0(a,b)(\xi,\xi))
\]
has the differential in \eqref{eq:quad}. Indeed differentiating
the added term gives \(B(aJ_0(a,b)(y,\xi))\), since \(\xi\) is
odd and \(B\) symmetric. All substitutions converge formally in
\(x\) because the constant parts of \(T_i\) are nilpotent.
The triangular change leaves the matching coordinate unchanged.
\end{proof}

\subsubsection*{Minimal matrix entries}
Set \(B_0=R[[U^\vee]]\). Choose \(Z\)-equivariant decompositions
\[
 V_1=U\oplus L,\qquad V_1=\im D_1\oplus W_1
\]
on the source and target of \(D_1\), writing \(p\) for projection
to \(\im D_1\) and \(j_W\) for the second splitting on the target.
Here the kernel and cokernel of \(D_1\) equal those of \(F-1\)
on \(V_1\). Define
\[
 i(x)u=u-(pT_1(x)|_L)^{-1}pT_1(x)u,\qquad
 A_1(x)=(1-p)T_1(x)i(x).
\]
The inverse exists since its constant block is invertible.
Use \(pT_1(x)y\) as new complementary coordinates and set them
and \(p\xi\) to zero. This removes a free contractible pair:
on the associated graded for the augmentation filtration its
algebra has cohomology the constants. The filtration is complete,
and the cancellation is equivariant. In the resulting algebra
\(A\) write \(y,\xi\) for the surviving variables. We obtain
\begin{equation}\label{eq:model}
 \begin{split}
 dx=dy&=0,\qquad d\xi=A_1(x)y,\\
 d\eta&=\tfrac12 B(i(x)y,i(x)y),\\
 d\zeta&=[x,\eta]-B(i(x)y,j_W\xi).
 \end{split}
\end{equation}
The variables \(x,y,\xi,\eta,\zeta\) have values in
\(\frz,U,W_1,W_2,N\). Their coordinate weights are \(0,1,1,2,2\)
by Lemma~\ref{lem:weights}, with cochain degrees as in
\eqref{eq:quad}. In particular \(A_1(0)=0\).
The algebra is free over \(B_0\) in the negative generators.
The action map \eqref{eq:slice} with this derived slice restores
the formal orbit coordinates of the rigidification. Indeed the
atlas is a \(D\)-torsor on the quotient. A trivialization at the
point lifts over the successive infinitesimal neighbourhoods by
smoothness and can be taken \(Z\)-equivariantly by reductivity.
The formal factor of \(D/Z\) is the chosen orbit complement.

\subsection{Duality and completion}\label{sec:duality}

We make the passage to the completed complex in three steps.
First we dualize the rigidified affine chart over a smooth affine
scheme. Next we complete the resulting coherent cohomology modules
and remove the orbit coordinates. Only then do we take stabilizer
invariants. This order of operations also gives a bound on the
truncation of the derived germ needed for the multiplicity.

\begin{lemma}[Duality over smooth coordinates]\label{lem:affineduality}
Let \(B\) be a polynomial algebra over \(k\) in \(d\) variables
and \(B\to A'\) a map to a nonpositive commutative differential
graded algebra. Suppose \(B\to H^0(A')\) is surjective and every
\(H^i(A')\) is finite over \(H^0(A')\). Write \(V=\Spec A'\),
\(f:V\to\Spec B\), \(D_B=\Omega^d_{B/k}[d]\), and
\(\Psi\) for the functor from ind-coherent to quasi-coherent sheaves.
Then, with the natural \(A'\)-action,
\begin{equation}\label{eq:affineduality}
           f_*\Psi_V(\omega_V)\isom\RHom_B(A',D_B).
\end{equation}
The cohomology modules in \eqref{eq:affineduality} are finite over
\(B\) in every degree. For \(n\ge0\), the map
\begin{equation}\label{eq:truncmap}
  \RHom_B(\tau_{\ge -n}A',D_B)\longrightarrow \RHom_B(A',D_B)
\end{equation}
is an isomorphism on \(H^j\) for \(j\le n-d\). The formula and
this comparison commute with flat completion of \(B\) at a
closed point.
\end{lemma}

\begin{proof}
The hypotheses make \(V\) Noetherian in the sense of
\cite[\S\S0.6.8--0.6.9]{Ind}. Finiteness of \(f\) is tested on its
classical truncation \cite[Definition~3.3.3]{Ind}. In particular
\(f\) is proper even when \(A'\) has cohomology in arbitrarily
negative degrees.

Apply \cite[Lemma~3.4.4]{Ind} to \(f\) and to the dualizing object
on the \emph{target} \(\Spec B\). This object is bounded and its
quasi-coherent image is \(D_B\). Thus the comparison of right
adjoints in that lemma applies. Since \(\omega_V=f^!\omega_{\Spec B}\),
we obtain the quasi-coherent right adjoint to restriction of scalars
applied to \(D_B\). On affines this is coinduction
\(\RHom_B(A',D_B)\), with \(A'\) acting by multiplication on the
argument. This proves \eqref{eq:affineduality}. In particular we
have used the bounded-below comparison of functors exactly on its
stated domain, avoiding the unrestricted comparison discussed in
\cite[Remark~3.4.5]{Ind}.

For the comparison with bounded truncations, set \(A'_n=\tau_{\ge -n}A'\).
The map from the dual for \(A'_n\) to that for \(A'_{n+1}\) is
precomposition by \(A'_{n+1}\to A'_n\). This is also the transition
from the counit for the truncation immersion, by transitivity of
the right adjoints. The triangle
\(\tau_{<-n}A'\to A'\to A'_n\) identifies the cone of
\eqref{eq:truncmap} with
\[
           \RHom_B(\tau_{<-n}A',D_B)\ \in\ D^{\ge n+1-d}(B).
\]
Indeed the source of this Hom is in degrees at most \(-n-1\)
and \(D_B\) is in degree \(-d\). This proves the claimed range.
Each \(A'_n\) has bounded finite cohomology over the regular
ring \(B\), hence is perfect over \(B\). The finite modules and
flat base change for its dual follow from a finite projective
resolution. In any fixed output degree, choose \(n\) in the
proved range and apply the same bound after flat base change.
This identifies the completed dual with the dual of the completed
algebra degree by degree. In particular the bounded comparison
does not require commuting completion with an arbitrary filtered
colimit.
\end{proof}

\subsubsection*{Quotient and orbit coordinates}
Write \(Y_0=[V/D]\) for the summand under consideration,
\(V=\Spec A'\) for the rigidification and \(p:V\to Y_0\) for the
atlas. Put \(d_D=\dim D\). Smooth pullback gives
\begin{equation}\label{eq:atlasdual}
 p^*\Psi_{Y_0}\omega_{Y_0}
       \isom \Psi_V\omega_V\otimes\det\frd[-d_D].
\end{equation}
Indeed \(p^!\omega_{Y_0}=\omega_V\) and the relative cotangent
bundle has fibre \(\frd^\vee\) with its coadjoint action. Use
\cite[Proposition~3.5.4 and Corollary~7.5.4]{Ind} on smooth
presentations and descent, with the global-section convention
of \cite[\S24.6.2]{AG}. The determinant on the right of
\eqref{eq:atlasdual} is the inverse of the relative canonical line.

To apply Lemma~\ref{lem:affineduality}, take a finite \(Z\)-stable
space of algebra generators of \(H^0(A')\) vanishing at the fixed
point \(x_0\). Such generators are obtained by taking the finite
translation spans of a finite generating set and subtracting the
values at \(x_0\). Lift them to degree-zero cycles equivariantly
by reductivity, as in the construction of the free presentation.
Take \(B\) to be the polynomial ring on this space. This calculation
is \(Z\)-equivariant. It also proves coherence of each cohomology
sheaf on the original affine chart, independently of coordinates.

Complete at \(x_0\). Write \(\mathfrak b\) for the complement of
\(\frz\) in \(\frd\) used in \eqref{eq:slice}. The formal product
of the orbit directions with the derived slice identifies the
completed algebra with
\[
 B_{\rm fr}\otimes_{B_0} A,\qquad
 B_{\rm fr}=B_0[[\mathfrak b^\vee]],\qquad
 \dim B_{\rm fr}=d+r+(d_D-d)=d_D+r .
\]
This tensor product is computed termwise, since \(A\) is finite free
in each degree over \(B_0\). Completion here agrees with completion
in the affine coordinates. In each fixed degree there are only
finitely many negative-degree monomials, and the degree-zero
coordinates generate the maximal ideal of the classical local ring.

For clarity, we justify the change from the completed smooth
ambient ring \(\widehat B\) to \(B_{\rm fr}\) in the dual.
In the minimal presentation the degree-zero ring is \(B_{\rm fr}\).
The map from \(\widehat B\) to this ring is surjective on cotangent
spaces at the origin, since the relations in the minimal presentation
have no linear part. Choose a \(Z\)-stable lift of the cotangent
coordinates. The formal inverse function theorem makes these a
coordinate system on \(B_{\rm fr}\). Subtracting the images of the
other generators expressed in these coordinates makes the remaining
variables map to zero. This puts the map in the form
\[
                     B_{\rm fr}[[E^\vee]]\longrightarrow B_{\rm fr}
\]
for a finite-dimensional \(Z\)-module \(E\). All coordinate changes
can be made equivariantly, using the splittings on the cotangent
spaces and the equivariant formal inverse. The Koszul resolution
on \(E^\vee\) contributes \(\det E[-\dim E]\) to the dual.
It cancels the extra canonical factor
\(\det E^\vee[\dim E]\). Equivalently, apply Hom adjunction first
along this quotient and then to the completed chart. Only the
canonical line and shift of \(B_{\rm fr}\) remain.

Combining this calculation with \eqref{eq:atlasdual}, the
completed complex on the atlas is the flat extension from \(B_0\)
to \(B_{\rm fr}\) of
\begin{equation}\label{eq:dual}
\begin{split}
 K^\bullet
 &=
 \Hom_{B_0}(A,B_0)\otimes
 \det(\frz\oplus U\oplus\mathfrak b)^\vee[d_D+r]
                          \otimes\det\frd[-d_D]\\
 &\isom \Hom_{B_0}(A,B_0)\otimes\det U^\vee[r].
\end{split}
\end{equation}
The cancellation uses \(\frd=\frz\oplus\mathfrak b\) as
\(Z\)-modules, so it retains the component action. The Hom complex
computes derived Hom since \(A\) is bounded above and degreewise
finite free over \(B_0\). Its differential is the signed transpose
of \eqref{eq:model}. In particular a coefficient depending on \(y\)
still acts by multiplication by that coefficient. The orbit
variables form an independent power series factor in every term
and every cohomology module. Restricting to the slice therefore
recovers \(H^j(K^\bullet)\) from the completed cohomology modules.

\subsubsection*{Taking invariants}
A degree-\(j\) term of \eqref{eq:dual} with exterior degrees \(a,c\)
and symmetric degree \(b\) has \(a+c+2b=r+j\). A coefficient of
degree \(d\) in \(y\) has total central weight
\[
                    r+d-a-2c-2b=d-j-c .
\]
Hence \(d=j+c\) is forced for an invariant. Taking the remaining
\(Z\)-invariants gives exactly \(C^j\) of \eqref{eq:matrix}.
The terms with \(c>0\) come from the dualizing complex and can
contribute even when the ring of invariant functions has only
degree-family coordinates.

\begin{proposition}\label{prop:completion}
Let \(M_\sigma\) be the completion at the simultaneous character of
the degree-zero dualizing sections on \(Y_0\). Then
\[
   H^j(C^\bullet)=0\quad(j\ne0),\qquad H^0(C^\bullet)=M_\sigma .
\]
These assertions are equivariant for multiplication by
\eqref{eq:degree}.
\end{proposition}

\begin{proof}
Let \(M_j\) be the \(j\)-th cohomology module of
\eqref{eq:atlasdual} on the affine chart. These are finite modules
over its classical ring by Lemma~\ref{lem:affineduality}. We have
\begin{equation}\label{eq:completionchain}
  \big(H^j\Dcal(Y_0)\big)^\wedge_{\frm}
   \isom (M_j^D)^\wedge_{\frm}
   \isom (H^j K^\bullet)^Z
   \isom H^j\big((K^\bullet)^Z\big).
\end{equation}
The first step uses exactness of rational \(D\)-invariants on the
affine presentation. For the second, apply \eqref{eq:invcomp} to
\(M_j\) and translate the formal slice along the closed orbit.
An equivariant section on \(D\times^Z S\) is determined by its
\(Z\)-invariant restriction at the identity coset, and conversely
that restriction extends by translation. The calculation of
\eqref{eq:dual} identifies the restricted module.

For the last step let \(\mathfrak a\) be the maximal ideal of
\(B_0\). The complex \(K^\bullet\) has finite free terms over this
complete noetherian ring. Its cycles, boundaries and cohomology in
each fixed degree are finite, and the boundaries are closed by
Artin--Rees. More explicitly, on
\(K^\bullet/\mathfrak a^nK^\bullet\) invariants are exact and
all terms are finite dimensional. The inverse systems of their
cohomologies, with and without invariants, are Mittag--Leffler.
The transition maps on terms remain surjective on invariants.
The inverse-limit cohomology sequence therefore identifies
cohomology of the limit with the limit of cohomology in both
calculations. Fixed vectors commute with the limit, giving the
last isomorphism in \eqref{eq:completionchain}.

Now \((K^\bullet)^Z=C^\bullet\) by the weight calculation, and
\eqref{eq:trace} is concentrated in degree zero on each summand.
The restriction of each invariant function is \eqref{eq:degree},
which acts by multiplication throughout \eqref{eq:completionchain}.
\end{proof}

\subsection{Local torsion and the two matrices}

\begin{proposition}[Cuspidal vectors as local torsion]\label{prop:localtorsion}
Let \(\frm\) be the maximal ideal of the completed invariant ring
at the prescribed label. Inside the completed dualizing sections
of Proposition~\ref{prop:completion} one has
\begin{equation}\label{eq:torskernel}
 \boxed{\quad C_\sigma=M_\sigma[\frq]=M_\sigma[\frm^\infty].\quad}
\end{equation}
Thus the entire submodule supported at this point is killed by
the chosen spherical parameters themselves.
\end{proposition}

\begin{proof}
The ideal generated by \(\frq\) is \(\frm\)-primary, so its
annihilator lies in \(M_\sigma[\frm^\infty]\). Conversely,
consider a vector killed by some power of \(\frm\).

For a finite module over a noetherian ring, the submodule killed by
a fixed power of a maximal ideal is unchanged by local completion.
Indeed the joint kernel commutes with flat base change and the
artinian quotients agree. Hence the vector comes from a section on
the original summand. It has finite-dimensional spherical orbit at
\(u\), since a finite invariant quotient modulo the indicated power
acts on it. By Lemma~\ref{lem:place} and its single-place
criterion the vector is cuspidal. The power of \(\frm\) killing it
places it in \(C_\sigma\). Finally each generalized
\(\sigma\)-vector in \(C\) is killed by every function in
\eqref{eq:parameters}, by spherical semisimplicity.
This proves both inclusions and the equality.
\end{proof}

\begin{lemma}\label{lem:free}
For every finite-dimensional rational \(Z\)-module \(E\), the module
\((R\otimes E)^Z\) is finite free over \(P\).
\end{lemma}

\begin{proof}
Chevalley restriction identifies \(R^{Z^\circ}\) with a regular
power series ring of dimension \(l\). It is finite over \(R^Z\)
by the finite component group. The chosen parameters are therefore
a system of parameters in \(R^{Z^\circ}\) as well. Formal Noether
normalization makes \(P\) a power series subring over which both are
finite. Since \(R^{Z^\circ}\) is regular, its parameter sequence is
regular and it is finite free over \(P\).

Kostant's separation theorem \cite{Kostant} writes the polynomial
ring on \(\frz\) as invariants tensored with a graded harmonic
representation. Taking the indicated \(Z^\circ\)-covariants gives a
finite free module over the invariants. Finiteness also follows
from finite generation of the covariants. In homogeneous bases the
formal calculation has the same finite harmonic multiplicity space
tensored with the completed invariant ring. Thus \((R\otimes E)^{Z^\circ}\)
is finite free over \(R^{Z^\circ}\). The finite component group
projection exhibits \((R\otimes E)^Z\) as a direct summand over the
local ring \(P\), proving the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:matrix}]
Freeness follows from Lemma~\ref{lem:free} applied to the finite
sum in \eqref{eq:matrix}.
Take the Koszul resolution of \(k\) over \(P\) on the ordered
equations \(q_1,\ldots,q_l\) in cochain degrees \(-l,\ldots,0\).
Tensor with \(C^\bullet\). Computing horizontally first resolves
\(C^j/\frq C^j\) in each degree by freeness. In the other order
Proposition~\ref{prop:completion} leaves only \(M_\sigma\).
The Koszul direction is bounded and \eqref{eq:matrix} vanishes
for \(j<-s\), so both computations converge. In degree \(-l\)
we obtain
\[
  H^{-l}(\overline C^\bullet)
     \isom\Tor^P_l(k,M_\sigma)
     \isom M_\sigma[\frq]\otimes_k\det_k(\frq/\frq^2).
\]
This proves \eqref{eq:module} with all the operators, and then
\eqref{eq:ranks}. The determinant line records the change of
ordered equations.

Only finitely many Taylor coefficients in \eqref{eq:model} enter
these three reduced degrees. In homogeneous harmonic bases the
degrees of basis elements for their covariants are bounded, and
\(\frq R^{Z^\circ}\) contains a power of the homogeneous maximal
ideal. Hence terms of sufficiently high order in the coordinates
of \(\frz\) vanish in the indicated reductions. This explains
the finite use of the completed presentation.
\end{proof}

\begin{corollary}[Finite truncation of the slice]\label{cor:cutoff}
For the calculation of the middle cohomology in
\eqref{eq:module} it suffices to retain the Postnikov truncation
\(\tau_{\ge-r}A\) of the derived slice, together with its
\(B_0\)-algebra structure and \(Z\)-action. More precisely, put
\[
  C_n^\bullet=
    \big(\RHom_{B_0}(\tau_{\ge -n}A,B_0)\otimes\det U^\vee[r]\big)^Z .
\]
Then for \(n\ge r\) the natural map induces an isomorphism
\[
 H^{-l}(C_n^\bullet\otimes_P^{\mathbf L} k)
      \ \xrightarrow{\ \sim\ }\ H^{-l}(\overline C^\bullet)
\]
compatible with the action of \eqref{eq:degree}.
More generally if all negative cohomology modules of \(A\)
have support of codimension at least \(c\) in \(\Spec B_0\),
then \(n\ge\max(0,r-c)\) suffices. For an occurring resonant
label one can take \(c=1\), and \(c=2\) if Frobenius on
geometric adjoint \(H^1\) is semisimple at one.
\end{corollary}

\begin{proof}
Use the same tail calculation as in \eqref{eq:truncmap}, now on
the slice with the net shift \(r\) of \eqref{eq:dual}. The cone
of \(C_n^\bullet\to C^\bullet\) starts in degree \(n+1-r\).
Indeed the truncated algebra has bounded finite cohomology over
the regular ring \(B_0\). It admits a bounded finite free resolution
equivariantly, by successively lifting generators at the closed
point and using regularity for the final syzygy. For this resolution
and the full Hom complex, exactness on completed invariants follows
as in \eqref{eq:completionchain}. Tensoring the cone with the
length-\(l\) Koszul resolution over \(P\) leaves it in degrees
at least \(n+1-r-l\). For \(n\ge r\) this is strictly above
\(-l\), as required. On the full complex ordinary reduction
computes the indicated derived tensor by Lemma~\ref{lem:free}
and the bounded Koszul calculation of Theorem~\ref{thm:matrix}.

For the refinement, a finite module of support codimension
at least \(c\) over \(B_0\) has zero Ext into \(B_0\) below
degree \(c\), by the grade formula for a regular local ring.
Dualizing the discarded cohomology therefore gives a cone
starting in degree \(n+1+c-r\) after the shift. The hyper-Ext
calculation is finite in every output degree by finite
injective dimension. The same Koszul argument applies.

For an occurring resonant label \(r\ge2d>0\) by
Theorem~\ref{thm:det}, whose proof uses the full complex.
Restrict \(x\) to the grading line with scalar \(z\) on
\(V_1\). Then \(T_1=D_1+z\) is generically invertible, hence
so is its Schur complement \(A_1\) in \eqref{eq:model}.
Some entry of \(A_1(x)y\) is nonzero and annihilates all
cohomology as a boundary. This gives codimension one.

If \(D_1=0\), the entries on that line are \(zy_i\).
Pairing \(d\eta\) with an open raising element gives a
nonzero quadratic \(Q(y)\) independent of \(x\), by
Lemma~\ref{lem:cup}. Any height-one prime containing \(Q\)
comes from a prime factor in \(k[[U^\vee]]\), since these
factors remain prime on adjoining formal variables. If it
contained all the other equations, this factor would divide
all \(zy_i\) on the grading line, impossible for \(r\ge2\).
This gives codimension two.
\end{proof}

The cutoff concerns cohomological degrees. The order of Taylor
expansion in the degree variables is controlled separately by the
parameter ideal in the proof of Theorem~\ref{thm:matrix}. In
particular, the bound \(n=r\) does not discard the degree \(-2\)
generators when \(r\ge2\).

\begin{corollary}[Two necessary conditions]\label{cor:exclude}
If \(C_\sigma\ne0\), then \(s\ge l\) and \(r\ge2l\).
If \(N=0\) then
\[
                  \msp(\sigma)=
                    \begin{cases}
                    1&\text{if }Z\text{ is finite},\\
                    0&\text{otherwise}.
                    \end{cases}
\]
In particular this alternative holds if the adjoint local system
is pure of weight zero.
\end{corollary}

\begin{proof}
At \(j=-l\) the summand in \eqref{eq:matrix} requires
\(l\le c\le s\) and \(a+2b=r-l-c\ge0\). For \(l=0\) the
connected centralizer is trivial. The grading of
Lemma~\ref{lem:weights} forces \(r=s=0\), leaving the single
invariant copy of \(k\) in degree zero. For an adjoint-pure
system the eigenvalues on \(H^2\) have weight two, so none
equals one.
\end{proof}

\section{Incidence and the elliptic Arthur enhancement}\label{sec:res}

We compute the first differential of the dualizing complex after
filtering by degree in \(y\). Its support will produce the
\(\SL_2\) of the parameter and determine which determinant
divides the surviving polynomial.

\subsection{Two opposite spaces}
Let \(H\) be the full centralizer in \(D\) of the geometric
image, \(\frh=\Lie H\), and \(\theta\) the action of the Frobenius
matching on \(\frh\). Write \(\frh_\alpha\) for the eigenspace
of \(\theta\) at \(\alpha\). The group \(H\) is reductive, and
\(\theta\) is semisimple by the argument before
Lemma~\ref{lem:weights}. The Killing form restricts nondegenerately
to \(\frh\) by reductivity of the geometric image. It identifies
the two opposite eigenspaces as duals. Poincar\'e duality then gives,
as \(Z\)-modules,
\begin{equation}\label{eq:opposite}
       \frh_1=\frz,\qquad
       W_2\xto{\ \sim\ }N\isom\frh_{q^{-1}}(-1),\qquad
                            N^\vee\isom\frh_q(1).
\end{equation}
We suppress Tate value lines in \(Z\)-module formulas by choosing
a basis when evaluating a pairing. We call the case \(N\ne0\)
\emph{resonant}. In this case the cotangent complex at \(\sigma\)
has a nonzero term in cohomology degree \(-2\).

\begin{lemma}\label{lem:orbits}
The group \(Z^\circ\) has finitely many orbits on
\(\frh_{q}\) and on \(\frh_{q^{-1}}\).
If \(Z^\circ=T\) is a torus, all the weights of \(N\), counted
with multiplicity, are linearly independent over \(\Q\).
In particular \(s\le l\).
\end{lemma}

\begin{proof}
Put \(c=q\) or \(q^{-1}\). In a faithful representation of \(D\)
any \(e\in\frh_c\) is conjugate to \(ce\). Its finite set of
eigenvalues is therefore zero, since \(c\) has infinite order.
Thus \(e\) is nilpotent in the reductive Lie algebra \(\frh\),
including vanishing of the toral part. There are finitely many
nilpotent \(H\)-orbits. At a point \(e\) the tangent to the
intersection of its orbit with \(\frh_c\) is contained in
\[
                  [\frh,e]\cap\frh_c=[\frh_1,e].
\]
The equality follows by decomposing \(\frh\) under \(\theta\).
This space is already the tangent to the \(Z^\circ\)-orbit.
Hence the dimension of that smooth orbit attains both the local
dimension and the tangent dimension. The local ring is regular
and the orbit contains an open neighbourhood of \(e\) in the
intersection. The orbits are open there, so quasi-compactness
gives finiteness.

For a torus, a vector with all its weight coordinates nonzero
has orbit of dimension the rank of the list of weights. A finite
union of orbits covering the vector space forces this rank to be
its dimension. Apply this to \eqref{eq:opposite}.
\end{proof}

\subsection{Incidence and the degree-zero edge}\label{sec:inc}

Write \(E=N^\vee=\frh_q\), \(d=\dim\frz\), and
\(L_e(x)=[x,e]\). In the polynomial ring
\(S=k[\frz\times E]\) form
\[
 \mathcal I=\{(x,e):L_e(x)=0\},\qquad
 B_{\mathcal I}=S/(L_e(x)),\qquad
 \widehat B_{\mathcal I}=R\otimes_{k[\frz]}B_{\mathcal I}.
\]
The ideal uses all \(s\) coordinates of the bracket. We retain
the scheme structure. The subscript \(b\) on either ring denotes
the part of polynomial degree \(b\) in \(e\).

\begin{lemma}[Incidence components]\label{lem:inc}
The equations of \(\mathcal I\) form a regular sequence. Its
components are the closures of the incidence bundles over the
\(Z^\circ\)-orbits in \(E\), each of dimension \(d\). There are
no embedded associated primes.
\end{lemma}

\begin{proof}
Over an orbit \(\mathcal O\) the fibre is the stabilizer Lie algebra
\(\frz_e\). The bundle is irreducible of dimension
\(\dim\mathcal O+\dim\frz_e=d\). Lemma~\ref{lem:orbits} gives a
finite stratification. The closures are distinct since each
stratum is open in its own closure and the strata are disjoint.
The ideal has height \(s\) in a regular ring of dimension \(d+s\).
Thus its \(s\) generators give a complete intersection, which is
Cohen--Macaulay and unmixed. The Koszul resolution remains exact
after flat extension in \(x\).
\end{proof}

\begin{proposition}[First differential]\label{prop:edge}
For \(m\ge0\) put
\[
 T^m=\left(\det U^\vee\otimes\Sym^m U^\vee\otimes
 \bigoplus_{a+2b=r+m}\bigwedge^a W_1\otimes
                   (\widehat B_{\mathcal I})_b\right)^Z .
\]
There are natural identifications in the chosen coordinates
\begin{equation}\label{eq:edge}
 M_\sigma=\ker(T^0\xto{\partial}T^1),\qquad
 C_\sigma=\ker\big(T^0[\frq^\infty]\xto{\partial}
                                  T^1[\frq^\infty]\big).
\end{equation}
Here \(M_\sigma\) is as in Proposition~\ref{prop:completion}, and
brackets denote elements annihilated by a power of the indicated
ideal. The map \(\partial\) is induced by the two terms in
\eqref{eq:model} linear in \(y\).
\end{proposition}

\begin{proof}
Filter \(C^\bullet\) decreasingly by degree \(m\) in \(y\).
The transpose of \([x,\eta]\) preserves \(m\). The transposes
of \(A_1(x)y\) and \(-B(i(x)y,j_W\xi)\) raise it by one, and that
of the equation for \(\eta\) raises it by two. This uses the
\(B_0\)-linear dual of Section~\ref{sec:duality}.

Identify symmetric duals with polynomials by the differentiation
pairing. The degree-preserving part deletes one exterior \(W_2\)
factor \(w\) and multiplies by
\(\langle e,[x,w]\rangle=-\langle[x,e],w\rangle\), with the
exterior sign. Thus it is the Koszul differential of
Lemma~\ref{lem:inc}. More precisely, keep \(a\) and \(k'=b+c\)
fixed in \eqref{eq:matrix}. Then
\[
         m=a+2k'-r,\qquad j=m-c,\qquad b=k'-c .
\]
The full homogeneous Koszul strand of degree \(k'\) occurs,
with exterior degree \(c\) in cochain degree \(m-c\). Its only
cohomology is at \(c=0\). Taking covariants commutes with the
calculation by the finite-jet argument of
\eqref{eq:completionchain}. Consequently the spectral sequence has
\[
              E_1^{m,n}=0\ (n\ne0),\qquad E_1^{m,0}=T^m .
\]
Each degree \(j\) uses only \(0\le m=j+c\le j+s\).
The filtration is finite in every degree, and \(d_i\) for \(i>1\)
has target off the single row. No map enters \(T^0\), and no other
filtration piece contributes to total degree zero. This proves
the first equality, including its module structure under \(R^Z\).
Now use \eqref{eq:torskernel} and left exactness of the torsion
functor. In particular a vector killed by the first differential
in \eqref{eq:edge} always lifts to cohomology, even in the presence
of the quadratic term in \(d\eta\).
\end{proof}

\subsection{Elliptic Arthur enhancement}\label{sec:arth}
Fix the square root of \(q\) of Section~\ref{sec:inputs}.
By an elliptic Arthur enhancement we mean commuting factors
\(\rho:\Pi\to D(k)\) and \(\phi:\SL_2\to D\), with \(\rho\)
semisimple, arithmetic and pure of weight zero, \(\phi\) algebraic,
and \(Z_D(\rho,\phi)/Z(D)^\circ\) finite, such that
\begin{equation}\label{eq:arthur}
 \sigma(\gamma)=\rho(\gamma)\lambda(q^{\deg\gamma/2}),\qquad
 \lambda(t)=\phi(\operatorname{diag}(t,t^{-1})).
\end{equation}
Let \(h_0\in\frz\) denote the differential of the grading of
Lemma~\ref{lem:weights} divided by the common factor. It is
central in \(\frz\), acts by \(2,-2\) on \(E,N\), and by \(-1\)
on \(U,W_1\).

\begin{theorem}[Enhancement criterion]\label{thm:arthur}
One has \(s\le d\). The following conditions are equivalent.
\begin{enumerate}
\item Some \(e\in E\) has \(\frz_e\) contained in the nilpotent
cone of \(\frz\), including zero central component.
\item \(s=d\).
\item There is an elliptic Arthur enhancement of \(\sigma\).
\end{enumerate}
When they hold, the elements in the first condition form the
open orbit, their Lie stabilizers are zero, and the enhancement
is unique up to \(Z^\circ\)-conjugacy. Nonzero \(C_\sigma\)
implies these conditions.
\end{theorem}

\begin{proof}
The open orbit gives \(s\le d\), and equality gives a point with
zero Lie stabilizer. We explain why even a stabilizer consisting
of nilpotents suffices.

Suppose \(e\) satisfies the first condition. The element \(h_0\)
is orthogonal to \(\frz_e\) for the Killing form of \(\frd\).
Indeed the adjoint endomorphism of each \(v\in\frz_e\) is nilpotent
and commutes with \(\operatorname{ad}h_0\), so their product has
trace zero. By \eqref{eq:opposite} and invariance, the image of
\([e,-]:\frh_{q^{-1}}\to\frz\) is exactly this orthogonal complement.
Choose \(f\) with \([e,f]=h_0\). Then
\[
               [h_0,e]=2e,\qquad [h_0,f]=-2f.
\]
Integrate the triple to \(\phi:\SL_2\to H^\circ\), taking the
trivial map for the zero triple. The matching fixes \(h_0\) and
scales \(e,f\) by \(q,q^{-1}\). Thus \(\lambda\) centralizes
\(\sigma\) and the correction in \eqref{eq:arthur} defines a
homomorphism \(\rho\) commuting with \(\phi\). It extends
continuously since \(q^{1/2}\) is an \(\ell\)-adic unit. The
corrected image is reductive in Zariski closure: in each
\(\lambda\)-weight space it acts by a scalar degree twist of a
semisimple representation.

The Lie algebra of \(Z_D(\rho,\phi)/Z(D)^\circ\) is precisely \(\frz_e\).
Indeed every element of \(\frz_e\) has \(h_0\)-weight zero and is
killed by raising, hence belongs to trivial \(\llg\)-strings.
The converse follows from \eqref{eq:arthur}. The common centralizer
is reductive since the two reductive images commute. A reductive
Lie subalgebra consisting of nilpotents is zero. Thus
\(\frz_e=0\), so \(d=s\), and \(e\) is in the open orbit.
The centre of the closure of \(\rho\) lies in the common
centralizer. It is finite: after central normalization the
abelian image is finite, and \(T_c\to D_a\) has finite kernel.
Every simple constituent therefore has finite-order determinant,
and purity of weight zero follows from
\cite[Theorem~VII.6(ii)]{LL}. This proves existence with the
required normalization.

Conversely, in any enhancement the diagonal cocharacter is
determined in a faithful representation by a single Frobenius
\(F_u\). Its weight-\(j\) subspace is the sum of the generalized
eigenspaces of \(\sigma(F_u)\) having absolute value
\(q^{j\deg u/2}\), since the commuting pure factor has eigenvalues
of absolute value one. Hence \(\lambda\) centralizes \(Z\).
The raising element belongs to \(E\), and its stabilizer Lie algebra
in \(\frz\) again consists of trivial strings, so is zero by
ellipticity. It follows that \(s=d\). Any two raising elements
are in the unique open orbit. Once they coincide, the diagonal
is already fixed and \([e,-]:\frh_{q^{-1}}\to\frz\) is invertible.
This determines the lowering element and both factors.

Finally let \(\mathfrak n_0\subset k[\frz]\) be generated by the
positive-degree polynomial \(Z\)-invariants. Its zero set is the
nilpotent cone, since the finite component quotient has the same
null cone as the connected adjoint action. The extensions of
\(\mathfrak n_0\) and \(\frq\) to \(R\) have the same radical by
the parameter property of \eqref{eq:parameters}.
For each homogeneous part of the incidence ring, torsion commutes
with flat extension to \(R\): the annihilator of each ideal power
is a finite kernel, and one takes their increasing union.
If \(C_\sigma\ne0\), \eqref{eq:edge} therefore forces
\(B_{\mathcal I}[\mathfrak n_0^\infty]\ne0\). An associated prime
of this submodule is a component prime by Lemma~\ref{lem:inc}.
Its whole component lies over the nilpotent cone. Over the
corresponding orbit every element of \(\frz_e\) is nilpotent.
This proves the first condition without having chosen an orbit
in advance.
\end{proof}

\begin{corollary}[Root count]\label{cor:roots}
Test the absolute values at \(F_u\) in a faithful representation.
Nonintegral weights exclude occurrence. Otherwise let
\(K=Z_D(\rho)\) for the normalized parameter obtained from these
weights and write \(\mathfrak k_j\) for the \(\lambda\)-grading of
\(\Lie K\). The enhancement condition is
\[
  0=d-s=\dim\mathfrak k_0-\dim\mathfrak k_2
   =\rk K^\circ+\#\{\alpha:\langle\alpha,\lambda\rangle=0\}
                    -\#\{\alpha:\langle\alpha,\lambda\rangle=2\}.
\]
Roots are taken in \(K^\circ\) with respect to a maximal torus
containing \(\lambda\).
\end{corollary}

\begin{proof}
The weight functional in Lemma~\ref{lem:weights} is integral
when its values on the weights of a faithful representation are
integral, since these generate the torus character lattice. It
gives the cocharacter above and a pure normalization by the same
degree-twist argument. On the geometric centralizer, the corrected
matching has eigenvalues of absolute value one. Thus the original
eigenvalues \(1,q\) require weights \(0,2\), respectively, and the
corrected matching must act there with eigenvalue one. This
identifies \(\frz,E\) with \(\mathfrak k_0,\mathfrak k_2\).
Counting root spaces gives the formula.
\end{proof}

\subsection{Cup pairing on the open orbit}
Suppose \(s=d\). For \(e\in E\) set
\begin{equation}\label{eq:vary}
   \beta_e(u,w)=\langle e,B(u,\widetilde w)\rangle
               =\langle [e,u],\widetilde w\rangle_X,
   \qquad (u,w)\in U\times W_1 .
\end{equation}
Here \(\widetilde w\) represents \(w\) and the last pairing uses
the invariant form and the trace of the curve. The identity follows
from invariance. Since \(Fu=u\) and \(Fe=qe\), the right side
kills \((F-1)H^1\) in its second entry. In particular the
specialization at \(x=0\) of the mixed term in \(d\zeta\) gives
this pairing up to sign, independently of the splitting.

\begin{lemma}[Perfect cup pairing]\label{lem:cup}
For \(e\) in the open orbit, \(\beta_e:W_1\to U^\vee\)
is an isomorphism.
\end{lemma}

\begin{proof}
The triple of Theorem~\ref{thm:arthur} acts on \(H^1\). Raising
is an isomorphism from weight \(-1\) to weight \(1\) by
decomposition into simple strings. In particular it is injective
on \(U\), with image in \(\ker(F-q\mid H^1)\). The latter space
pairs perfectly with \(W_1\), since the adjoint of \(F-1\) for
the \(q\)-similitude on \(H^1\) is \(qF^{-1}-1\).
Its dimension is \(r\), so the injection is onto. Apply
\eqref{eq:vary}.
\end{proof}

\section{Cuspidal multiplicity from two determinants}\label{sec:det}

Suppose \(s=d\). In determinant bases put
\[
             J(e)=\det L_e,\qquad \Delta(e)=\det\beta_e.
\]
Both are nonzero on the open orbit by Theorem~\ref{thm:arthur}
and Lemma~\ref{lem:cup}. The first measures extension across the
boundary of that orbit.

\subsection{Torsion on the incidence}

\begin{lemma}\label{lem:detann}
In the grading by polynomial degree in \(e\),
\begin{equation}\label{eq:ann}
 \widehat B_{\mathcal I}[\frq^\infty]
    =\operatorname{ann}_{\widehat B_{\mathcal I}}(x)
    =J\,k[E].
\end{equation}
The ideal \((x)\) uses all linear coordinates of \(\frz\).
The right side carries its action as a subspace of \(k[E]\).
\end{lemma}

\begin{proof}
Work first in \(B_{\mathcal I}\) with \(\mathfrak n_0\) as in
Theorem~\ref{thm:arthur}. Of all the components, only the one
over the open orbit is supported above the nilpotent cone.
Indeed the stabilizer test in that theorem forces the orbit to
be open. Restriction of torsion to \(J\ne0\) is injective:
a nonzero kernel would have an associated prime both supported
over the cone and containing \(J\), impossible by
Lemma~\ref{lem:inc}. On \(J\ne0\) the equation \(L_e x=0\)
gives \(x=0\) scheme-theoretically. Thus \((x)\) kills the
torsion. The converse follows from \(\mathfrak n_0\subset(x)\).

To compute the annihilator exactly, write \(B'=S/(L_e x)\)
and \(A'=S/(x)=k[E]\) in this proof. Both defining sequences
are regular of length \(d\). In determinant bases, the map
\[
 \Hom_{B'}(A',B')\longrightarrow B',\qquad f\longmapsto f(1),
\]
identifies with
\[
 \Ext^d_S(A',S)\longrightarrow\Ext^d_S(B',S)
\]
induced by \(B'\to A'\). Indeed
\(\RHom_S(B',S)=B'[-d]\) in these bases, and adjunction gives
the identification naturally in the first variable. The map of
Koszul resolutions sends each generator for \(L_e x\) to its
linear combination of generators for \(x\). Its top exterior
map is \(J\). Hence the image is \(J\,k[E]\), with no division
by a function on the boundary. Evaluation at \(x=0\) embeds this
image in \(k[E]\), since \(J\ne0\). This last map is equivariant
without a choice of determinant bases. Flat extension as in
Theorem~\ref{thm:arthur} preserves the equalities and leaves
modules killed by \((x)\) unchanged.
\end{proof}

\subsection{Occurrence and excursion action}

\begin{proof}[Polynomial realization in Theorem~\ref{thm:det}]
The case \(s\ne d\) follows from Theorem~\ref{thm:arthur}.
Assume \(s=d\). In \eqref{eq:edge}, taking parameter torsion
commutes with fixed vectors, since the parameters are invariant.
By Lemma~\ref{lem:detann} the coefficients are polynomials
divisible by \(J\), and every differential coefficient can be
evaluated at \(x=0\). In particular \(A_1(0)=0\).
The part left in \(\partial\) is contraction by \(\beta_e\)
on the exterior \(W_1\) factor. At each point of the open orbit
it is, in exterior degree \(a>0\), the map
\[
  \bigwedge^a W_1\longrightarrow
       U^\vee\otimes\bigwedge^{a-1}W_1
\]
obtained by exterior comultiplication followed by \(\beta_e\)
on the first factor. It is injective: use Lemma~\ref{lem:cup}
and then exterior multiplication, which gives \(a\) times the
identity. A polynomial tensor vanishing on the open orbit is zero.
Distinct \(a\)'s have distinct targets. Hence precisely \(a=0\)
survives. There is no further differential by
Proposition~\ref{prop:edge}. The degree constraint is \(2b=r\),
giving
\begin{equation}\label{eq:detline}
 C_\sigma\isom
     \left(\det U^\vee\otimes J\,k[E]_{r/2-d}\right)^Z .
\end{equation}
The edge map is linear for simultaneous functions. Their action
on the right is evaluation at \(x=0\) by \eqref{eq:degree} and
\eqref{eq:ann}. Thus every excursion acts by its prescribed scalar.

It remains to evaluate the fixed space. Fix a generator of
\(\det U^\vee\). A polynomial \(P\) giving an invariant tensor
must transform in \(k[E]\) by the character \(\det U\).
Such a polynomial is determined by its value at one point of the
open orbit, giving dimension at most one. Since \(U\) and \(W_1\)
are the kernel and cokernel of an equivariant endomorphism, they
are isomorphic as \(Z\)-modules by complete reducibility.
Taking determinants in \eqref{eq:vary} therefore shows that
\(\Delta\), as a polynomial, has character \((\det U)^2\).
Consequently \(P^2\) must be a nonzero constant times \(\Delta\)
if \(P\ne0\).

Conversely, if \(\Delta=J^2 Q^2\) in \(k[E]\), then \(P=JQ\)
has degree \(r/2\), and every translate of \(P\) equals
\(\pm\det U(g)\,P\), for the translating element \(g\in Z\).
This follows by squaring in the domain \(k[E]\). On tensoring
with \(\det U^\vee\) the resulting character has square one,
so factors through \(Z/Z^\circ\). It is independent of the choices
of bases and square root. Its triviality gives the fixed tensor.
Section~\ref{sec:centralvalues} proves that the square root exists
before the divisibility test and that this sign is always trivial.
\end{proof}

\paragraph{Degree minus two on the surviving edge.}
When \(d=s>0\) and a cusp occurs, its entire edge in
\eqref{eq:edge} has exterior \(W_1\)-degree zero and
polynomial degree \(b=r/2\ge d\) in \(E\). In fact the
contraction just proved removes every positive exterior
degree. These polynomial factors are dual to the degree
\(-2\) generators in \eqref{eq:model}. The smaller number
\(r/2-d\) is the degree left after factoring out \(J\).
The reduced Koszul computation can display that smaller
number, as it does in Section~\ref{sec:sextic}.

\begin{corollary}[Boundary orders]\label{cor:orders}
For every irreducible factor \(D_0\) of \(J\) let
\(j_0=\operatorname{ord}_{D_0}J\),
\(m_0=\operatorname{ord}_{D_0}\Delta\).
The polynomial test is equivalent to
\[
                         m_0\ge2j_0,\qquad m_0\equiv0\pmod2
                  \quad\text{for every }D_0 .
\]
When it passes, the remaining sign is trivial precisely when
\(\det U\) is trivial on the finite stabilizer \(Z_e\) at one
point of the open orbit.
\end{corollary}

\begin{proof}
The locus \(J\ne0\) is exactly the open orbit, on which
\(\Delta\) has no zero. Unique factorization and algebraic
closedness give the two order conditions. Since \(Z^\circ\)
acts transitively on that orbit, \(Z=Z^\circ Z_e\). The polynomial
\(P\) of the proof is nonzero at \(e\), so its line has trivial
character on \(Z_e\). The determinant twist supplies the remaining
character.
\end{proof}

\subsection{Occurrence from isotropy characters}\label{sec:isotropy}

There is also a test requiring no choice of cup matrices. Put
\(\chi_U=\det U^\vee\) as a character of \(Z\). Retain \(s=d\),
write \(\mathcal O\subset E\) for the open orbit and fix
\(e_*\in\mathcal O\). For every irreducible boundary divisor
\(D_0\subset E\setminus\mathcal O\), take \(e_0\) in its dense
\(Z^\circ\)-orbit. Such an orbit exists by Lemma~\ref{lem:orbits}.
Let \(T_0=Z_{e_0}^\circ\) and denote by \(\alpha_0\) its character
on \(E/[\frz,e_0]\).

\begin{theorem}[Isotropy test]\label{thm:isotropy}
Each \(T_0\) is a one-dimensional torus, \(\alpha_0\ne0\), and
\(J\) has order one on every boundary divisor. In additive
character notation,
\begin{equation}\label{eq:isotropy}
 \boxed{\quad \msp(\sigma)=1
   \ \Longleftrightarrow\
   \chi_U|_{Z_{e_*}}=1\ \text{ and }\
   \chi_U|_{T_0}\in\Z_{\ge1}\alpha_0
                          \ \text{for every }D_0 .\quad}
\end{equation}
Here \(1\) denotes the trivial character on the finite stabilizer.
The polynomial of the cuspidal line, up to scale, is
\(\prod_{D_0} f_{D_0}^{\,n_0}\), where \(f_{D_0}\) cuts out
\(D_0\) irreducibly and \(\chi_U|_{T_0}=n_0\alpha_0\).
\end{theorem}

\begin{proof}
The orbit of \(e_0\) has codimension one, so \(T_0\) has
dimension one. A connected unipotent stabilizer would have zero
Lie algebra by the proof of Theorem~\ref{thm:arthur}. Thus \(T_0\)
is a torus. Choose a stable complement \(kv\) to \([\frz,e_0]\)
in \(E\). The action map
\[
           Z^\circ\times\mathbf A^1\longrightarrow E,\qquad
                   (g,t)\longmapsto g(e_0+tv)
\]
has surjective differential at \((1,0)\), so its image meets
\(\mathcal O\). A trivial normal character would give a
positive-dimensional stabilizer throughout the image. Therefore
\(\alpha_0\ne0\), and transitivity of \(T_0\) on \(kv\setminus0\)
puts every \(e_0+tv\) for \(t\ne0\) in \(\mathcal O\).

Choose a basis of \(\frz\) starting with a generator \(x_1\) of
\(\Lie T_0\). The first column of \(L_{e_0+tv}\) is
\(t[x_1,v]\), with nonzero normal coefficient. The remaining
columns span the tangent space at \(t=0\). Thus \(J\) has a
simple zero on the transverse line. The point \(e_0\) is smooth
on \(D_0\) and lies on no other boundary divisor, since the
excluded proper closed subsets are \(Z^\circ\)-stable.
Consequently \(J\) is a scalar times the product of the
distinct \(f_{D_0}\).

For a generator of \(\det U^\vee\), the invariant tensor
condition on the polynomial factor reads
\(P(ge)=\chi_U(g)P(e)\). On the open orbit a nonzero such
function exists exactly when \(\chi_U|_{Z_{e_*}}=1\).
Indeed the character then descends along
\(Z\to Z/Z_{e_*}=\mathcal O\), giving a regular unit on
\(\mathcal O\). Regard it as a rational function on \(E\).
Writing the two characters on \(T_0\) as powers \(a\ne0,b\)
gives
\[
             P(e_0+u^atv)=u^bP(e_0+tv).
\]
On the punctured line this unit is a constant times \(t^{n_0}\),
so \(a n_0=b\). Transversality identifies \(n_0\) with
\(\operatorname{ord}_{D_0}P\). The character on the open
stabilizer thus already enforces integrality of all the ratios.

Since \(k[E]\) is factorial, \(P/J\) is polynomial exactly when
every \(n_0\ge1\). The central grading acts on \(E\) with weight
two and on \(\det U^\vee\) with weight \(r\), up to the same
positive multiple. Thus \(P\) has degree \(r/2\) whenever it
extends. This proves \eqref{eq:isotropy} by \eqref{eq:detline},
including the empty product when \(d=0\).
\end{proof}

In particular the data of \(E\) as a \(Z\)-module and the
character \(\chi_U\) suffice for the multiplicity. When the
open-stabilizer condition holds, the boundary condition is
equivalent to \(\beta_{e_0}\) losing rank on each divisor:
\(\Delta\) is proportional to \(P^2\) on the open orbit,
so its boundary order is exactly \(2n_0\).

\subsection{Central values and root numbers}\label{sec:centralvalues}

Use the enhancement \((\rho,\phi)\) of Theorem~\ref{thm:arthur}
with raising element \(e_*\), and let \(\frd_i\) be the
\(\lambda\)-weight \(i\) part of \(\frd\), equipped with the
weight-zero action of \(\rho\). Write \(S_*=Z_{e_*}\). For each
boundary orbit representative \(e_0\) of
Theorem~\ref{thm:isotropy} and each \(g\in S_*\) define
\[
 K_{D_0}=\ker\big([e_0,-]:\frd_{-1}\longrightarrow\frd_1\big),
 \qquad V_g^-=\ker(g+1\mid\frd_{-1}).
\]
These are Weil systems. Indeed \(E=(\frd_2)^\rho\) by
Corollary~\ref{cor:roots}, and \(\lambda\) centralizes \(Z\)
by the proof of Theorem~\ref{thm:arthur}. In particular
\(S_*\) commutes with \(\rho\). Changing \(e_0\) in its orbit
preserves the isomorphism class of \(K_{D_0}\).

Write \(L(X,M,1/2)\) for the value of the unramified
\(L\)-function at \(T=q^{-1/2}\), with the fixed square root.
For a symplectic weight-zero system write \(\varepsilon(X,M)\)
for its sign under the self-dual functional equation centered
there. The zero system has value and sign one.

\begin{theorem}[Boundary central zeros]\label{thm:central}
When \(s=d\), the spherical cuspidal multiplicity is one exactly
when
\begin{equation}\label{eq:Lcriterion}
     L(X,K_{D_0},1/2)=0\qquad\text{for every boundary divisor }D_0.
\end{equation}
For every \(g\in S_*\) the identity
\(\chi_U(g)=\varepsilon(X,V_g^-)=1\) holds independently of
the boundary condition.
\end{theorem}

\begin{proof}
\emph{Central value.}
Put \(M_i=H^1(X_{\overline{\F}_q},\frd_i)\), with normalized
Frobenius \(A_i'=q^{-1/2}F\) for the \(\rho\)-system.
Purity gives \(U=\ker(A_{-1}'-1)\) on \(M_{-1}\).
Poincar\'e duality identifies \(\ker(A_1'-1)\) on \(M_1\)
with \(W_1^\vee\). By \eqref{eq:vary} the transpose of
\(\beta_{e_0}\) is the map on these fixed spaces induced by
\([e_0,-]\). Before taking cohomology the kernel and image
split equivariantly, since the closure of \(\rho\) is reductive.
Consequently
\[
 \ker\beta_{e_0}^\vee
  \isom H^1(X_{\overline{\F}_q},K_{D_0})^{q^{-1/2}F=1}.
\]
This uses only left exactness of fixed vectors. For a pure
weight-zero system \(M\), the cohomological formula
\cite[Tag 03V0]{Stacks} reads
\[
 L(X,M,T)=\prod_{i=0}^2
  \det(1-TF\mid H^i(X_{\overline{\F}_q},M))^{(-1)^{i+1}}.
\]
At the central point the factors in degrees zero and two are
nonzero by weights. The condition in \eqref{eq:Lcriterion} is
therefore exactly rank loss at every boundary divisor.

\emph{Sign and Jordan blocks.}
For a symplectic pure weight-zero system \(M\), the alternating
coefficient form and cup product give a symmetric perfect pairing
on \(W=H^1(X_{\overline{\F}_q},M)\) preserved by
\(A=q^{-1/2}F\). We claim
\begin{equation}\label{eq:parity}
   \varepsilon(X,M)=(-1)^{\dim\ker(A-1)} .
\end{equation}
Indeed, by the product formula above the central order equals
the dimension of the generalized \(1\)-eigenspace \(W_{(1)}\).
Duality pairs the degree-zero and degree-two factors and makes
the middle eigenvalues reciprocal in the centered variable
\(z=q^{1/2}T\). Reversing the determinants thus gives the
functional equation under \(z\mapsto z^{-1}\), up to a monomial
in \(z\) and its constant sign. Comparing leading terms at \(z=1\)
gives the sign \((-1)^{\dim W_{(1)}}\).
The generalized eigenspaces for eigenvalues \(a,b\) are
orthogonal unless \(ab=1\), so \(W_{(1)}\) is nondegenerate.
On it \(\log A\) is skew-adjoint and has the same kernel as
\(A-1\). Its rank is even since the associated bilinear form
is alternating. This proves \eqref{eq:parity}.

Now \(\frd_{-1}\) carries the symplectic form
\((u,v)\mapsto\kappa([e_*,u],v)\), where \(\kappa\) is the
Killing form. Invariance makes it alternating and raising is an
isomorphism between weights \(-1,1\), so it is perfect.
It is preserved by \(\rho\) and \(S_*\). Each \(g\in S_*\)
has finite order. On \(M_{-1}\), the eigenspaces of \(g\) with
distinct reciprocal eigenvalues are perfectly paired, with
inverse transpose normalized Frobenius actions. Their fixed
dimensions agree and their determinants on \(U\) cancel.
The \(+1\)-part contributes one. The \(-1\)-part comes from
the symplectic summand \(V_g^-\), hence
\[
   \chi_U(g)=(-1)^{\dim H^1(X_{\overline{\F}_q},V_g^-)^{q^{-1/2}F=1}}
          =\varepsilon(X,V_g^-).
\]
This applies also to elements of order greater than two.

\emph{Triviality in the unramified setting.}
We use the correction credited to Daniel Li-Huerta in
\cite[Acknowledgments]{Raskin}. For a symplectic lisse system
\(M\) on the whole projective curve, every normalized local
epsilon factor is one. Indeed choose a nonzero rational
differential. In the unramified local formula the unit factor
is a power of \(\det M(F_v)\), which equals one. The remaining
norm factors are positive and the local conductor of the system
is zero. Laumon's product formula
\cite[\S3.1.5 and Theorem~3.2.1.1]{Laumon} gives
\(\varepsilon(X,M)=+1\). In particular \(\chi_U|_{S_*}=1\).
Theorem~\ref{thm:isotropy} and the boundary rank criterion prove
\eqref{eq:Lcriterion}.
\end{proof}

\begin{proof}[Conclusion of Theorems~\ref{thm:reverse} and~\ref{thm:det}]
By Theorem~\ref{thm:arthur}, occurrence forces \(s=d\), which
is equivalent to existence of the unique elliptic enhancement
up to \(Z^\circ\)-conjugacy. Assume this equality. Since
\(\chi_U|_{S_*}=1\), the function \(P(ge_*)=\chi_U(g)\)
is a regular unit on the open orbit. There \(P^2\) is proportional
to \(\Delta\), since their pointwise characters agree.
After rescaling, \(P^2=\Delta\) in the function field. The
polynomial ring \(k[E]\) is integrally closed, so \(P\) is
polynomial. Its transformation law holds everywhere by density.
Thus \eqref{eq:detline} gives one eigenline exactly for \(J\mid P\).
The equivalent central-zero test is Theorem~\ref{thm:central}.
\end{proof}

\begin{corollary}[Even boundary orders of vanishing]\label{cor:evenboundary}
Each \(K_{D_0}\) admits an invariant symplectic form.
The order of its central \(L\)-value and the dimension of
\(\ker\beta_{e_0}^\vee\) are even.
\end{corollary}

\begin{proof}
On \(W=\frd_{-1}\), \(K_{D_0}\) is the radical of the alternating
form \(\kappa([e_0,-],-)\), since the Killing pairing between
opposite grades is perfect. The quotient is symplectic, and
so is \(W\) by using \(e_*\). In the semisimple category of
\(\rho\)-representations, a module admits a perfect invariant
alternating form precisely when dual non-self-dual multiplicities
balance and orthogonal simple types have even multiplicity.
These conditions pass to the difference of the two multiplicity
lists, hence to \(K_{D_0}\). The root number is therefore one.
Apply the parity argument of \eqref{eq:parity} and the fixed-space
kernel calculation.
\end{proof}

There is also a test without extracting a square root. When
\(s=d\), the divisor of \(J\) is reduced and \(\Delta\) is
invertible on the open orbit. Since \(\Delta\) is a square,
\[
 C_\sigma\ne0\quad\Longleftrightarrow\quad J\mid\Delta
 \quad\Longleftrightarrow\quad
 \operatorname{rad}(\Delta)=J\quad\text{up to a scalar}.
\]
Here the radical denotes the product of the distinct irreducible
factors. In particular a nontrivial Arthur \(\mathrm{SL}_2\)
acting through \(\mathrm{PGL}_2\) on the adjoint representation
cannot give a cusp. All its weights are even, so the weight
\(-1\) space vanishes and \(\Delta=1\), whereas the raising
element gives \(d=s>0\).

\begin{corollary}[First powers]\label{cor:allstrict}
The image of the excursion algebra on \(C\) is reduced.
In \eqref{eq:firstfibre} and \eqref{eq:one} all equations may
be used to the first power.
\end{corollary}

\begin{proof}
The joint generalized decomposition is a direct sum of the lines
of \eqref{eq:detline}. Apply Lemmas~\ref{lem:place}
and~\ref{lem:generic} to these scalar actions. This completes
the proof of Theorem~\ref{thm:main} for every \(n\ge1\).
\end{proof}

\subsection{Specializing the separating operator}
The first-power conclusion also lets us specialize the
indeterminate of \eqref{eq:one} over the coefficient field.

\begin{corollary}[Separation over the coefficient field]\label{cor:special}
For all but countably many \(a\in k\) the locally finite part
of \(L(a)\) from \eqref{eq:one} on \(\Hcal\) is exactly \(C\).
On \(C\) it has simple spectrum and generates the excursion
image. For any prescribed \(\sigma\), after finitely many
additional exclusions the kernel of \(L(a)-L(a)(\sigma)\)
on \(\Hcal\) is \(C_\sigma\).
\end{corollary}

\begin{proof}
The compactly supported space has at most countable dimension:
there are countably many bundle classes over the finite field
by the finite-type exhaustion. Exhaust \(\Hcal/C\) by
finite-dimensional subspaces \(V_j\). In
\(\mathbf A^1\times\mathbf P(V_j)\times\mathbf P^1\) impose
\(sL(a)v=t v\) at \((a,[v],[s:t])\), using the finite span of
\(V_j\) and its coefficient images. This is closed and its
projection to the affine line is closed by properness.
The fibre over zero is empty by Proposition~\ref{prop:extreme},
including the case \(s=0\). Thus the projection is finite.
Outside the countable union the quotient has no eigenvector,
so it has no nonzero finite-dimensional invariant subspace.
The field \(k\) is uncountable. Separate the finitely many
occurring labels by excluding the roots of their pairwise
polynomial differences as in Lemma~\ref{lem:generic}.
Theorem~\ref{thm:reverse} and interpolation prove the assertions
on \(C\). For the prescribed label also exclude coincidences
with the different occurring labels.
\end{proof}

\subsection{Minimal inputs for cuspidal support}\label{sec:weak}

The full model of Theorem~\ref{thm:quad} computes both matrices
before passage to cohomology. We isolate the smaller amount of
deformation theory used by the occurrence criterion.

\begin{proposition}[Stability under higher terms]\label{prop:weak}
Keep the completed equivariant slice, its tangent spaces, degree
family and the duality calculation of Section~\ref{sec:local}.
For the occurrence and excursion calculation it suffices to know
the linearized matching on geometric \(H^2\) along the degree
family and the mixed primary obstruction at the origin.
\end{proposition}

\begin{proof}
Take minimal free coordinates as in \eqref{eq:model}. Such
coordinates can also be obtained by resolving the completed
slice freely, splitting the linear differential at the origin
equivariantly and eliminating the contractible pairs. For each
pair replace its second generator by the actual differential
of the first. The substitution is invertible by its linear
part, and elimination is a quasi-isomorphism on the associated
graded for the augmentation filtration, hence on completion.
Reductivity permits the splittings on finite jets. Cochain degrees
and the central weights \(0,1,1,2,2\) force
\[
 d\xi=A(x)y,\quad d\eta=Q_x(y,y),\quad
 d\zeta=M(x)\eta+B_x(y,\xi),\qquad A(0)=M(0)=0 .
\]
Along the degree family the geometric complex is constant.
Its matching is \(\exp(\operatorname{ad}x)F-1\).
Splitting the geometric cochains into cohomology and acyclic
pairs equivariantly for the geometric centralizer, the single
matching is represented up to homotopy by its maps on cohomology.
Indeed the contraction can be taken on the multiplicity complexes,
and the change \(\exp(\operatorname{ad}x)\) commutes with the
splitting. In weight two the invertible complementary blocks
cancel, since \(F\) is semisimple on \(H^2\). The remaining
block is \(\exp(\operatorname{ad}x)-1\) on \(W_2=N\).
A homotopy equivalence of the resulting minimal finite free
complexes is invertible modulo the maximal ideal and hence
invertible over \(R\). In compatible bases the unit series
\((\exp T-1)/T\) therefore normalizes \(M(x)\) to \([x,-]\).

For the mixed obstruction one input is a geometric deformation
\(u\in U\) and the other is represented in constant-field
degree one by \(w\in W_1\). Varying the adjoint coefficient
action by \(u\) changes the first face of a geometric cochain
\(w'\) by
\[
        [u(g_1),g_1w'(g_2,\ldots)] .
\]
This is the cup bracket. A further constant-field degree would
give zero, and changing the geometric representative by
\(F-1\) changes the result by \(F-1\) because \(Fu=u\).
Thus the mixed coefficient at zero is \eqref{eq:vary} up to sign.

The degree-preserving differential of
Proposition~\ref{prop:edge} is now exactly the same Koszul
differential. Its page has only one row, so \(Q_x\) cannot
contribute. The parameter torsion is zero unless \(s=d\);
when \(s=d\) it is annihilated by all \(x\) by
Lemma~\ref{lem:detann}. Thus \(A(x)\) acts by zero there and
only \(B_0(y,\xi)\) remains, where the subscript denotes
specialization at \(x=0\). This gives the same fixed tensor
and the same evaluation action.
\end{proof}

\contentsgroup{Consequences of the occurrence criterion}

\section{Boundary orders, finite tests and central descent}\label{sec:refinements}
The occurrence test uses the support of a determinant divisor.
Its orders contain more information. We compute them from the
raising map, give a finite list of systems for each dual group,
and describe how the resulting lines descend under central
isogenies.

\subsection{Boundary orders and higher lifting}\label{sec:smith}

There are three different multiplicities at a boundary.
The raising map determines all three, provided one keeps
its higher jets as well as Frobenius.

\begin{proposition}[Orders along a transverse line]\label{prop:jets}
Use the line \(e_0+tv\) of Theorem~\ref{thm:isotropy} and put
\(B(t)=[e_0+tv,-]:\frd_{-1}[[t]]\to\frd_1[[t]]\).
Let \(K_j\) consist of constant terms of vectors \(x(t)\)
such that \(B(t)x(t)=0\bmod t^j\), for \(j\ge1\).
Then \(K_1=K_{D_0}\), and these decreasing Weil subsystems
eventually vanish. Each \(K_j/K_{j+1}\) carries a perfect
invariant alternating form. Write \(A=q^{-1/2}F\) and
\(h(M)=\dim H^1(X_{\overline{\F}_q},M)^{A=1}\). Then
\[
\begin{aligned}
  2\operatorname{ord}_{D_0} P
   =\operatorname{ord}_{D_0}\Delta &=\sum_{j\ge1}h(K_j),\\
  \dim\ker\beta_{e_0}^\vee &=h(K_1),\\
  \operatorname{ord}_{s=1/2}L(X,K_1,s)
     &=\dim H^1(X_{\overline{\F}_q},K_1)_{(A=1)} .
\end{aligned}
\]
The last subscript denotes the generalized eigenspace.
Each positive Smith exponent of the cup pencil occurs with
even multiplicity. If normalized Frobenius on the cohomology
of \(K_1\) is semisimple at one, the determinant order equals
the central order exactly when the transverse derivative
induces an isomorphism from kernel to cokernel at \(t=0\).
In general the occurrence test on this divisor is equivalent to
central order at least two, even with Jordan blocks.
\end{proposition}

\begin{proof}
Decompose the source and target by simple types of the
reductive closure of \(\rho\). The pencil acts on the
multiplicity spaces and is invertible over \(k((t))\).
Take Smith form on each multiplicity space over \(k[[t]]\).
A diagonal entry \(t^a\) contributes one copy of its simple
system \(M\) to \(K_j\) exactly for \(1\le j\le a\).
The changes of basis act on multiplicities alone. Applying
normalized fixed cohomology coefficientwise therefore
repeats this entry \(h(M)\) times. By \eqref{eq:vary} and
duality the resulting matrix is the transpose of the cup
matrix, up to fixed isomorphisms. Summing valuations and
using transversality proves the first equality. The other
two follow from Theorem~\ref{thm:central}. Positivity of
the ordinary and generalized dimensions is equivalent, and
Corollary~\ref{cor:evenboundary} gives evenness.

For the pairing, use the Killing form to regard \(B(t)\) as
alternating. On \(K_j\) take the coefficient of \(t^j\) in
the pairing of two lifts satisfying the lifting condition.
Changing a lift by a multiple of \(t\) does not affect that
coefficient since pairing with the other lift already gives
a multiple of \(t^j\). This form is invariant. Over \(k[[t]]\)
split off orthogonal planes with matrices
\(t^a\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)\):
choose an entry of least valuation, absorb its unit and use
divisibility by that entry to clear both rows and columns,
then repeat. On the constant terms surviving to level \(j\)
only the planes with \(a=j\) pair nontrivially. Thus the radical
is \(K_{j+1}\). In particular all \(h(K_j)\) are even, by
semisimplicity of the coefficient category and \eqref{eq:parity}
with the unramified sign formula.

The multiplicity of the positive Smith exponent \(j\) in
the cup pencil is exactly \(h(K_j)-h(K_{j+1})\), hence even.
The proof also works on any formal arc meeting the open
orbit generically. The exponents themselves can be odd:
the sextic pencil is a scalar parameter times an invertible
matrix. Under the stated semisimplicity the central order
is \(h(K_1)\), so equality of orders requires and suffices
that all positive exponents be one. In Smith coordinates
the derivative on kernel to cokernel has precisely the
exponent-one entries invertible. Derivatives of the two
basis changes disappear on passing to kernel and cokernel.
\end{proof}

\begin{example}[Orders \(136\) and \(68\) on a cusp of split
\(\mathrm{SO}_{11}\)]\label{ex:smith}
Take \(B:x^{20}+y^{20}+z^{20}=0\) over \(\F_{19}\).
The diagonal action of \(\mu_5\) with weights \(1,-1,0\)
is free, since the only possible fixed points of a nonidentity
element are the three coordinate points. The quotient \(X\)
has genus \(1+(171-1)/5=35\). Frobenius inverts the deck
group. In the permutation system of the cover, each of the
two pairs of inverse nontrivial characters gives an irreducible
rank-two system. Twist both by the constant character with
Frobenius value \(i\), \(i^2=-1\), obtaining distinct symplectic
systems \(R,T\). Indeed a Frobenius lift acts on the fibre by
an affine involution with linear part \(-1\), so before twisting
its determinant on each pair is \(-1\).

The Hermitian norm count in the proof of
Corollary~\ref{cor:hermitian} gives \(F^2=-19\,\id\) on
\(H^1(B_{\overline{\F}_{19}},k)\). After twisting, normalized
Frobenius on either pair squares to one and exchanges two
character spaces of dimension \(2g-2=68\) each. Thus the
two central orders and fixed dimensions are all \(68\).
For \(D=\mathrm{Sp}_{10}\) take
\[
             R\boxtimes S_3\ \oplus\
             \mathbf1\boxtimes S_2\ \oplus\ T\boxtimes S_1,
       \qquad S_j=\Sym^{j-1}k^2 .
\]
This enhancement is elliptic. Both predecessors work by
Theorem~\ref{thm:strings}, and \(19>5\) verifies the group
hypotheses by Appendix~\ref{sec:grouphyp}.

The two raising coordinates are \(t e_3,u e_2\) on the
nontrivial strings. The pure types are distinct, so there
are no other coordinates. At \(t=0,\ u=1\), the cross block
from \(S_3\) to \(S_2\) in degree minus one has arrows
\(0\to-1,\ 2\to1\), and in degree one has arrows
\(-2\to-1,\ 0\to1\). Choose bases making the raising steps
one. The bracket \(e_2 X-tXe_3\) gives
\[
             \begin{pmatrix}-t&0\\1&-t\end{pmatrix}
             \quad\text{with coefficient }R^\vee\simeq R .
\]
The opposite block is determined by adjunction. The other
cross block, with coefficient \(T\), is invertible here.
The Smith exponents are \(0,2\), so \(K_1=K_2\simeq R\)
and \(K_3=0\). Thus \(\Delta\) has order \(136\) and the
central \(L\)-function has order \(68\), with semisimple
Frobenius throughout.
\end{example}

\subsection{Finite lists of boundary systems}\label{sec:atlas}

The raising kernels can be computed before choosing a curve.
The group in which one enumerates triples varies with the
centralizer of the pure image.

\begin{proposition}[Finite boundary data]\label{prop:atlas}
For fixed semisimple \(D\) there is a terminating construction
of a finite list of embedded groups \(H\subset D\), triples in
\(\Lie H\), boundary equations and \(Z_D(H)\)-modules. For
any pure elliptic enhancement one can take \(H=Z_D(\rho)\)
up to conjugation and recover the \(K_{D_0}\) by pulling back
the listed modules along \(\rho\). The list also gives the
higher \(K_j\) of Proposition~\ref{prop:jets} for chosen
transversals. This applies in particular to all exceptional
types.
\end{proposition}

\begin{proof}
Choose a faithful representation of dimension \(a\) and a
compatible compact form \(K\) over the real algebraic numbers,
using a split model and the compact conjugation. A maximal
compact of the reductive image closure is Zariski dense and
may be conjugated into \(K\). At most \(a^2\) of its matrices
span its matrix span. Hence \(H\) is the centralizer of such
a tuple, padded by identities. Polar decomposition preserves
the centralizer of a unitary tuple, so the compact centralizer
determines the complex one, including components.

There are only finitely many compact stabilizer types in the
linear representation on tuples of matrices. Remove the fixed
space and use the unit sphere for an invariant metric. All
stabilizers there are proper. A tubular neighbourhood of an
orbit has the stabilizers of the normal slice representation
up to conjugacy. Induction on dimension and then number of
components applies to its compact stabilizer, and finitely
many neighbourhoods cover the sphere. The origin adds only
the full group. On \(K^{a^2}\), conjugacy of stabilizers is
a real algebraic decision problem: ask for one element of
\(K\) conjugating the two centralizer equations into equivalent
conditions on every member of \(K\). Real quantifier elimination
with sample points thus finds a tuple outside the types
already recorded or certifies completion. Finiteness proves
termination.

For each resulting algebraic centralizer solve the triple
equations modulo \(H^\circ\)-conjugacy, including the zero
triple. The same enumeration over an algebraically closed
field terminates by finiteness of nilpotent orbits and
conjugacy of triples with fixed raising element. Keep triples
with finite centralizer in \(H\). For their grading \(\lambda\)
use \(Z=Z_H(\lambda)\) and \(E=(\Lie H)_2\), and factor the
orbit determinant \(J\). The orbit arguments apply directly:
the tangent intersection with a nilpotent orbit is the
degree-zero orbit tangent as in Lemma~\ref{lem:orbits},
and raising identifies grades zero and two by ellipticity.
On each factor choose a smooth point of orbit codimension one
off the other factors and a transverse line, by the rank and
nonvanishing conditions of Theorem~\ref{thm:isotropy}.
All these operations use polynomial equations over algebraic
numbers.

The coefficient kernels and their jet equations commute with
\(Z_D(H)\), which centralizes every chosen raising coordinate.
The Weil image lies in \(Z_D(H)\) for its own entry. Restriction
therefore gives precisely the systems asserted, and changing
the boundary point in its dense orbit conjugates the first
kernel by an element of \(H\) commuting with the Weil image.
\end{proof}

\subsection{Central isogenies and normalized descent}\label{sec:transfer}

Let \(\pi:D_1\to D_2\) be a central isogeny of connected semisimple
dual groups with kernel \(A_0\). Assume the trace comparison for
both split groups on the same curve. Fix an arithmetic lift
\(\sigma_1\) of \(\sigma_2\), and write \(Z_j=Z_{D_j}(\sigma_j)\),
\(C_j=C_{\sigma_j}\). Define the group of central self-twists by
\[
 \Gamma=\{a:\Pi\to A_0\ \text{continuous character}:
                        a\sigma_1\sim_{D_1}\sigma_1\}.
\]

\begin{theorem}[Central descent]\label{thm:descent}
Conjugators for the self-twists act on the lifted cuspidal block.
There are identifications
\[
 C_2\isom C_1^\Gamma,\qquad
 \dim C_2=\frac{1}{|\Gamma|}
           \sum_{\gamma\in\Gamma}\tr(\gamma\mid C_1).
\]
They intertwine all simultaneous functions pulled back from
\(D_2\). The inclusion and the opposite averaging projection
compose in towers with compatible lifts. In the present
everywhere unramified setting the action of \(\Gamma\) is
trivial. Thus \(C_2\isom C_1\) and the two labels have the
same multiplicity, including zero.
\end{theorem}

\begin{proof}
For \(z\in Z_2\), lift it to \(\widetilde z\in D_1\). Its commutator
with \(\sigma_1(w)\) is in \(A_0\) and independent of the lift.
Centrality makes the result multiplicative in both \(w\) and \(z\).
The kernel and image give an exact sequence
\[
       1\longrightarrow A_0\longrightarrow Z_1
        \longrightarrow Z_2\longrightarrow\Gamma\longrightarrow1.
\]
Indeed each self-twist has a conjugator whose image belongs to
\(Z_2\). The Lie algebras of the centralizers coincide, so the
quotient is finite.

The rigidified germs at the specified lift agree. For a nilpotent
thickening, formal \'etaleness gives a unique lift of each
deformed group element with the given reduction. The product and
matching identities lift by uniqueness. On derived square-zero
layers the same comparison identifies the adjoint cochains under
\(d\pi\). In \eqref{eq:quad} the cohomology, matching and cup
bracket are literally the same. A conjugator changing the lift
by a central character acts on this common model because that
character is trivial in the adjoint representation. The kernel
\(A_0\) acts trivially, also on the dualizing lines. This gives
the \(Z_2\)-action on the model, with the original \(Z_1\)-action
by restriction. Choices of splittings can be made for \(Z_2\).

Let \(M_j\) be the completed modules of
Proposition~\ref{prop:completion}, and \(R_j\) the completed
invariant rings with maximal ideals \(\frm_j\). Exact finite
invariants give \(M_2=M_1^\Gamma\) and \(R_2=R_1^\Gamma\).
The extension is finite local, hence \(\sqrt{\frm_2 R_1}=\frm_1\).
Thus the two torsion conditions on \(M_1\) coincide. By
\eqref{eq:torskernel},
\[
 C_2=M_1^\Gamma[\frm_2^\infty]
             =\big(M_1[\frm_1^\infty]\big)^\Gamma .
\]
This construction uses the given trace identifications on the
two spaces of cuspidal functions. The maps are specified on
parameter germs. Evaluation of a pulled-back function is the same
multiplication on the common complex. The description of the
action on a nonzero line now follows from \eqref{eq:detline}.
Indeed \(E,U\), the infinitesimal orbit matrix and the cup
matrix are common to both germs. The divisibility condition is
therefore identical. The target stabilizer character is trivial
by Theorem~\ref{thm:central} for \(Z_2\), so the entire polynomial
line is fixed by \(Z_2\). This proves triviality on the quotient.

The opposite to inclusion is the Reynolds projector
\(|\Gamma|^{-1}\sum_\gamma\gamma\). Taking its trace gives the
formula, including the zero block. In a tower, the images in the
last centralizer are nested normal subgroups of finite index by
the same commutator description. Averaging over the first quotient
and then over the remaining quotient counts every element of
the total quotient once with its normalized weight. Inclusions
compose by construction. Finally another lift differs, after
conjugation, by a central character, so the same adjoint
calculation gives the same target.
\end{proof}

\section{Occurrence for symplectic and orthogonal dual groups}\label{sec:strings}

For the standard classical dual groups the boundary condition
is a test on consecutive dimensions of \(\SL_2\)-modules.
It includes parameters whose diagonal specialization has a
nonabelian connected centralizer.

\subsection{String data and statement}

Suppose \(D=\mathrm{Sp}(V)\) or \(\mathrm{SO}(V)\) in the setting of
Section~\ref{sec:inputs}. First test \(s=d\). If it holds, take
the unique enhancement of Theorem~\ref{thm:arthur}. Write
\(S_n=\Sym^{n-1}k^2\) and call a summand \(L\boxtimes S_n\)
a string of length \(n\). Decompose the standard representation as
\begin{equation}\label{eq:strings}
 V=\bigoplus_i\ \bigoplus_{j\in I_i} R_i\boxtimes S_{2j}
    \ \oplus\
   \bigoplus_p\ \bigoplus_{j\in K_p} T_p\boxtimes S_{2j+1}.
\end{equation}
Here \(I_i\subset\Z_{\ge1}\), \(K_p\subset\Z_{\ge0}\) are finite
sets. The \(R_i,T_p\) are distinct irreducible pure weight-zero
Weil systems. The \(R_i\) have form type opposite to \(V\)
and the \(T_p\) have the same type as \(V\). Indeed, a pair of
non-self-dual simple constituents would contribute a torus to
the common centralizer, and any repeated self-dual constituent
would contribute a positive-dimensional isometry group. Imposing
determinant one leaves their identity components unchanged.
Since \(S_n\) is alternating for even \(n\) and symmetric for
odd \(n\), ellipticity gives exactly \eqref{eq:strings}.

For each pair \(i,p\) compute one integer, with
\(\chi(F)=q^{-1/2}\) constant,
\[
 t_{ip}=\dim H^1(X_{\overline{\F}_q},
                  \chi\otimes R_i\otimes T_p)^F .
\]
Give each string an independent sign, denoted \(\epsilon_{ij}\)
on \(R_i\boxtimes S_{2j}\) and \(\nu_{pk}\) on
\(T_p\boxtimes S_{2k+1}\). In the orthogonal case retain only
assignments with \(\prod_{p,k}\nu_{pk}^{\dim T_p}=1\).

\begin{theorem}[Consecutive lengths]\label{thm:strings}
Suppose \(s=d\). The simultaneous spherical cuspidal multiplicity
is one exactly when every string of length \(n>1\) has a string
of length \(n-1\) for which the corresponding \(t_{ip}\) is
positive. Otherwise it is zero.
\end{theorem}

For completeness we compute the stabilizer character on the
given signs. It counts every pair in which the even string is
longer, and is automatically trivial:
\begin{equation}\label{eq:stringsign}
       \prod_{i,p}\ \prod_{\substack{j\in I_i,\ k\in K_p\\ j>k}}
                    (\epsilon_{ij}\nu_{pk})^{t_{ip}}=1 .
\end{equation}
Indeed \(R_i\otimes T_p\) is symplectic, so every \(t_{ip}\)
is even by the proof of Theorem~\ref{thm:central}.

\subsection{Orbit coordinates}

Use the diagonal grading from the enhancement. Denote by
\(A_{ij}\) the multiplicity space of \(R_i\) in weight \(2j-1\),
and by \(B_{pj}\) that of \(T_p\) in weight \(2j\), with
\[
 a_{ij}=\dim A_{ij}=\#\{u\in I_i:u\ge j\},\qquad
 b_{pj}=\dim B_{pj}=\#\{u\in K_p:u\ge j\}.
\]
Negative weights carry the dual multiplicity spaces, and
\(B_{p0}\) has a symmetric form. Ignore zero spaces throughout.
Distinct weights have distinct Frobenius absolute values. Hence
\(Z\) is the product of general linear groups on the positive
spaces and orthogonal groups on the \(B_{p0}\), subject in the
orthogonal case to
\(\prod_p\det(g_{B_{p0}})^{\dim T_p}=1\).

The weight-two part commuting with \(\rho\) consists of the
following independent coordinates of \(e\):
\begin{equation}\label{eq:arrows}
\begin{split}
 &C_i\in\Sym^2 A_{i1},\qquad
           P_{ij}:A_{ij}\longrightarrow A_{i,j+1}\quad(j\ge1),\\
 &Q_{pj}:B_{pj}\longrightarrow B_{p,j+1}\quad(j\ge0).
\end{split}
\end{equation}
This is \(E\) by Corollary~\ref{cor:roots}. Indeed Schur's lemma
allows only matching Weil types, and skew adjunction determines
the opposite arrows. For the arrow from weight \(-1\) to \(1\)
the symmetry of \(C_i\) follows from the opposite type of \(R_i\),
in either ambient group.

Transport each initial symmetric tensor \(C_i\), or the inverse
form on \(B_{p0}\), along the chain by \(C\mapsto P C P^t\) or
\(C\mapsto Q C Q^t\). Write \(f_{ij}\) and \(g_{pj}\) for the
determinants of the tensors obtained at positive nodes.
Under pointwise action these functions transform by the square
of the determinant at that node.

\begin{lemma}\label{lem:chainorbit}
The open orbit consists exactly of chains with every transported
tensor nonsingular. Its stabilizer is the sign group in
Theorem~\ref{thm:strings}.
\end{lemma}

\begin{proof}
Surjective coordinate projections and identity forms give a
point satisfying all the conditions. For any such point every
arrow is surjective, and its kernel is nondegenerate for the
inverse of the source tensor. This follows by identifying the
image of the transpose with the annihilator of the kernel.
Each dimension drops by zero or one. Splitting off the kernels
orthogonally therefore identifies every chain with successive
projections, with one line ending at each drop. The last arrow
to zero is included. Each isometry preserving the arrows acts
by independent signs on these lines, since on the orthogonal
complement of each kernel it is prescribed by the next node.
For the chains starting at \(B_{p0}\), this description includes
the line ending at zero weight if present. In particular the
stabilizer is finite, also after the determinant restriction.
The orbit dimension is \(d=\dim E\), so the point belongs to
the unique open orbit. Conversely the nonsingular conditions
are invariant and hold somewhere on that orbit. The line
ending at each drop corresponds to the string named by its
length in \eqref{eq:strings}; an even string has even total
dimension, giving exactly the stated determinant restriction.
\end{proof}

\subsection{Character and boundary calculation}

\begin{proof}[Proof of Theorem~\ref{thm:strings}]
By purity only weight \(-1\) of the adjoint system contributes
to \(U\). This weight comes from pairs of opposite parity.
In either the symmetric or the exterior square the cross term
occurs once. Thus as a \(Z\)-module \(U\) is the direct sum,
with multiplicity \(t_{ip}\), of
\begin{equation}\label{eq:stringsU}
 \bigoplus_{j\ge1}
       \left(A_{ij}^\vee\otimes B_{p,j-1}
                    \ \oplus\ A_{ij}\otimes B_{pj}^\vee\right)
                    \quad\text{for each }i,p.
\end{equation}
In particular the exponents in \(\chi_U=\det U^\vee\) of
the positive-node determinants are
\begin{align}
 u_{ij}&=\sum_p t_{ip}(b_{p,j-1}-b_{pj})
           =\sum_{p:\ j-1\in K_p}t_{ip},\label{eq:uchain}\\
 v_{pj}&=\sum_i t_{ip}(a_{ij}-a_{i,j+1})
           =\sum_{i:\ j\in I_i}t_{ip}.\label{eq:vchain}
\end{align}
On \(B_{p0}\) the determinant exponent is
\(-\sum_i t_{ip}a_{i1}\). An even sign \(\epsilon_{ij}\)
acts once in each \(A_{iu}\) with \(1\le u\le j\).
An odd sign \(\nu_{pk}\) acts once in each \(B_{pu}\)
with \(0\le u\le k\). Summing the exponents gives respectively
\(\sum_p t_{ip}\#\{k\in K_p:k<j\}\) and
\(-\sum_i t_{ip}\#\{j\in I_i:j>k\}\).
Their parities give precisely \eqref{eq:stringsign} on the open
stabilizer.

Call a positive node terminal for a string if the next
dimension is smaller, including the drop to zero. At an
\(A_{ij}\) terminal for a string one has \(j\in I_i\);
at a \(B_{pj}\) terminal for a string one has \(j\in K_p\).
By \eqref{eq:uchain}--\eqref{eq:vchain}, positivity at exactly
these nodes is the consecutive-length condition.

For necessity take a chain in the open orbit and at such a node
scale the one-dimensional kernel of the outgoing arrow by \(t\),
fixing a complement and all other nodes. This is an allowed
transformation for \(t\ne0\). The outgoing arrow does not change,
and the incoming arrow or initial symmetric tensor has a limit
at zero. The limiting point is fixed by the scaling torus,
so lies on the boundary. If the exponent at this node were
zero, the polynomial in \eqref{eq:detline} would be constant
and nonzero along this degeneration, although it is divisible
by \(J\). This proves necessity.

For sufficiency, both sides of
\begin{equation}\label{eq:factordelta}
          \Delta=\mathrm{const}\cdot
                 \prod_{i,j\ge1} f_{ij}^{u_{ij}}
                 \prod_{p,j\ge1} g_{pj}^{v_{pj}}
\end{equation}
have pointwise character \(\chi_U^2\). The determinant at
each \(B_{p0}\) has square one. Both sides are nonzero on the
open orbit, so their ratio is constant. At a boundary point
some transported tensor is singular by Lemma~\ref{lem:chainorbit}.
It stays singular along subsequent equal-dimensional arrows,
hence is singular at a positive node terminal for a string.
The corresponding exponent is positive. Thus \(\Delta\)
vanishes on every boundary divisor. The stabilizer sign already
gives a regular unit on the open orbit whose square is proportional
to \(\Delta\). By Theorem~\ref{thm:isotropy} and the rank criterion
following it, the two conditions suffice.
\end{proof}

\begin{corollary}[Classical central-value formula]\label{cor:classL}
In Theorem~\ref{thm:strings} replace \(t_{ip}>0\) by
\(L(X,R_i\otimes T_p,1/2)=0\). The character on the left of
\eqref{eq:stringsign} equals
\begin{equation}\label{eq:minsign}
 \prod_{i,p}\ 
 \prod_{\substack{j\in I_i,\ k\in K_p\\\epsilon_{ij}\ne\nu_{pk}}}
   \varepsilon(X,R_i\otimes T_p)^{\min(2j,2k+1)} .
\end{equation}
\end{corollary}

\begin{proof}
The tensor \(R_i\otimes T_p\) is symplectic of weight zero.
The cohomological product and \eqref{eq:parity} identify the
positive-dimension test and its parity. For opposite signs a
pair contributes its root number precisely for \(j>k\),
equivalently when \(\min(2j,2k+1)\) is odd. Equal signs give
no contribution.
\end{proof}

\begin{corollary}[Two Weil factors]\label{cor:initial}
Take one \(R\) and one \(T\), both present. Then occurrence is
equivalent to the set of lengths being an initial interval
\(\{1,\ldots,n\}\) and \(t_{RT}\) being positive and even.
\end{corollary}

\begin{proof}
The condition of Theorem~\ref{thm:strings} forces the
interval and positivity. Conversely the interval and positivity
supply every predecessor. Evenness holds automatically by
\eqref{eq:parity} and the unramified product formula.
\end{proof}

\begin{corollary}[Every initial interval in genus one]\label{cor:genusstrings}
For each \(m\ge1\) there is a genus-one spherical cusp of
split \(\mathrm{SO}_{2m(2m+1)+1}\) with string lengths
\(1,2,\ldots,2m\), each once. Its ordinary multiplicity is one.
\end{corollary}

\begin{proof}
Choose a prime \(p>\max(3,m(2m+1))\) congruent to
\(-1\bmod3\). On \(y^2=x^3+1\) over \(\F_p\), cubing is
bijective, giving Frobenius polynomial \(T^2+p\).
Quotient by the order-three subgroup with Frobenius action
\(-1\), available since the roots modulo three are \(1,-1\).
On the quotient elliptic curve the trace-zero permutation
system \(R\) of this cover is the irreducible orthogonal
two-space of \(S_3\). Put \(T=R\otimes\iota\) where
\(\iota(F)=i\), \(i^2=-1\). Then \(T\) is symplectic and
\[
 R\otimes T=\iota\oplus\iota^{-1}\oplus T .
\]
The two nonconstant geometric characters in \(T\) have zero
cohomology by the genus-one Euler characteristic. The quotient
is isogenous to the original curve, so its normalized
first-cohomology eigenvalues are \(i,-i\). Each constant
summand therefore supplies one fixed dimension. The same
integer \(t_{RT}=2\) works at every step of
\[
          \bigoplus_{j=1}^m
             (R\boxtimes S_{2j}\oplus T\boxtimes S_{2j-1}).
\]
This symplectic enhancement is elliptic since the summands
are distinct and symplectic. Apply Corollaries~\ref{cor:initial}
and~\ref{cor:symplectic}. The characteristic bound verifies
Appendix~\ref{sec:grouphyp}. Thus the genus stays fixed
while the characteristic may grow with the rank.
\end{proof}

\section{Ordinary spherical multiplicity}\label{sec:ordinary}

The equations that specify all local conjugacy classes can be shorter
than a list separating simultaneous parameters. We now change the
functions used to form the fibre and leave the arithmetic stack fixed.

\begin{theorem}[Full ordinary spherical type]\label{thm:ordinary}
Choose the generators \(a_i\) as characters of representations \(V_i\)
and write \(n_i=\dim V_i\). Keep the first list in
\eqref{eq:firstfibre}. Replace the second list by the single-argument
equations
\begin{equation}\label{eq:ordinary}
       a_{i,w(\bfdelta)}-a_i(\sigma(w(\bfdelta))),
                  \qquad |w|\le 2n_i^2 ,
\end{equation}
where words use letters and their inverses. The degree-zero dualizing
sections on this derived fibre give the whole cuspidal space of
spherical fixed vectors with the ordinary local data of \(\sigma\).
They retain the simultaneous excursion action. Their dimension is
the sum of \(\msp(\tau)\) over the simultaneous labels with these
local data.
\end{theorem}

\begin{proof}
For each \(i\) compare the matrices of the words under \(\sigma\)
and a competing \(\tau\) on \(V_i\). The span of the pairs in
\(\End(V_i)\oplus\End(V_i)\) has dimension at most \(2n_i^2\).
Starting with the identity, the spans for successive length bounds
strictly increase until stable. Equality at one step implies stability
under right multiplication by every letter, hence equality with the
full span. Thus the trace-difference functional vanishes on all words
as soon as it vanishes on the indicated list. By continuity this gives
equality on all arguments. Applying this to each \(i\) gives equality
of ordinary spherical classes. Conversely equality at all good Frobenius
classes gives equality of the class readings everywhere by Chebotarev.
Lemma~\ref{lem:place} gives semisimplicity of the individual operators
in \eqref{eq:ordinary}, so first powers suffice. The result follows
from \eqref{eq:kernel}.
\end{proof}

In particular ordinary strong multiplicity one holds exactly
when each collection of ordinary classes contains at most one
\emph{occurring} simultaneous label. Conjugacy of all
element-conjugate parameters suffices. For the converse test
one must impose the boundary conditions on each competitor.

There is again a one-equation version over \(k(t)\). Use \(h_u\)
as the constant coefficient in \eqref{eq:one} and use the evaluations
in \eqref{eq:ordinary} as the coefficients of distinct positive
powers of \(t\). Now the first power of the resulting difference
suffices, since all its coefficients act semisimply and commute on
\(C\). The proof of Lemma~\ref{lem:generic} applies to the quotient
by \(C\) unchanged.

\begin{corollary}\label{cor:symplectic}
For \(D=\mathrm{Sp}_{2n}\) the ordinary spherical multiplicity
equals \(\msp(\sigma)\).
\end{corollary}

\begin{proof}
Equality of the local classes gives equality of the standard traces
on the entire group by Chebotarev. The two standard representations
are semisimple, so they are linearly isomorphic. Transport both
alternating forms to this common representation. They are conjugate
by a module automorphism. Indeed, non-self-dual simple factors pair
with their duals by perfect pairings of multiplicity spaces, all
equivalent under independent basis changes. For a self-dual simple
factor, fix its invariant form. The remaining pairing on the
multiplicity space is symmetric or alternating as required, and all
nondegenerate forms of the given kind and dimension are equivalent
over \(k\). The resulting intertwiner is symplectic. Thus there is
only one simultaneous label with the specified ordinary data.
\end{proof}

\begin{corollary}[Orthogonal count]\label{cor:orth}
For the odd special orthogonal dual group the ordinary count
equals \(\msp(\sigma)\). For \(D=\mathrm{SO}(V)\) in even
dimension it equals
\[
               \msp(\sigma)(1+\epsilon_1\epsilon_2),
\]
where \(\epsilon_1=1\) if the standard module has no odd-dimensional
simple summand of symmetric type and \(\epsilon_2=1\) if
\(\det(1-\sigma(F_v)^2)=0\) at every closed point \(v\).
Each indicator is zero otherwise.
\end{corollary}

\begin{proof}
The proof of Corollary~\ref{cor:symplectic} with symmetric
forms gives one full orthogonal conjugacy class. In odd dimension
the scalar \(-1\) corrects the determinant. In even dimension
there are two special orthogonal classes exactly when the full
orthogonal centralizer contains no determinant-minus element.
Dual pairs and symplectic multiplicity groups contribute determinant
one. For a symmetric simple of dimension \(a\), the determinant
of the multiplicity isometry enters with exponent \(a\).
This gives \(\epsilon_1\). For one semisimple element the same
centralizer criterion asks for an eigenvalue \(1\) or \(-1\) in
order for the two orientations to agree. The determinant test
depends only on the semisimple part, and gives \(\epsilon_2\)
for agreement at all places. The two orientations transport
the entire adjoint calculation into each other and have equal
multiplicity. Theorem~\ref{thm:ordinary} now gives the count.
\end{proof}

\begin{corollary}[Spherical strong multiplicity one]\label{cor:strong}
For split \(\mathrm{SO}_{2n+1}\), \(\mathrm{Sp}_{2n}\) and
\(G_2\) under Section~\ref{sec:inputs}, the traces in the
standard dual representation outside any finite set determine
an everywhere hyperspecial cuspidal eigenline uniquely if it
exists. For \(G_2\) use the seven-dimensional representation.
\end{corollary}

\begin{proof}
Deleting finitely many places leaves a dense set of Frobenius
conjugacy classes. Thus the semisimple standard representations
are isomorphic. For the classical groups apply the form
arguments of Corollaries~\ref{cor:symplectic} and~\ref{cor:orth}.
For \(G_2\), the strong fusion theorem of Griess
\cite[Theorem~1]{Gri} replaces a general linear conjugator
on the image by one in \(G_2\) with the same action on every
element. One can apply the theorem over \(\mathbf C\) via the
coefficient identification. Thus the simultaneous label is
unique in all three cases. Its full generalized multiplicity
is at most one by Theorem~\ref{thm:det}.
\end{proof}

\subsection{Two locally identical cuspidal lines}\label{sec:orientation}

\begin{theorem}[Orientation pair]\label{thm:pair}
For every odd prime \(p\) there is a smooth projective curve over
a finite field and an everywhere hyperspecial ordinary cuspidal
type of split \(\mathrm{SO}_{p^2-1}\) of multiplicity exactly two.
Its simultaneous labels give distinct lines. On their sum a
normalized Pfaffian excursion \(S_0\) and pullback \(R_0\) by an
outer involution satisfy
\[
           S_0^2=R_0^2=1,\qquad R_0 S_0=-S_0R_0 .
\]
They generate the full matrix algebra. For \(p=3\) the group is
split \(\mathrm{SO}_8\).
\end{theorem}

\begin{proof}
\emph{Orthogonal image.}
Let \(H_p\) be the Heisenberg group of order \(p^3\) generated
on a basis indexed by \(\F_p\) by the shift \(v_i\mapsto v_{i+1}\)
and the diagonal \(v_i\mapsto\epsilon^i v_i\), with \(\epsilon\)
a primitive \(p\)-th root. Both matrices have determinant one.
The centre acts by scalars, and the representation is irreducible
by its distinct diagonal eigenlines and the shift. Its normalizer
\(\widetilde P\) in \(\SL_p\) is finite: the kernel of its action
on \(H_p\) consists of the determinant-one scalars.
The induced action on \(H_p/Z(H_p)\) contains
\(\SL_2(\F_p)\). Indeed write the group law in coordinates
\((u,t)\in\F_p^2\times\F_p\) using half the alternating form as
cocycle. Each determinant-one substitution preserves that law
and fixes the centre. The corresponding representation is
isomorphic to the original one: starting with a diagonal
eigenvector, the other generator cycles through all \(p\)
eigenvalues in the order forced by the commutator. Rescale the
intertwiner to determinant one.

Take the adjoint image \(P\) on \(V=\mathfrak{sl}_p\) with the
trace form. The nonidentity shift-diagonal products, one for
each nonzero label in \(\F_p^2\), form a basis of \(V\). They
are traceless eigenvectors for the distinct nontrivial characters
of conjugation by \(H_p\). Transitivity on the labels proves
irreducibility under \(P\). The connected group \(\SL_p\)
preserves the form and acts with determinant one. Every
\(g\in P\) fixes a subspace of dimension at least \(p-1\), by
diagonalizing a lift and taking the traceless diagonal matrices.
The fixed space is nondegenerate since \(g\) is semisimple and
opposite eigenvalues in the multiplicative pairing are inverses.
A reflection in a nonisotropic fixed line centralizes \(g\).

\emph{Curve and labels.}
Take the characteristic of the curve greater than \(p^2\) and
prime to \(|P|\). Choose a smooth projective curve of sufficiently
large genus over the algebraic closure of a finite field. The
prime-to-characteristic surface presentation
\cite[Expos\'e~X]{SGA1} gives a connected \'etale \(P\)-cover:
send one member of each symplectic pair of generators to the
identity, the others to generators of \(P\). The curve, cover and
deck action descend to a finite field after enlarging constants.
The resulting arithmetic fundamental group surjects onto \(P\).

The split even orthogonal group is self-dual in the standard
root datum. The hypotheses of Section~\ref{sec:inputs} follow by
the trace-form, centralizer and isotropic-flag arguments of
Appendix~\ref{sec:grouphyp}. On an even orthogonal factor the Weyl
group permits even sign changes. Its invariants are generated by
the elementary symmetric polynomials in the squared coordinates
and their unsquared coordinate product, the restriction up to
scale of the Pfaffian. This supplies Chevalley restriction on
that factor, including the rank-one torus case.

Let \(\sigma\) be the resulting parameter and let
\(\sigma'=\Ad(j)\sigma\) for a determinant-minus reflection \(j\).
For each \(g\in P\), multiply \(j\) by the reflection centralizing
\(g\) to obtain the same conjugation of \(g\) by a special
orthogonal element. Thus all individual classes agree.
Simultaneous conjugation is impossible since the full orthogonal
centralizer is \(\{\pm1\}\) by irreducibility, and both elements
have determinant one. Conversely any competing semisimple
parameter has the same standard traces by Chebotarev. Its
standard representation is isomorphic by character independence,
and the intertwiner can be scaled to an isometry by uniqueness
of the invariant form. There are exactly the two special orthogonal
conjugacy classes above. Each gives a line by
Corollary~\ref{cor:exclude} and the central grading, since its
centralizer is finite. Theorem~\ref{thm:ordinary} gives the count.

\emph{Operators.}
Conjugation on the split group by a reflection defined over the
constant field induces pullback \(R_0\) on bundle functions. It
preserves hyperspecial level and cuspidality, since it transports
the parabolic constant terms. It exchanges the two labels.
Indeed it transports the modification diagrams by changing
structure group, carrying a Satake label to its transform under
the dual diagram involution. This commutes with the diagonal
maps for creation and annihilation and with partial Frobenius.
The resulting excursion is therefore the one with conjugated
invariant function. For the standard orthogonal root datum the
dual involution changes the sign of one torus coordinate, as
does \(j\).

Irreducibility gives \(\operatorname{span}(P)=\End(V)\).
Taking skew parts spans the orthogonal Lie algebra. It contains
an invertible element since \(\dim V\) is even. Thus some
\(A=\sum_i c_i(g_i-g_i^{-1})\) is invertible. Let \(B\) be
the matrix of the form in an oriented basis. On Weil lifts
of the \(g_i\) take the excursion for
\(\operatorname{Pf}(B\sum_i c_i(x_i-x_i^{-1}))\).
The matrix inside is alternating, and the function is
special orthogonal invariant and changes sign under \(j\).
Its values are nonzero and opposite. Divide by the first value
to obtain \(S_0\). In a basis \(v,R_0v\) starting on the first
line, \(S_0\) is diagonal with entries \(1,-1\), and \(R_0\) is
the swap. The projections \((1\pm S_0)/2\) and their products
with \(R_0\) give all four matrix units.
\end{proof}

The required number of arguments is unbounded as the group
varies. Paper II \cite[Theorem~1.3]{ISGII} constructs pairs
whose shortest separating tuple has any prescribed length
\(r_0\ge2\), with one geometric Pfaffian working over the entire
constant-field tower. Its construction uses the finite-centralizer
case of Corollary~\ref{cor:exclude}.

\subsection{Unbounded ordinary multiplicity for special linear groups}
\label{sec:abelian}

For the dual group \(\mathrm{PGL}_n\) all cuspidal labels are
tempered. Their ordinary multiplicities can still be arbitrarily
large. The commutator of two lifts remembers information that
every individual conjugacy class can lose.

\begin{corollary}[Projective type A]\label{cor:projective}
For split \(\SL_n\) every occurring hyperspecial label has
trivial Arthur factor. More generally the same holds whenever
the adjoint dual is \(\mathrm{PGL}_n\), with the central
normalization of Proposition~\ref{prop:centre}.
\end{corollary}

\begin{proof}
Project the enhancement to \(\mathrm{PGL}(V)\). The algebraic
Arthur factor lifts to \(\SL(V)\) by simple connectedness.
An arbitrary linear lift of each individual pure value
centralizes this lifted factor: its scalar commutator is a
character of \(\SL_2\), hence trivial. No simultaneous linear
lift of the arithmetic parameter is needed. Distinct Arthur
isotypic spaces would supply a positive-dimensional projective
torus of independent scalars centralizing both factors,
contrary to ellipticity. Here ellipticity passes to the
adjoint quotient on Lie algebras by the central splitting.
Thus \(V=M\otimes S_j\) for one length \(j\). If \(j>1\)
all adjoint weights are even, yet the raising vector is nonzero.
Hence \(r=0\) and \(d=s>0\), contradicting
\eqref{eq:detline}. Therefore \(j=1\).
\end{proof}

The count below uses a fixed quotient map, so its automorphisms
do not identify labels. The ordinary type contains distinct
global \(\mathrm{PGL}_n\)-parameters with identical individual
classes.

\begin{theorem}[Projective labels with abelian image]\label{thm:abelian}
Assume Section~\ref{sec:inputs} for split \(\SL_n\), \(n\ge2\).
Let \(A\) be finite abelian of order \(n^2\) admitting a perfect
alternating bicharacter \(b:A\times A\to k^\times\). Fix a
continuous quotient \(\pi_1(X)\twoheadrightarrow A\). There is
an ordinary hyperspecial type whose simultaneous cuspidal lines
are indexed by all perfect alternating bicharacters on \(A\).
Its multiplicity is
\[
             \frac{|\Aut(A)|}{|\Aut(A,b)|}.
\]
All single arguments agree, and two-argument excursions separate
the lines. If the geometric group already surjects, the count
and the separating tests persist over every constant extension.
\end{theorem}

\begin{proof}
\emph{Construction.}
Choose an element of maximum order \(m\). Perfection supplies
a second element pairing with it to a primitive \(m\)-th root.
These generate a nondegenerate \((\Z/m)^2\) which splits off
orthogonally by restriction of characters. Induction writes
\(A=B\oplus B^\vee\) with the evaluation pairing, where
\(|B|=n\). The elementary divisors determine the successive
orders, so all perfect forms are in one automorphism orbit.

Use translations and character multiplications on \(k[B]\),
choosing the translation sign to give commutator \(b\).
They define a homomorphism \(\sigma_b:A\to\mathrm{PGL}_n\).
For matrix lifts \(U_a\), conjugation by \(U_x\) acts on \(U_a\)
by \(b(x,a)\). These \(n^2\) weights are distinct, so the
\(U_a\) form a basis of the matrix algebra. Thus the representation
on endomorphisms is the regular representation of \(A\).
The adjoint invariants vanish and the centralizer is finite.
Finite image gives zero resonance, so each parameter supplies
one cuspidal line by Theorem~\ref{thm:reverse} with trivial
Arthur factor.

For \(a\) of order \(d\), rescale its lift to have \(d\)-th
power one. Its spectrum is stable with multiplicities under
all \(d\)-th roots of unity, by perfection and conjugation.
Thus each such root occurs \(n/d\) times. This specifies the
same projective conjugacy class for every form and every
argument, in particular at all places.

\emph{Exhaustion.}
Any competing semisimple label has the same endomorphism
character by Chebotarev. The endomorphism representation is
semisimple by reductivity and therefore isomorphic to the
inflated regular representation. Conjugation is faithful
on \(\mathrm{PGL}_n\), so the competitor factors faithfully
through the same quotient \(A\). Its scalar commutators give
an alternating bicharacter. A radical element has a lift
commuting with all the matrices, hence scalar because the
invariant space is the line of scalars. Thus the form is perfect.

For a fixed form take paired cyclic generators as above and
rescale their lifts to have their prescribed orders. Ordered
monomials in these generators form a basis by the same weight
argument. The commutators and powers determine their multiplication
table. Matching two such bases gives an isomorphism of matrix
algebras, which is inner, hence projective conjugacy. The
orbit count follows.

\emph{Separation.}
The regular function
\[
       (x,y)\longmapsto
          n^{-1}\tr(\widetilde x\widetilde y
                       \widetilde x^{-1}\widetilde y^{-1})
\]
descends from general linear lifts, since central rescaling in
each slot cancels. It is simultaneous-conjugation invariant and
evaluates to the specified bicharacter. Geometric lifts of
generators work unchanged over every extension when available.
\end{proof}

\begin{corollary}[Genus one]\label{cor:genusone}
For each \(n\ge2\) there is a genus-one example for split
\(\SL_n\) of ordinary spherical cuspidal multiplicity
\(\varphi(n)\). One fixed two-argument excursion has simple
spectrum on the whole type over every constant extension.
\end{corollary}

\begin{proof}
Take characteristic \(p>n\). On \(\mathfrak{sl}_n\) the
trace form is nondegenerate. For a block Levi of sizes \(n_j\)
the central form is diagonal with entries \(n_j\) on the
hyperplane \(\sum n_j x_j=0\), hence nondegenerate since
\(p\nmid n\). Block characteristic coefficients give
Chevalley restriction: taking permutation invariants commutes
with imposing total trace zero since \(p>n\). Density gives
injectivity. Eigenspace block decomposition gives the
scheme-theoretic semisimple centralizers, and the kernel flag
of a nilpotent works over every field extension.

Choose an elliptic curve and extend the finite constants until
its \(n\)-torsion is rational. Multiplication by \(n\) is a
geometrically connected \'etale cover with deck group
\((\Z/n)^2\). The perfect forms are indexed by the value
on one ordered basis, which ranges over the primitive
\(n\)-th roots of unity. Apply Theorem~\ref{thm:abelian}.
\end{proof}

More generally \(A=\F_l^{\,2m}\) for a prime \(l\) gives
\(n=l^m\) and multiplicity
\(|\GL_{2m}(\F_l)|/|\mathrm{Sp}_{2m}(\F_l)|\).
One can use any genus at least \(m\) in characteristic greater
than \(n\), taking a geometric elementary abelian quotient and
extending the constants until Frobenius acts trivially on it.

\contentsgroup{The primitive quadric and explicit cuspidal lines}

\section{Toral centralizers and the primitive quadric}\label{sec:toral}
We return to the two matrices of Theorem~\ref{thm:matrix}.
When \(s=l\) their kernel distinguishes toral from nonabelian
centralizers. For a one-dimensional torus the cup form gives
a second description of the line, including the effect of
nontrivial Frobenius Jordan blocks.

\subsection{Saturated resonance and toral signs}\label{sec:torus}
If \(s=l\) and \(Z^\circ\) is nonabelian then \(d>l=s\), so
Theorem~\ref{thm:arthur} gives zero. One can already see this on
one projection of the two matrices.

\begin{proposition}[Saturated vanishing]\label{prop:saturated}
Under these last hypotheses, the projection of \(\delta_{-l}\)
to exterior \(W_2\)-degree \(l-1\) is injective.
\end{proposition}

\begin{proof}
The source has \(c=l\), and the projection uses only
\([x,\eta]\). Reduced covariants embed into tensors with coefficients
in \(R/\frq R\), by averaging the coefficients of relations over
\(Z\) on finite jets. The \(l\) deletions from the top exterior
power have independent targets. Thus a nonzero kernel vector
would give a nonzero polynomial in \(e\) over \(R/\frq R\)
annihilated by every coordinate of \([x,e]\). Choose \(e\) in
the open orbit where this polynomial is nonzero, by applying a
linear functional to the finite span of its coefficients.

The parameter sequence is regular on \(R\) by Kostant separation
and completion, as in Lemma~\ref{lem:free}. An associated prime of
the cyclic submodule generated by the nonzero value therefore
has dimension \(d-l\) and contains the linear ideal of \(\frz_e\).
That ideal already cuts out a formal linear space of dimension
\(d-l\). Its quotient is a domain, so the two ideals agree. Hence
every parameter vanishes on \(\frz_e\), putting this stabilizer
in the nilpotent cone, contrary to Theorem~\ref{thm:arthur}.
\end{proof}

\begin{theorem}[Toral sign]\label{thm:signintro}
Suppose \(Z^\circ\) is a torus. Then \(s\le l\).
The multiplicity is zero unless \(s=l\) and \(r\ge 2l\) is even.
When these conditions hold, with \(\frz=\Lie Z\), it is
\begin{equation}\label{eq:introsign}
 \dim_k\left(\det\frz\otimes\det U^\vee\otimes
              \det W_2\otimes\Sym^{r/2-l}N\right)^Z\ \in\{0,1\}.
\end{equation}
\end{theorem}

\begin{proof}
Suppose \(T=Z^\circ\) is a torus. By Lemma~\ref{lem:orbits}
we have \(s\le l\), and \(d=l\). For \(s=l\) the line of \(J\)
in the polynomial ring transforms as
\(\det\frz\otimes\det N\). Indeed
\(L_{ge}=g_E L_e g_{\frz}^{-1}\), and functions transform by
inverse substitution. Multiplication by \(J\) and \(N=W_2\)
therefore identify \eqref{eq:detline} with \eqref{eq:introsign}.
Write \(N=\bigoplus_i N_i\) for the independent weight lines
of characters \(\alpha_i\). In additive notation the monomial
of exponents \(b_i\) must satisfy
\begin{equation}\label{eq:mono}
        \operatorname{wt}_T(\det U)
               =\sum_{i=1}^l (b_i+1)\alpha_i,\qquad
                   b_i\in\Z_{\ge0}.
\end{equation}
Each \(+1\) records one factor of the orbit determinant.
The weights are independent, so there is at most one solution.
Evaluation on \(h_0\) gives \(\sum_i b_i=r/2-l\).
The component action on the resulting tensor line is trivial
by Theorem~\ref{thm:central}.
\end{proof}

The torus selects at most one monomial. When it exists the
component action on the resulting tensor line is trivial by
Section~\ref{sec:centralvalues}. On the sextic quotient the three nonconstant
factors in \eqref{eq:introsign} have weights \(-6,2,4\). Their sum
is zero and the component acts by \((-1)^6=1\). The source of the
last weight is the symmetric square of the dual of the degree
\(-2\) cotangent space. Omitting that space would lose this line.

\begin{corollary}[Determinant form of the test]\label{cor:det}
For toral \(Z^\circ\) and \(s=l>0\), write \(e_i\) for the linear coordinates of \(e\)
dual to the lines \(N_i\). In determinant bases,
\[
                 \det\big(\langle e,\beta\rangle\big)
                                  =c_0\prod_i e_i^{m_i},\quad c_0\ne0 .
\]
The torus condition is that each \(m_i\) be positive and even.
In that case \(b_i=m_i/2-1\) in \eqref{eq:mono}.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:cup} the determinant is nonzero on
the open orbit. As an element of \(\Sym^r N\) it has character
\(\operatorname{wt}_T(\det U)+\operatorname{wt}_T(\det W_1)\).
These two characters agree since the kernel and cokernel of an
equivariant endomorphism have equal classes in the representation
ring. Independent weights allow exactly one monomial of the given
weight. Comparing it with twice \eqref{eq:mono} gives the assertion.
\end{proof}

\begin{example}[One resonant direction]
Suppose \(Z^\circ=\Gm\) and \(N\) is a line. The grading
cocharacter has image \(Z^\circ\) and is central in \(Z\), so
\(\det\frz\) is trivial on the component group as well.
Here \(r\) is even by \eqref{eq:parity} applied to \(\frd_{-1}\)
with its pure Weil action. For \(r>0\) we obtain one copy.
Indeed the component character on
\[
                          \det U^\vee\otimes N^{\otimes r/2}
\]
is trivial by Theorem~\ref{thm:central}. For \(r=0\) the
multiplicity is zero. The two factors of this character have
separate geometric origins. The determinant
of the degree-one fixed space comes from smooth duality, whereas
the power of \(N\) uses the exterior degree in \(W_2\) and the
symmetric degree in the dual of the cotangent directions of degree
\(-2\).
\end{example}

\subsection{The primitive quadric with one resonant direction}
\label{sec:quadric}

In one resonant direction the cusp has a geometric description
that retains the nilpotent part of Frobenius. The quadric lives
on the generalized eigenspace. Passing first to fixed vectors
can make its defining form degenerate.

\begin{theorem}[Primitive quadric line]\label{thm:primitivequadric}
Suppose \(d=s=l=1\) and \(r>0\). Use a matching parameter of
order one. Put
\[
 V=V_1=H^1(X_{\overline{\F}_q},\Ad\sigma)_{(F=1)},\qquad
 D_1=\log(F|_V),\qquad m=\dim V .
\]
Pair the cup bracket on \(V\) with a nonzero raising element
to obtain a symmetric form \(B\). Then \(m\) is even and
\(Q_0=\{[y]\in\mathbf P(V):B(y,y)=0\}\) is a smooth quadric
of dimension \(h=m-2\). Write \(a=h/2\) and let \(H\) be
the hyperplane class. There is an identification
\begin{equation}\label{eq:quadricline}
 C_\sigma\otimes\det_k(\frq/\frq^2)
      \isom \left(H^a(Q_0,\Omega^a_{Q_0})/k H^a\right)^\vee .
\end{equation}
Before taking the matching fibre, the weight-zero derived
sections of the quadratic model on \(y\ne0\) are concentrated
in degree zero. Their algebra \(M\) has a natural filtration with
\[
          \gr M \isom
          \bigoplus_{j=0}^h H^j(Q_0,\Omega^j_{Q_0}).
\]
A grading of \(D_1\) splits this filtration multiplicatively.
In that splitting the normalized matching coordinate \(x\)
acts by multiplication by \(\pm H\), with Jordan block lengths
\(m-1,1\). The identification \eqref{eq:quadricline} is
independent of this splitting.
\end{theorem}

\begin{proof}
\emph{The form and the matching coordinate.}
The grading is central in \(Z\) and spans \(Z^\circ\).
An order-one parameter exists. At a good Frobenius the
Weyl stabilizer fixes the absolute cocharacter, a nonzero
multiple of the grading after central normalization. Pairing
with it by a Weyl-invariant form gives an invariant linear
jet nonzero on \(\frz\). The class-germ argument of
Lemma~\ref{lem:coin} realizes this jet, so some generator has
nonzero derivative. Thus \(P=k[[x]]\). Scale \(x\) so that
the infinitesimal matching acts on \(V\) by the scalar \(x\).
The example following Corollary~\ref{cor:det} gives occurrence.

By purity only grade \(-1\) contributes to \(V\). Raising
identifies this generalized eigenspace with the generalized
\(q\)-eigenspace in grade one, which pairs perfectly with
\(V\) by Poincar\'e duality. Hence \(B\) is nondegenerate by
\eqref{eq:vary} applied before taking fixed vectors.
Frobenius preserves \(B\), so \(D_1\) is skew-adjoint.
The symplectic coefficient form on \(\frd_{-1}\) and the
unramified sign calculation of Theorem~\ref{thm:central}
give even \(m\).

\emph{The graded algebra.}
In orthonormal coordinates the presentation \eqref{eq:quad}
before eliminating any pairs in \(V\) reads
\begin{equation}\label{eq:quadricmodel}
 d\xi=(D_1+xI)y,\qquad d\eta=Q(y)=\tfrac12 y^ty,\qquad
 d\zeta=2x\eta-y^t\xi .
\end{equation}
The coordinate weights of \(y,\xi,\eta,\zeta\) are \(1,1,2,2\),
respectively, and \(x\) has weight zero. This is the connected
torus grading, rescaled as in Lemma~\ref{lem:weights}.
Use the polynomial model over \(k[x]\) for the calculation
on \(y\ne0\). We justify completion and the comparison with
the minimal presentation below.

\emph{The projective vector field.}
On the opens \(y_i\ne0\) take homogeneous localizations of
weight zero. This descends the algebra to
\(\mathbf P(V)\times\mathbf A^1_x\). Denote its derived
sections by \(\mathcal D_{\rm punct}\). Let \(v_1\) be the
vector field on \(Q_0\) induced by \(D_1\). We claim an
equivalence of derived algebras over \(k\)
\begin{equation}\label{eq:vectorfield}
   \mathcal D_{\rm punct}\simeq
   \RH\big(Q_0,(\Omega^\bullet_{Q_0},\iota_{v_1})\big),
              \qquad \Omega^j_{Q_0}\text{ in degree }-j .
\end{equation}
We will track \(x\) through this equivalence.

First set \(\eta=Q=0\). This is a quasi-isomorphism by the
regular Koszul resolution of the quadric equation. Indeed
filter by powers of \(\zeta\) of exponent at most a given
bound, a filtration finite in each degree. On the associated
graded the other exterior generators form a bounded free
complex over the smooth coordinate ring. Next
\(d\zeta=-y^t\xi\) cancels the gradient subbundle
\(\mathcal O_{Q_0}(-2)\) in
\(\mathcal O_{Q_0}(-1)\otimes V^\vee\). Locally split off
the gradient, which is nowhere zero by smoothness. The pair
consisting of \(\zeta\) and that exterior generator has only
constant cohomology. The quotient bundle \(\mathcal E\) of
the remaining generators fits into the Euler and conormal
sequences as
\[
 0\longrightarrow\Omega^1_{Q_0}\longrightarrow\mathcal E
    \xrightarrow{\,y\,}\mathcal O_{Q_0}\longrightarrow0 .
\]
On the kernel the scalar part \(xy\) drops out and the
differential is contraction with \(v_1\). After affine
projection along \(x\), exterior forms on this kernel thus
give a subalgebra. On the \(i\)-th chart the remaining
generator is \(p_i=\xi_i/y_i\), with
\[
                   dp_i=x+b_i,\qquad b_i=(D_1y)_i/y_i .
\]
Changing the polynomial variable to \(x+b_i\) cancels the
last pair. The inclusion is therefore a quasi-isomorphism
on every chart, proving \eqref{eq:vectorfield}.

\emph{Filtration and the class of \(x\).}
Filter the right side by forms of degree at most \(j\).
The first page consists of \(H^i(Q_0,\Omega^j_{Q_0})\)
in degree \(i-j\). These groups vanish off the diagonal.
On the diagonal they have dimension one for \(0\le j\le h\),
with one extra dimension at \(j=a\). Indeed, over the complex
numbers the quadric has an affine cell of dimension \(h\)
with complement a projective cone over the quadric of dimension
\(h-2\). Removing the vertex from the cone gives a line bundle.
Starting with two points in dimension zero, this gives an
affine paving with the stated cell counts. The cell closures
give algebraic cohomology generators by the localization
sequence in homology, hence diagonal Hodge types. Coherent
base change gives the same answer over \(k\). The class \(H\)
has all powers through \(H^h\) nonzero since its top degree
is two.

The spectral sequence degenerates in total degree zero,
giving the asserted filtration of \(M=H^0(\mathcal D_{\rm punct})\).
Subtract the total \v Cech coboundary of the local \(p_i\)
from the cocycle \(x\). The resulting representative consists
of the functions \(-b_i\) and, up to sign, the differences
\[
                 p_j-p_i=d\log(y_j/y_i)
\]
under the Euler identification. The differences represent
the hyperplane class in form degree one. The functions
supply the correction for contraction with \(v_1\).

By the nilpotent triple theorem choose
\(g:\Gm\to\mathrm{SO}(V,B)\) with
\(\Ad(g(t))D_1=t^2D_1\), taking \(g=1\) for \(D_1=0\).
On \(j\)-forms use \(t^{-2j}g(t)^*\). This respects products
and the differential since
\[
          g(t)^*\iota_{v_1}=t^{-2}\iota_{v_1}g(t)^* .
\]
The connected group acts trivially by pullback on the Hodge
groups, by complex comparison and homotopy. The distinct
weights \(-2j\) therefore split the filtration as an algebra.
The full representative of \(x\) has weight \(-2\). Indeed
on the chart of a linear form \(u\) the function
\(u(D_1y)/u(y)\) pulls back to \(t^{-2}\) times the
corresponding function for \(u g(t)\). The logarithmic
differences carry the same factor under the scaled action.
This computes the same cocycle on a translated cover.
Hence \(x\) corresponds to \(\pm H\). Its powers give a
chain of length \(h+1\), and the one remaining dimension
gives a block of length one. For \(h=0\) both lengths are one.

\emph{Duality at the vertex.}
Completion at \(x=0\) leaves \(M\) unchanged, since \(x\)
acts nilpotently. Flat base change to \(P\) commutes with
the finite affine \v Cech calculation. Over
\(B_0'=P[y_1,\ldots,y_m]\) let \(A_n'\) be the Postnikov
truncation at \(-n\) of \eqref{eq:quadricmodel}. Denote by
\(D_n'\) its weight-zero derived sections on \(y\ne0\).
For \(n\ge h\) they agree with the untruncated ones, since
the chart calculation of \eqref{eq:vectorfield} has
cohomology sheaves only in degrees \(-h,\ldots,0\).
Completion in \(y\) does not change individual homogeneous
pieces of a finite graded module over \(B_0'\).

We explain the determinant in using \(V\) in place of \(U\).
The block of \(D_1+xI\) invertible at zero eliminates
\(m-r\) pairs in passing to \eqref{eq:model}. In the
coordinates of Section~\ref{sec:quad} the extra smooth
variables are regular coordinates set to zero with their
Koszul partners. By Hom adjunction for that quotient their
dual cancels the extra canonical determinant and shift,
as in Section~\ref{sec:duality}. This holds also on a bounded
Postnikov truncation, since restriction of scalars preserves
truncations. Thus the dualizing calculation before elimination
uses \(\det V^\vee[m]\). The changes of coordinates preserve
the ideal of the vertex and the torus grading.

Each \(A_n'\) has a bounded resolution by finite graded free
modules over \(B_0'\). Lift homogeneous generators modulo
\((x,y)\) successively and use graded Nakayama over the local
degree-zero ring and finite global dimension. Reducing the
dual modulo \(x\) therefore computes the dual of
\(A_n'\otimes_P^{\mathbf L}k\) over \(k[y]\). Taking weight
zero commutes with both operations. Before taking component
invariants, the source of the comparison in
Corollary~\ref{cor:cutoff} is dual to
\begin{equation}\label{eq:vertex}
 H^1\!\left(\mathrm R\Gamma_{(y)}
          (A_n'\otimes_P^{\mathbf L}k)\right)_0
   \isom \coker\big(k\longrightarrow
                  H^0(D_n'\otimes_P^{\mathbf L}k)\big).
\end{equation}
Indeed on a graded free summand the top local cohomology
of \(k[y]\) has basis \(y_1^{-a_1}\cdots y_m^{-a_m}\)
with every \(a_i\ge1\). Taking the coefficient of
\((y_1\cdots y_m)^{-1}\) pairs opposite weights perfectly
with the canonical module \(k[y]\otimes\det V^\vee\).
Lower local cohomology vanishes by the coordinate \v Cech
complex. Applying the pairing to the resolution gives the
shift \([m]\) and exchanges degrees \(-1\) and \(1\).
For the displayed isomorphism use the localization triangle.
The affine weight-zero term is \(P\) in degree zero before
reduction, and localization commutes with the two-term
resolution of \(k\) over \(P\). These comparisons are
natural in the truncation.

Take \(n\ge\max(h,r)\). Corollary~\ref{cor:cutoff} now
computes the actual line. The right side of \eqref{eq:vertex}
is \(M/(k\cdot1+xM)\). Its induced filtration has only one
nonzero graded piece, in degree \(a\), equal to
\(H^a(Q_0,\Omega^a_{Q_0})/kH^a\). Indeed in the split ring
every diagonal group except the middle one is generated by
a power of \(H\), and in the middle exactly the line of
\(H^a\) is removed. For \(h=0\) this is functions on two
points modulo constants. The filtration is intrinsic and
component-equivariant, so identification with its sole
graded piece requires no choice of splitting. The dual
line survives component invariants by occurrence. Now
\eqref{eq:module} gives \eqref{eq:quadricline}.
\end{proof}

\paragraph{Evaluation before and after the matching fibre.}
The images of the simultaneous functions on \(M\) and on the
cuspidal line are related by
\[
       k[x]/(x^{m-1})\longrightarrow k,\qquad x\mapsto0 .
\]
Indeed each evaluation acts by its matching series
(Proposition~\ref{prop:degree}). Multiplication by \(x\) has
minimal polynomial \(T^{m-1}\), and the proof of
Theorem~\ref{thm:primitivequadric} gives a spherical evaluation
with nonzero linear coefficient. Compositional inversion after
subtracting the constant recovers \(x\) modulo \(x^{m-1}\).
On the dual of the primitive quotient \(M/(k\cdot1+xM)\),
with the determinant line in \eqref{eq:quadricline}, only the
constant term acts. For the sextic \(m=6\), so a length-five
Jordan block on \(M\) leaves a scalar action on the cusp.

\begin{corollary}[Sharp rank-one cutoff]\label{thm:sharpcut}
In Theorem~\ref{thm:primitivequadric} suppose further that
Frobenius is semisimple at eigenvalue one, so \(D_1=0\) and
\(m=r\). For every \(n\ge0\) the comparison in
Corollary~\ref{cor:cutoff} has source zero if \(n<r/2-1\)
and is an isomorphism onto the cuspidal line if \(n\ge r/2-1\).
\end{corollary}

\begin{proof}
The contraction differential in \eqref{eq:vectorfield}
vanishes. Thus Postnikov truncation on the punctured space
retains the forms in degrees \(0\) through \(b=\min(n,h)\),
with multiplication truncated above \(b\). The calculation
of the class of \(x\) descends under truncation and gives
\(\pm H\) in this ring. Consequently \(D_n'\) has cohomology
only in degree zero and
\[
             H^0(D_n')=\bigoplus_{j=0}^b
                          H^j(Q_0,\Omega^j_{Q_0}).
\]
Quotienting by \(x\) and removing constants gives zero for
\(b<a\) and the middle quotient for \(b\ge a\). Truncation
from any larger depth preserves the latter quotient
identically. Dualize \eqref{eq:vertex} and take component
invariants.
\end{proof}

\begin{example}[Different depths in the local algebra]
The form filtration and Postnikov truncation can differ when
\(D_1\ne0\). In the quadratic model take \(m=4\), \(r=2\),
\(y=(u,w)\) with two-dimensional entries,
\(D_1(u,w)=(w,0)\), and \(Q(y)=u^tJw\) for an invertible
alternating matrix \(J\). This form is nondegenerate and
\(D_1\) is skew-adjoint for it. At depth zero the equations
are \(w=-xu,\ x^2u=0\), with \(Q=0\) then automatic.
On removing the vertex and dividing by the grading one gets
\(\mathbf P^1\times\Spec k[x]/(x^2)\). Its sections modulo
\(x\) give just constants in degree zero, so \eqref{eq:vertex}
vanishes. Depth one suffices by the codimension argument in
Corollary~\ref{cor:cutoff}, since the minimal equations include
\(x^2u=0\). In contrast the semisimple model with \(r=2\)
already works at depth zero. This compares local algebras
without assuming an arithmetic realization of the partition
\((2,2)\).
\end{example}

\section{The Hermitian sextic and the two root families of \texorpdfstring{\(G_2\)}{G2}}\label{sec:sextic}

\begin{theorem}\label{thm:sextic}
Let \(B/\F_5\), \(X\) and \(\sigma\) be as in the genus-four example of Section~\ref{sec:opening}.
Then \(X\) has genus four and the two matrices of
Theorem~\ref{thm:matrix} can be taken to have dimensions and ranks
\[
  0\ \xrightarrow{\ \rk\,0\ }\ k^{31}\
            \xrightarrow{\ \rk\,30\ }\ k^{224}.
\]
The entire everywhere hyperspecial cuspidal isotype of split
\(\mathrm{SO}_5\) with the local classes of \(\sigma\) is a line.
On it each excursion acts by evaluation at \(\sigma\).
\end{theorem}

The verification for \(\mathrm{SO}_5\) in characteristic five
is in Appendix~\ref{sec:grouphyp}.

\subsection{Cubic cover and Frobenius square}
Choose \(\epsilon\in\F_{25}\) of order three. The two nonidentity
elements of the diagonal group generated by
\([x:y:z]\mapsto[\epsilon x:\epsilon^{-1}y:z]\)
have three distinct eigenvalues. Their only fixed points in the
plane are the coordinate points, none of which lies on \(B\).
The action is free. Frobenius inverts the generator, so it preserves
the subgroup. The quotient and the finite \'etale cover
\(\pi:B\to X\) descend to \(\F_5\). The smooth plane sextic has
genus ten. Hurwitz gives \(18=3(2g(X)-2)\), so \(g(X)=4\).

The permutation representation on a geometric fibre has geometric
image \(C_3\). A Frobenius lift acts on this subgroup by inversion,
so the full arithmetic image is \(S_3\). Write
\(\pi_*k=k\oplus\tau_0\), where \(\tau_0\) is the standard
two-dimensional representation of \(S_3\). Its determinant is the
constant-field sign character. Thus for \(\iota(F)=i\), \(i^2=-1\),
the system \(\tau=\tau_0\otimes\iota\) has trivial determinant and is
arithmetically irreducible. Choose its determinant pairing.

The norm \(a\mapsto a^6\) from \(\F_{25}\) to \(\F_5\) has one
preimage of zero and six of every other element. Count triples with
zero total norm according as zero, two or three entries are nonzero.
The corresponding numbers of norm triples are \(1,3\cdot4,4\cdot3\).
Consequently
\[
 \#B(\F_{25})
       =\frac{1+3\cdot4\cdot6^2+12\cdot6^3-1}{24}
       =126 .
\]
On \(H^1(B_{\overline{\F}_5},k)\) the twenty eigenvalues of \(F^2\)
have absolute value five and sum \(1+25-126=-100\). Equality in the
triangle inequality forces every one to equal \(-5\).
Frobenius on the rational Tate module of a finite-field Jacobian
is semisimple \cite[\S\S2--3]{Tate}. By duality the same holds on
first cohomology. Hence the point count gives the operator identity
\begin{equation}\label{eq:sexticsquare}
                   F^2=-5\,\id\quad\text{on }H^1(B_{\overline{\F}_5},k).
\end{equation}

Finite \'etale pushforward carries this identity to
\(H^1(X_{\overline{\F}_5},\tau_0)\). Tensoring by \(\iota\) changes
the square to \(5\,\id\). The two nontrivial geometric characters
of \(C_3\) contribute dimension \(2g(X)-2=6\) each by the Euler
characteristic formula, since both \(H^0\) and \(H^2\) vanish.
Frobenius interchanges their spaces. It therefore has eigenvalues
\(\sqrt5,-\sqrt5\), each six times, on \(H^1(X_{\overline{\F}_5},\tau)\).
The fourth-root twist is what makes the positive square root an
eigenvalue.

\subsection{Parameter and local data}
The value \(5^{-1/2}\) is an \(\ell\)-adic unit, so it defines a
continuous constant-field character \(\chi\). Equip
\(\chi\oplus\chi^{-1}\) with its hyperbolic alternating form and
take the orthogonal sum with \(\tau\). This gives
\(\sigma=\chi\oplus\tau\oplus\chi^{-1}\) in \(D=\mathrm{Sp}_4\).
The three arithmetic summands are distinct and irreducible.
Schur's lemma and the alternating forms give
\[
                  Z=\Gm\times\mu_2 .
\]
The torus acts by \(t,1,t^{-1}\) in the three positions, and the
nontrivial sign acts by \(-1\) on \(\tau\) alone.

In particular the ordinary data can be specified directly on \(X\).
If \(v\) has degree \(d\) and the cubic fibre has \(n_v\) rational
points over its residue field, the standard polynomial
\(\det(1-T\sigma(F_v))\) is
\[
 (1-5^{-d/2}T)\big(1-i^d(n_v-1)T+T^2\big)(1-5^{d/2}T).
\]
Indeed the trace on the permutation representation is \(n_v\).
These polynomials prescribe the local semisimple symplectic classes.

\subsection{Two matrices}
The adjoint representation of \(\mathrm{Sp}_4\) is the symmetric
square of its standard representation. With the torus just chosen,
its weight spaces are
\[
\begin{array}{c|ccccc}
 \text{weight}&2&1&0&-1&-2\\ \hline
 \text{system}&\chi^2&\chi\tau&
      \mathbf1\oplus\Sym^2\tau&\chi^{-1}\tau&\chi^{-2}.
\end{array}
\]
In degree two only \(\chi^2\) gives a fixed line, since its multiplier
\(5^{-1}\) cancels the top-cohomology multiplier \(5\). The two
terms involving a single \(\tau\) have vanishing geometric \(H^2\).
The weight-zero column has finite monodromy and the final column
has degree-two eigenvalue \(25\). In degree one only \(\chi\tau\)
can contribute fixed vectors, by the absolute values of the
Frobenius eigenvalues. The calculation following
\eqref{eq:sexticsquare} now gives
\[
\begin{array}{c|ccc}
  &\text{dimension}&\text{torus weight}&\text{component sign}\\ \hline
 U,\ W_1 &6&1&-1\\
 W_2,\ N &1&2&+1 .
\end{array}
\]
In particular \(s=l=1\). These torus weights use the character
of the first line of \(\sigma\). The grading cocharacter of
Lemma~\ref{lem:weights} is its inverse.

The coordinate \(x\) on \(\frz\) can be killed by a single ordinary
equation. For example, take \(u=\pi([1:2:0])\) of degree one and
the standard trace in \eqref{eq:parameters}. Its derivative is
\(5^{-1/2}-5^{1/2}\ne0\). Since \(Z\) acts trivially on \(\frz\),
we may set \(x=0\) after taking the covariants.

In degree \(-1\) of \eqref{eq:matrix} we have \(c=1\) and
\(a+2b=4\). Up to the factor \(\det U^\vee\otimes W_2\), the three
terms are
\[
    \bigwedge^4 W_1,\qquad
    \bigwedge^2 W_1\otimes N,\qquad \Sym^2 N .
\]
Each term including the common factor has torus weight zero and
trivial component sign. Their dimensions are \(15,15,1\).
Degree \(-2\) vanishes. In degree zero the two choices \(c=0,1\)
give respectively the even exterior powers of \(W_1\) and the odd
exterior powers tensored with \(U^\vee\), with the corresponding
line factors from \eqref{eq:matrix}. Again every weight and sign
cancels. Their total dimension is \(32+6\cdot32=224\).

To determine the rank, the bracket of two weight-one vectors in
\(\mathfrak{sp}_4\) is their alternating pairing times a nonzero vector
in the weight-two root line. Indeed under the identification with
the symmetric square, for a first-line vector \(v\) and middle-plane
vectors \(w,w'\) the bracket of \(vw\) and \(vw'\) is a nonzero
constant times \(\langle w,w'\rangle v^2\). Thus the differential
in Lemma~\ref{lem:cup} uses the symmetric perfect pairing on
\(H^1(X_{\overline{\F}_5},\chi\tau)\) obtained by combining
alternating cup product and alternating coefficients. Frobenius
preserves the pairing, as its multiplier on \(H^2(\chi^2)\) is
one. Its fixed space pairs perfectly with the coinvariants.

Choose bases of the line factors and use this pairing to identify
\(W_1\) with \(U^\vee\). For \(a=4,2\), the nonzero blocks of the
outgoing matrix, up to a nonzero scalar in each block, are
\[
 \begin{split}
 \partial_a:\bigwedge^a W_1&\longrightarrow
                         W_1\otimes\bigwedge^{a-1}W_1,\\
 w_1\wedge\cdots\wedge w_a&\longmapsto
     \sum_{i=1}^a(-1)^{i-1}w_i\otimes
              w_1\wedge\cdots\wedge\widehat w_i\wedge\cdots\wedge w_a .
 \end{split}
\]
Indeed at \(x=0\) the terms \(A_1(x)y\) and \([x,\eta]\)
vanish, the transpose of the quadratic term
would require \(c=2\), and the transpose of the \(y\xi\)-term in
\(d\zeta\) gives precisely this contraction. Exterior multiplication
composed with \(\partial_a\) is \(a\,\id\). The two images lie in
different exterior degrees. The last column, from \(\Sym^2N\),
is zero. Thus the relevant part of the complex is
\[
   0 \xrightarrow{\ \delta_{-2}\ }
       k^{15}\oplus k^{15}\oplus k
       \xrightarrow{\ \delta_{-1}\ } k^{224},
   \qquad
   \dim C_\sigma=31-0-(15+15)=1 .
\]
In intrinsic terms the kernel gives
\[
   C_\sigma\otimes\det(\frq/\frq^2)
      \isom \det U^\vee\otimes W_2\otimes N^{\otimes2}.
\]
The surviving weight is \(-6+2+4=0\) and the component acts by
\((-1)^6=1\). Its excursion values are the prescribed ones by
\eqref{eq:degree}. Corollary~\ref{cor:symplectic} identifies
the ordinary isotype with this same line. This proves
Theorem~\ref{thm:sextic}.

The two bounds in the paper have different effects here.
Corollary~\ref{cor:allstrict} allows \(n=1\) in
\eqref{eq:firstfibre}, improving the preliminary bound
\(n=5\). The successive sufficient depths from
Corollary~\ref{cor:cutoff} are six and four. In fact
Theorem~\ref{thm:primitivequadric} gives a four-dimensional
quadric. The matching coordinate has Jordan lengths \(5,1\)
before specialization, and the cusp is dual to
\(H^2(Q_0,\Omega^2_{Q_0})/kH^2\). Here \(D_1=0\), so
Corollary~\ref{thm:sharpcut} gives exact depth two.
Truncation at \(-1\) gives zero.
The surviving column in the free model
has \((a,c,b)=(0,1,2)\). It is dual, up to the canonical line, to
\(\eta\zeta^2\) in degree \(-5\) of the free presentation.
Deleting the degree \(-2\) generator \(\zeta\) deletes this
column. Postnikov truncation at \(-2\) preserves the line
because one resolves the truncated algebra before dualizing.

\subsection{Long roots and the two exceptional lines on the sextic}\label{sec:longroot}

For a simple dual group \(D\) let \(\theta\) be the highest
long root, \(\phi\) its root \(\SL_2\), and \(M=Z_D(\phi)\).
Grade by \(\theta^\vee\) and put \(V_{\rm H}=\frd_{-1}\).
The bracket with values in \(\frd_{-2}\) gives the symplectic
form of this Heisenberg representation.

\begin{corollary}[Long-root criterion]\label{cor:longroot}
Under Section~\ref{sec:inputs}, let \(\rho\) be a pure
weight-zero semisimple arithmetic system in \(M\) with finite
centralizer in \(M\). For the diagonal specialization
\eqref{eq:arthur},
\[
      \msp(\sigma)=\mathbf1_{L(X,V_{\rm H}\circ\rho,1/2)=0}.
\]
\end{corollary}

\begin{proof}
A root pairing to two with \(\theta^\vee\) must equal \(\theta\)
by the length bound. Thus the raising space is a line and
\(M\) fixes it. Its only boundary divisor is the origin. There
the raising kernel is the entire degree-minus-one space.
Apply Theorem~\ref{thm:reverse}.
\end{proof}

For the exceptional groups these are the representations on
the simply connected cover of the connected derived centralizer.
The system in the criterion uses the action of \(M\) itself.
\[
\begin{array}{c|c|c|r}
 D &\text{centralizer type}&V_{\rm H}&\dim V_{\rm H}\\ \hline
 G_2&A_1&\Sym^3 k^2&4\\
 F_4&C_3&\ker(\bigwedge^3 k^6\to k^6)&14\\
 E_6&A_5&\bigwedge^3 k^6&20\\
 E_7&D_6&\text{half-spin}&32\\
 E_8&E_7&\text{minuscule}&56
\end{array}
\]
To read the table, delete the unique simple root \(\alpha\)
pairing to one with \(\theta^\vee\). The other simple roots
give the centralizer diagram. The vector of root \(-\alpha\)
is highest for it, with labels
\(-\langle\alpha,\beta^\vee\rangle\) on the remaining nodes
\(\beta\). It generates degree minus one since each negative
simple-root bracket word of this degree uses \(-\alpha\)
exactly once. The labels give respectively three times the
fundamental weight, the third fundamental weight of \(C_3\)
and of \(A_5\), a spin node and the minuscule node of \(E_7\).
The dimensions also follow by subtracting the centralizer
dimension and three from \(\dim D\) and dividing by two.

\begin{theorem}[Non-tempered occurrence for split \(G_2\)]\label{thm:g2}
Let the characteristic be greater than three. The non-tempered
simultaneous spherical cuspidal labels for split \(G_2\) are
exactly the diagonal specializations below. In each row \(\rho\)
is an irreducible everywhere lisse determinant-one rank-two
system in the centralizing \(\SL_2\).
\[
\begin{array}{c|c|c}
 \text{Arthur root}&\text{centralizing root}&
                  \text{condition for one line}\\ \hline
 \text{long}&\text{short}& L(X,\Sym^3\rho,1/2)=0\\
 \text{short}&\text{long}& L(X,\rho,1/2)=0
\end{array}
\]
On the sextic quotient both labels for \(\rho=\tau\) occur.
The two orders of vanishing are \(14\) and \(6\), respectively.
\end{theorem}

\begin{proof}
The characteristic hypotheses are verified in Appendix~\ref{sec:g2hyp}. Write \(\alpha,\beta\) for the short and long
simple roots. The positive roots are
\[
  \alpha,\ \beta,\ \alpha+\beta,\ 2\alpha+\beta,\
                     3\alpha+\beta,\ 3\alpha+2\beta .
\]
By Theorem~\ref{thm:reverse} a non-tempered cusp has a
nontrivial Arthur \(\SL_2\). Make its cocharacter dominant
and denote the two simple-root values by \(a,b\).
If both are even, degree minus one vanishes, excluding occurrence
by the boundary criterion. If both are positive and at least
one is odd, at most one positive root has degree two. A
nonzero raising vector in a single root space forces the
cocharacter to be that coroot, since the lowering vector is
in the opposite root space. No coroot is regular in \(G_2\),
as each root has a perpendicular root. If one value is zero,
the other must divide two. This leaves precisely \((0,1)\)
and \((1,0)\), with unique raising roots \(3\alpha+2\beta\)
and \(2\alpha+\beta\) respectively.

For either root \(\gamma\), the centralizer of the triple is
the kernel of the root character on the degree-zero Levi
acting on the raising line. It is the root \(\SL_2\) for
the perpendicular root. Indeed the derived Levi is this
\(\SL_2\), and \(\gamma\) generates the characters of the
Levi quotient since it is primitive in the root lattice.
Ellipticity now says precisely that the semisimple rank-two
system is irreducible. For the long root the four degree-minus-one
weights under the other coroot are \(3,1,-1,-3\).
For the short root the two roots \(-\alpha,-\alpha-\beta\)
give weights \(1,-1\). In both cases the boundary is the origin.
This proves the two tests and their sufficiency. The two
labels are distinct by uniqueness of the enhancement.

Write \(\epsilon_{\rm sgn}\) for the sign of the permutation
system, so \(\epsilon_{\rm sgn}=\iota^2\). The character of
\(\Sym^3\tau_0\) on the identity, transpositions and three-cycles
is \(4,0,1\), giving
\[
 \Sym^3\tau=\iota^{-1}\oplus\epsilon_{\rm sgn}\iota^{-1}
                               \oplus(\tau\otimes\iota^2).
\]
On \(H^1(X_{\overline{\F}_5},k)\), \eqref{eq:sexticsquare}
gives normalized eigenvalues \(i,-i\), four each by duality.
The first two twists thus contribute four central zeros each.
The last contributes six by the two multiplicities computed
above for \(\tau\). All these actions are semisimple and the
degree-zero and degree-two factors are units at the centre.
The orders are \(4+4+6=14\) and \(6\).
\end{proof}

\section{Hermitian curves in unbounded genus and rank}\label{sec:family}

\subsection{Matrices in every genus of the family}
Let \(q\ge5\) be an odd prime power with \(q\equiv-1\bmod 3\).
Replace the sextic by the Hermitian curve
\[
                        B_q:x^{q+1}+y^{q+1}+z^{q+1}=0
\]
over \(\F_q\). The free cubic action descends as before. Its quotient
\(X_q\) has genus
\begin{equation}\label{eq:genus}
                   g=1+\frac{q(q-1)/2-1}{3}.
\end{equation}
The geometric cover group is \(C_3\) and a Frobenius lift inverts
it, so the permutation image is \(S_3\) regardless of the choice
of a base point. Use the same fourth-root twist and
\(\chi(F)=q^{-1/2}\).

\begin{corollary}\label{cor:hermitian}
Put \(r=2g-2\). The ordinary spherical cuspidal isotype of split
\(\mathrm{SO}_5\) for the corresponding parameter is one-dimensional.
The two matrices act between spaces of dimensions
\[
       0,\qquad 2^{r-1}-1,\qquad (r+1)2^{r-1},
\]
and have ranks \(0\) and \(2^{r-1}-2\).
\end{corollary}

\begin{proof}
The norm count gives
\[
 \#B_q(\F_{q^2})=
 \frac{3(q-1)(q+1)^2+(q-1)(q-2)(q+1)^3}{q^2-1}
       =q^3+1 .
\]
This attains the upper Weil bound for genus \(q(q-1)/2\).
As in \eqref{eq:sexticsquare}, \(F^2=-q\,\id\) on first cohomology.
After the twist the two geometric character spaces are exchanged,
and the eigenvalues on \(H^1(X_{\bar{\F}_q},\tau)\), here with
\(X=X_q\), are \(\pm\sqrt q\), each \(r\) times. Thus \(U,W_1\)
have dimension \(r\) and the weights and signs of the sextic
calculation are unchanged. The derivative of the standard trace
at any place of degree \(d\) is \(d(q^{-d/2}-q^{d/2})\ne0\).

In degree \(-1\) the admissible exterior degrees are the even
integers from zero through \(r-2\). Their binomial sum is
\(2^{r-1}-1\). In degree zero all even degrees occur for \(c=0\),
and all odd degrees with a factor \(U^\vee\) occur for \(c=1\).
Their dimensions give the stated target. The same cup differential
is injective on the positive exterior degrees. The remaining line
has trivial sign since \(r\) is even.
\end{proof}

\begin{corollary}[Exceptional lines in the tower]\label{cor:g2tower}
For \(X_q\) above the two \(G_2\) labels of Theorem~\ref{thm:g2}
have central orders \(4g-2\) and \(2g-2\) at the base.
Each restricted label occurs exactly at odd extension degrees.
\end{corollary}

\begin{proof}
The same calculation gives \(g+g+(2g-2)\) for the symmetric
cube. At odd degrees the cubic characters are still exchanged,
and every normalized fixed vector persists. At even degrees
\(\tau\) splits. The dominant grading is unchanged, since
passing from \(F\) to \(F^n\) multiplies the weight logarithms
and the degree by the same factor. The unique degree-two root
space still determines the root triple up to torus conjugacy,
but the corrected system now has a torus in its centralizer
inside the perpendicular \(\SL_2\). Thus there is no elliptic
enhancement.
\end{proof}

\subsection{Nonabelian centralizers in unbounded rank}\label{sec:nonab}

The same curve now supplies examples with \(s=d>l\).
Take the trivial Weil factor for the even strings and the
symplectic \(\tau\) of the cubic cover for the odd strings.
For \(m\ge1\) set
\[
  \Psi_m=\bigoplus_{j=1}^m
     \left(\mathbf1\boxtimes S_{2j}\ \oplus\
                           \tau\boxtimes S_{2j-1}\right),\qquad
                   n_m=m(3m+1)/2.
\]
Every summand is symplectic, the common centralizer is finite,
and the dimension is \(2n_m\). Write \(\sigma_m^*\) for the
diagonal specialization \eqref{eq:arthur}.

\begin{theorem}\label{thm:nonab}
Choose \(q\equiv-1\bmod3\) prime, \(q\ge5\), \(q>n_m\).
For split \(\mathrm{SO}_{2n_m+1}\) on \(X_q\), the ordinary
cuspidal type of \(\sigma_m^*\) occurs exactly once. Its
centralizer in the dual group is
\[
           \prod_{j=1}^m\GL_j \ \times\
           \prod_{j=1}^{m-1}\GL_j\ \times\ \mathrm O_m .
\]
For \(m\ge2\) it has nonabelian identity component. Deleting
any one string while retaining a longer one gives multiplicity
zero for the resulting group.
\end{theorem}

\begin{proof}
The positive odd weights have multiplicities \(m,m-1,\ldots,1\)
on the trivial Weil type. The positive even weights have
multiplicities \(m-1,\ldots,1\) on \(\tau\), and the zero
weight has multiplicity \(m\) on \(\tau\). This gives the
displayed centralizer. The only integer \(t_{ip}\) is
\(t=2g-2\) by the Frobenius calculation of
Corollary~\ref{cor:hermitian}. It is positive and even.
Corollaries~\ref{cor:initial} and~\ref{cor:symplectic} give
the assertion. After deletion the next length has no predecessor,
so Theorem~\ref{thm:strings} gives zero. The group hypotheses
follow from Appendix~\ref{sec:grouphyp}.
\end{proof}

For example, take \(m=2\) and \(q=11\). Then \(g=19\), the
group is split \(\mathrm{SO}_{15}\), and
\[
     Z=\GL_2\times\Gm\times\Gm\times\mathrm O_2,\qquad
     l=5,\quad d=s=7,\quad r=7\cdot36=252 .
\]
In coordinates \(E\) consists of a symmetric \(2\times2\)
matrix \(C\), a row \(v\) of length two and a second row \(w\)
on an orthogonal plane with inverse form \(C_0\).
Up to nonzero constants,
\[
       J=(\det C)(vCv^t)(wC_0w^t),\qquad
       \Delta=J^{36},\qquad P=J^{18}.
\]
Indeed the three factors cut out the boundary by
Lemma~\ref{lem:chainorbit}, and their product has degree seven.
Each vanishes to order one generically on its components, or
one can use the reduced divisor of \(J\) and equality of degrees.
All exponents in \eqref{eq:factordelta} are \(36\).
Deleting \(\tau\boxtimes S_1\) gives a parameter for split
\(\mathrm{SO}_{13}\). It still has a pure elliptic enhancement,
but the length-two string now lacks its predecessor. Thus the
two groups give respectively a line and zero on the same curve.

\subsection{Independent quadratic twists}
The preceding curves also give examples for which the rank of the
connected centralizer grows. Here the fixed-space dimensions for
the off-diagonal terms need not be known individually.

\begin{theorem}\label{thm:unbounded}
For every integer \(m\ge1\), let \(q>2m+3\) be a prime congruent
to \(-1\bmod3\). On the curve \(X_q\) of genus \eqref{eq:genus}
there are at least
\[
                              \binom{2^g}{m}
\]
distinct everywhere hyperspecial cuspidal types for split
\(\mathrm{SO}_{4m+1}\) with multiplicity one, connected dual
centralizer of rank \(m\), and \(s=m\). Each generalized excursion
space is a line.
\end{theorem}

\begin{proof}
Pullback from \(X_q\) to \(B_q\) is injective on rational
\(2\)-adic cohomology by the trace identity. Thus \(F^2=-q\,\id\)
on \(H^1(X_{\bar{\F}_q},\Q_2)\) with \(X=X_q\), and also on its
torsion-free integral lattice. The reduction of that lattice is
the space of geometric quadratic characters, by the coefficient
sequence and torsion-freeness of top cohomology. It has dimension
\(2g\) over \(\F_2\), and \((F-1)^2=0\) on it. Hence at least
\(2^g\) geometric quadratic characters are fixed by Frobenius.
They extend to arithmetic characters: choose a Frobenius lift to
split the procyclic constant-field quotient, and assign it value
one. Fix such extensions once and for all.

Choose \(m\) distinct geometric characters with these extensions
\(\nu_1,\ldots,\nu_m\). The orthogonal direct sum of symplectic
spaces gives the parameter
\[
       \sigma_m=\bigoplus_{i=1}^{m}
             \big(\chi\nu_i\oplus\tau\nu_i\oplus\chi^{-1}\nu_i\big)
                                   \quad\text{in }\mathrm{Sp}_{4m}.
\]
The character summands are distinct. The rank-two factors are
pairwise nonisomorphic, since on the geometric group the two
characters of \(\tau\) differ by a character of order three,
whereas \(\nu_i\nu_j\) for \(i\ne j\) has order two. It follows
that
\[
         Z=T\times(\mu_2)^m,\qquad T=\Gm^m.
\]
Write \(e_i\) for the character of \(T\) on \(\chi\nu_i\).
The \(j\)-th sign acts by minus identity on \(\tau\nu_j\).

For any arithmetic quadratic character \(\nu\), put
\[
            u(\nu)=\dim H^1(X_{\bar{\F}_q},\chi\tau\nu)^F .
\]
We have \(u(1)=2g-2\) by Corollary~\ref{cor:hermitian}.
In fact \(u(\nu)\) is even for every \(\nu\).
The two nontrivial inverse geometric characters split the cohomology
into two spaces of the same even dimension \(2g-2\). The symmetric
cup pairing is zero on each space and pairs them perfectly.
Frobenius interchanges the spaces and preserves the form. In dual
bases its matrix and the matrix of the form are
\[
             F=\begin{pmatrix}0&A\\ A^{-t}&0\end{pmatrix},
               \qquad
             J=\begin{pmatrix}0&I\\ I&0\end{pmatrix}.
\]
Indeed \(F^tJF=J\) forces the indicated lower-left block. A fixed
vector has the form \((A w,w)\) with \((A-A^t)w=0\).
An alternating matrix has even rank, which proves the parity
claim also in the presence of Jordan blocks.

In the adjoint symmetric square only the terms
\(\chi^2\nu_i\nu_j\) have the weight needed for a fixed class
in degree two. For \(i\ne j\) the geometric character is
nontrivial, so top cohomology vanishes. The diagonal terms give
\(N\) with weights \(2e_i\), all with trivial component action.
In particular \(s=l=m\). In degree one the possible fixed classes
come exactly from the terms \(\chi\tau\nu_i\nu_j\), with weight
\(e_i\) and the \(j\)-th sign acting by \(-1\). Put
\[
                  r_i=\sum_{j=1}^m u(\nu_i\nu_j).
\]
Each \(r_i\) is even and at least \(2g-2\). Every component
acts trivially on \(\det U\), since each sign exponent is a sum
of even integers. Equation~\eqref{eq:mono} now has the unique solution
\[
                         b_i=r_i/2-1\ge0 .
\]
The other determinant factors have trivial component action.
Theorem~\ref{thm:signintro} gives the line. The Lie hypotheses hold
by the verification in Appendix~\ref{sec:grouphyp}, with \(n=2m<q\).

Finally the multiset of characters \(\chi\nu_i\) recovers the
chosen subset from the parameter. These summands are distinguished
from their inverses by their Frobenius absolute values and from
the middle constituents by dimension. Distinct subsets therefore
give distinct simultaneous labels and, by
Corollary~\ref{cor:symplectic}, distinct ordinary spherical types.
\end{proof}

\contentsgroup{Discrete multiplicities and the graded comparison}

\section{Classical discrete multiplicities and cuspidal supports}\label{sec:residual}

We compute discrete multiplicities for classical parameters
with strings of length at most two and for the two root
families of split \(G_2\). For \(G_2\) we also classify all
spherical residues with maximal-Levi cuspidal support
(Theorem~\ref{thm:g2res}). Sections~\ref{sec:adjointsupport}
and~\ref{sec:contact} give a uniform argument for contact
parabolics. These calculations are independent
of the announced comparison of Section~\ref{sec:graded}.
Use a complex realization compatible with the positive square
root of \(q\).

\subsection{Classical strings of length at most two}
Let \(G\) be split \(\mathrm{SO}_{2N+1}\) or
\(\mathrm{Sp}_{2N}\), so \(D\) is symplectic or odd special
orthogonal, respectively. Assume Section~\ref{sec:inputs} for
\(G\) and its smaller classical groups. A group of rank zero
contributes the constant line.

Consider the pure elliptic enhancement
\begin{equation}\label{eq:shortstrings}
       \bigoplus_{i=1}^h R_i\boxtimes S_2\ \oplus\
                      T\boxtimes S_1,\qquad T=\bigoplus_p T_p
\end{equation}
in the notation of \eqref{eq:strings}. Thus each list is
multiplicity free. The \(R_i\) have form type opposite to the
standard space and the \(T_p\) have its type. Put
\[
           B_0=\{i:L(X,R_i\otimes T,1/2)\ne0\}.
\]
An empty product of \(L\)-functions is one.

\begin{theorem}[Cuspidal support of the discrete line]\label{thm:height}
The ordinary hyperspecial discrete multiplicity is one.
The line is cuspidal exactly when \(B_0\) is empty. Otherwise
it is the simultaneous residue at \(s_i=1/2\), \(i\in B_0\),
of normalized induction from the general linear cusps for
\(R_i|\cdot|^{s_i}\) and the unique spherical classical cusp for
\[
          \bigoplus_{j\notin B_0}R_j\boxtimes S_2
                      \ \oplus\ T\boxtimes S_1 .
\]
This determines the cuspidal support up to association.
\end{theorem}

\begin{proof}
\emph{Cuspidal cores.}
Theorem~\ref{thm:strings} tests each length-two string against
all of \(T\). The central value of the product vanishes exactly
when at least one predecessor works. Removing any set \(S\)
of length-two strings leaves all these tests for the remaining
strings unchanged. Thus the remaining parameter gives a cusp
exactly when \(B_0\subseteq S\), and then gives one ordinary line
by Corollaries~\ref{cor:symplectic} and~\ref{cor:orth}.

\emph{Exhaustion of the inducing data.}
Use cuspidal support, constant terms and the residue decomposition
of M\oe glin--Waldspurger \cite[Chs.~II--V and Appendix~II]{MW}.
Compact averaging commutes with residues, and hyperspecial
vectors in induction use hyperspecial vectors on the Levi.
Normalized Satake for a classical parabolic adds to the standard
system of the smaller group each general linear block and its
dual. The classical cusp has an excursion parameter by \cite{VL}.
Each general linear cusp gives an irreducible pure system of
weight zero after a degree twist by \cite{LL}. Indeed one can
first make its central character finite by such a twist. After
this normalization the determinant at one closed place fixes
a positive power of the total twisting scalar as a product of
prescribed algebraic \(\ell\)-adic units times a root of unity.
The twist therefore admits an \(\ell\)-adic realization.
Chebotarev and semisimplicity identify the full direct sum with
the specified standard system.

A weight-zero simple is self-dual and occurs once, so cannot be
in a block and its dual. The other simples are
\(R_i|\cdot|^{\pm1/2}\). Each inducing block removes one such
pair. Up to association the candidate data are thus indexed by
a subset \(S\) with exponents \(1/2\) and the remaining classical
core. In particular \(B_0\subseteq S\).

\emph{Poles at the candidate.}
Write \(c(M,z)=L(X,M,z)/L(X,M,z+1)\), using \(q^{-z}\)
as variable, and set
\[
 Q_i=\begin{cases}
       \Sym^2 R_i & D\text{ symplectic},\\
       \bigwedge^2R_i & D\text{ odd orthogonal}.
     \end{cases}
\]
The following are the factors of the spherical Weyl terms,
up to holomorphic units, for the indicated inverted root sets.
\[
\begin{array}{ll}
 \text{block reversal}&
       c(Q_i,2s_i)c(R_i\otimes T,s_i)
          \displaystyle\prod_{j\notin S}
                c(R_i\otimes R_j,s_i-1/2)c(R_i\otimes R_j,s_i+1/2)\\[2pt]
 \text{two blocks}&
       c(R_i\otimes R_j,s_i-s_j)\ \text{or}\
       c(R_i\otimes R_j,s_i+s_j).
\end{array}
\]
To see this, the spherical simple-root integral with coroot
monomial \(z\) gives
\(1+(1-q_v^{-1})\sum_{b\ge1}z^b=(1-q_v^{-1}z)/(1-z)\).
The unit ball contributes one and the \(b\)-th shell has
measure \((1-q_v^{-1})q_v^b\) and section value \(q_v^{-b}z^b\).
Multiply along a reduced word. On a reversed block with
eigenvalues \(a_u\), the internal products \(a_u a_v\) use
\(u\le v\) for the symplectic dual and \(u<v\) for the odd
orthogonal dual. Products with the core use its full standard
list, including the middle eigenvalue in odd dimension.
Between blocks one gets products or ratios, and each \(R_j\)
is self-dual. This gives the displayed factors by continuation.

For \(i\ne j\), \(R_i\otimes R_j\) has no arithmetic invariants.
Its \(L\)-function is finite and nonzero at \(0,1,2\).
Indeed the degree-one zeros have real part \(1/2\), and the
possible poles at the indicated real arguments would require a
trivial constituent by duality and purity. In contrast \(Q_i\)
has exactly one invariant by the form type and irreducibility,
so its \(L\)-function has a simple pole at one and is regular
and nonzero at two. The denominator for \(R_i\otimes T\) at
\(3/2\) is a unit. Thus a reversal has a simple coordinate
pole at \(s_i=1/2\) precisely for \(i\in B_0\). All pair
interactions are units there.

Cuspidal constant terms detect the polar divisors and bound
their orders. Indeed an undetected leading coefficient would
be cuspidal and orthogonal to the cusps by unfolding.
An isolated residue in \(|S|\) variables requires the polar
normals through the point to span the relative dual space.
Here the only possible normals are the coordinate vectors
indexed by \(S\cap B_0\). Hence \(S=B_0\).

\emph{Top residue.}
For nonempty \(B_0\), multiply the Eisenstein series of the
flat spherical section by \(\prod_{i\in B_0}(s_i-1/2)\) and
specialize. In the inducing constant term the signed Weyl
element reversing all the blocks without permutation gives
a nonzero coefficient by the unit calculations. Projection
to the ordered cuspidal tensor separates it from every other
surviving term, since all surviving signs are negative and
the blocks are distinct. All surviving normalized cuspidal
exponents on associate parabolics have every coordinate
\(-1/2\). Their weighted initial sums are strictly negative,
giving square integrability. Specialization gives the stated
spherical character.

The inducing hyperspecial space is one-dimensional by the
core calculation and general linear multiplicity one.
Simple coordinate poles make the top residue depend only on
the value of the section. Reordering the blocks gives the
same line by the intertwining functional equations, since
the interchange factors at zero are units. Thus there is at most
one copy. For empty \(B_0\) no proper support survives, and
the cuspidal count already gives one.
\end{proof}

\subsection{A single central value}
For split \(\mathrm{SO}_5\) take \(\tau\) everywhere lisse,
irreducible of rank two and determinant one. It is symplectic
and pure of weight zero. With \(\chi(F)=q^{-1/2}\) put
\(\sigma=\chi\oplus\tau\oplus\chi^{-1}\) in \(\mathrm{Sp}_4(k)\).

\begin{corollary}[Cusp or residue]\label{thm:residual}
The ordinary everywhere spherical multiplicities are
\[
  m_{\rm cusp}=\mathbf1_{L(X,\tau,1/2)=0},\qquad
  m_{\rm res}=\mathbf1_{L(X,\tau,1/2)\ne0}.
\]
In the second case the line is the residue from the isotropic-line
parabolic.
\end{corollary}

\begin{proof}
Take \(R_1=\mathbf1\) and \(T=\tau\) in
Theorem~\ref{thm:height}. The inducing classical cusp is the
one attached to \(\tau\) on \(\mathrm{PGL}_2=\mathrm{SO}_3\).
The spherical intertwining scalar is, up to a unit,
\begin{equation}\label{eq:rankone}
        \frac{L(X,\tau,s)}{L(X,\tau,s+1)}
                   \frac{\zeta_X(2s)}{\zeta_X(2s+1)} .
\end{equation}
The three coroot monomials at \(v\) are
\(q_v^{-s}\alpha_v^{\pm1},q_v^{-2s}\), where
\(\alpha_v^{\pm1}\) are the eigenvalues of \(\tau\).
\end{proof}

\begin{example}[A purely residual line over \(\F_5\)]\label{ex:genusonecover}
Let \(Y:y^2=x^3+1\) over \(\F_5\). It has six rational points
and Frobenius polynomial \(T^2+5\), with distinct roots
\(1,-1\) modulo three. Quotient by the order-three subgroup on
which Frobenius acts by \(-1\). This gives a connected cubic
\'etale cover of a genus-one curve \(X\). The trace-zero
permutation system has geometric characters of order three
exchanged by Frobenius and its determinant is the constant
quadratic character. Twisting by the constant character with
value \(i\) gives an irreducible determinant-one \(\tau\).
Each geometric character has zero \(H^0,H^2\) and, by the
genus-one Euler characteristic, zero \(H^1\). Hence
\(L(X,\tau,s)=1\) identically. Corollary~\ref{thm:residual}
gives one residual line and no cusp. The genus-four sextic
of Section~\ref{sec:sextic} gives one cusp and no residue.
\end{example}

Under the additional input of Section~\ref{sec:graded}, the
graded and discrete lines in Theorem~\ref{thm:height} have
equal dimension. The calculation does not choose an isomorphism
from the Clifford line to the residue.

\subsection{Excluding a residual line after the middle system splits}

There is an additional issue when the weight-zero part is no
longer elliptic. Its dual pairs can now appear in general linear
inducing blocks. We exclude these blocks by a norm argument.

\begin{proposition}[One extreme pair]\label{prop:wall}
In the same two families let the standard system be
\[
           R|\cdot|^{1/2}\ \oplus\ T\ \oplus\ R|\cdot|^{-1/2},
\]
where \(R\) is irreducible self-dual of the opposite form type
and \(T\) is any semisimple system of the standard form type.
Both are everywhere lisse and pure of weight zero, with the
required total determinant. If \(T\) fails to be a multiplicity-free
sum of self-dual simples of the standard type, the ordinary
spherical discrete multiplicity is zero.
\end{proposition}

\begin{proof}
A cusp would give a pure elliptic enhancement. The two
extremes force \(R\boxtimes S_2\), leaving precisely the
length-one system \(T\), impossible by \eqref{eq:strings}.
The same argument excludes cuspidal data with just the extreme
pair removed and \(T\) left as the classical core.

Suppose a noncuspidal discrete eigenvector exists. Take a nonzero
cuspidal constant-term exponent on a standard parabolic, using
normalized constant terms. The inducing data are determined as
in Theorem~\ref{thm:height}. All general linear coordinates
have real exponent zero except possibly one with absolute
real exponent \(1/2\). The strict square-integrability inequalities
require every weighted initial sum to be negative. Thus the
first coordinate is \(-1/2\) in real part and all others have
real part zero. There must be at least one other coordinate by
the core exclusion above.

We give the analytic argument at this wall of the chamber.
Use normalized induction with the unitary parts absorbed into
the cuspidal datum. In the unfolding against the constant term,
the evaluation point is the negative conjugate exponent, so
we can take
\[
                   s^0=(1/2,0,\ldots,0).
\]
Write \(z_i=q^{-s_i}\). For a Laurent polynomial \(f\) on the
unramified twist torus let \(\theta(f)\) be the pseudo-Eisenstein
series of the spherical inducing vector with Mellin transform
\(f\). The two unfolding identities we use are the following
\cite[Chs.~II--III]{MW}.
\begin{enumerate}
\item Pairing \(\theta(f)\) with the fixed discrete vector gives
a finite linear combination of jets of \(f\) at the negatives
of the conjugate cuspidal exponents. The contribution at \(s^0\)
is nonzero for a suitable choice of the vector and \(f\).
Indeed the constant term is a finite sum of exponentials times
polynomials in the degrees. Summation against the inverse Mellin
coefficients of \(f\) gives the indicated derivatives.
\item The squared norm is a finite sum of integrals on a
sufficiently positive contour, up to fixed measure factors, of
\[
        f(s)\,\overline{f(-w\bar s+\eta_w)}\,c_w(s)\,d\Im s .
\]
Here \(w\) is an associate signed permutation, \(\eta_w\) is
a unitary shift and \(c_w\) is the corresponding spherical
intertwining scalar. This follows by unfolding one series and
taking the cuspidal constant term of the other. The shifts allow
for equivalences of the unitary data. One may work on the
covering torus, summing over the finite group of self-twists.
\end{enumerate}

At \(s^0\) the only possible polar divisor of any \(c_w\) is
\(s_1=1/2\), simple, and it requires reversal of the first
block. In fact interactions of the first block with a unitary
block or the weight-zero core have argument \(1/2\) and a
regular denominator at \(3/2\). Interactions among unitary
blocks, their self-squares and their interactions with the core
have argument zero. At zero the poles of the numerator and
denominator of \(L(X,M,s)/L(X,M,s+1)\) cancel. Each has order
equal to the multiplicity of the trivial constituent in the
pure semisimple system \(M\), with order zero allowed.
The same root calculation as above applies with duals inserted
for non-self-dual unitary blocks. The position of the extreme
block first is essential for the difference roots.

All scalars are rational in the \(z_i\). Choose a common Laurent
factor \(P\), nonzero at \(s^0\), clearing all their denominator
factors except \(z_1-q^{-1/2}\) when present. This is possible
by the preceding local calculation in the Laurent polynomial
ring. Enlarge \(P\) to kill every unwanted evaluation jet in
the first identity, and choose a further polynomial factor so
the resulting \(f_0\) still pairs nontrivially. This is finite
jet interpolation at distinct points of the covering torus,
with coincident evaluations combined.

Now use
\[
               f_m=f_0\,\frac1m\sum_{b=0}^{m-1}z_2^b .
\]
The pairing with the discrete vector is a polynomial in \(m\):
at \(z_2=1\) every derivative of the average is a normalized
sum of polynomial values in \(b\). It is nonzero at \(m=1\).
On the other hand shift the norm contours to real part zero.
The only additional integrals are simple residues at
\(z_1=q^{-1/2}\) with all other variables unitary. On these
residues the reflected argument has nonnegative real parts
because the first block has been reversed. Hence both averages
are bounded by one on every resulting contour. The first
average tends to zero almost everywhere since the second
coordinate remains a free unitary variable. The remaining
integrands are bounded on compact tori after cancellation,
and the simple residue takes no derivatives. Dominated
convergence gives \(\|\theta(f_m)\|_2\to0\), contradicting
Cauchy--Schwarz for the nonzero polynomial pairing.
\end{proof}

The same norm calculation explains the positive representative
used in Theorem~\ref{thm:height}. For any ordered cuspidal
exponent there the real evaluation coordinates are \(\pm1/2\).
At that point every two-block argument is \(0,1\) or \(-1\)
and gives a unit, since the blocks are distinct and pure.
After clearing factors away from the point, only coordinate
poles remain. Of these only the positive ones are crossed on
the way to the unitary torus, each simple and reversing its
block. The reflected coordinates on every resulting torus
therefore also have real parts in \(\{0,1/2\}\). A negative
evaluation coordinate \(s_j^0=-1/2\) is excluded by replacing
the average in the proof by \((z_j/q^{1/2})^m\): both factors
decay uniformly but the evaluation pairing is polynomial in
\(m\) and nonzero at zero. For a positive coordinate with no
pole use \((q^{-1/2}/z_j)^m\). The first factor decays and
the other stays bounded. Thus every coordinate must be positive
and must supply a pole, even if one starts with arbitrary
ordered associate data.

\subsection{Dual pairs at arbitrary string lengths}

\begin{proposition}[Exclusion from the discrete spectrum]\label{prop:nonself}
In the two classical families of Theorem~\ref{thm:height}
suppose the prescribed standard system is a semisimple sum
of pure irreducibles with real degree twists. If a weight-zero
normalization \(R\) of any constituent is not self-dual,
the ordinary spherical discrete multiplicity is zero.
In particular a loss by splitting into dual pairs in
Theorem~\ref{thm:dyadic} is a loss of the whole discrete
space at any string length.
\end{proposition}

\begin{proof}
A pair \(R,R^\vee\) in the pure system supplies a torus
centralizing both factors of an enhancement, scaling the
two isotypic spaces inversely. Hence neither a cusp nor the
classical cusp in a proper support can contain this pair.
In any competing cuspidal support at least one general linear
block has pure system \(R\) or \(R^\vee\), by the standard
system comparison in Theorem~\ref{thm:height}.

Use a dominant real representative \(s_1\ge\cdots\ge s_a\ge0\)
for the induction data, absorbing imaginary phases in the
pure systems \(R_i\). Put \(v_i=1,-1,0\) according as
\(R_i\) is \(R,R^\vee\), or neither. We show that every
possible polar normal through this point annihilates \(v\).

In the positive root products of the spherical intertwining
operators the factors between blocks have arguments
\(s_i-s_j\) or \(s_i+s_j\), \(i<j\), with coefficients
\(R_i\otimes R_j^\vee\) or \(R_i\otimes R_j\).
At a nonnegative argument the denominator is nonzero, and
at zero the two possible poles cancel. A difference pole
requires equal types and a sum pole dual types. Thus
\(v_i-v_j=0\) or \(v_i+v_j=0\), respectively. A self-square
factor with \(v_i\ne0\) has no invariant constituent.

A block reversal includes all its interactions with the
classical core. For a string \(S\boxtimes S_h\) of that core,
the product telescopes to
\[
   \prod_{j=0}^{h-1} c(R_i\otimes S,s_i-(h-1)/2+j)
     =\frac{L(X,R_i\otimes S,s_i-(h-1)/2)}
            {L(X,R_i\otimes S,s_i+(h+1)/2)} .
\]
When \(v_i\ne0\), the numerator has no pole since \(S\) is
self-dual, and the denominator is nonzero by weights.
This cancellation must precede the pole count for long
strings. Thus all polar normals annihilate the same nonzero
vector. In the cuspidal-support residue construction
\cite[Chs.~III--V]{MW}, an isolated discrete contribution
requires polar normals of full relative rank, as in
Theorem~\ref{thm:height}. Intersections retaining this
direction give no such contribution.
\end{proof}

\section{Spherical residues from maximal Levis of split \texorpdfstring{\(G_2\)}{G2}}
\label{sec:g2disc}

Return to split \(G_2\) in characteristic greater than three.
Theorem~\ref{thm:g2} decides which non-tempered simultaneous
labels give cusps. We now determine the ordinary discrete
multiplicities on both root families and classify the full
contribution from cuspidal data on maximal Levis. The argument
uses the actual Eisenstein series and is independent of
Section~\ref{sec:graded}. For the number-field residual spectrum
see \cite{Kim}, and for the intertwining factors in Eisenstein
cohomology see \cite{BG}.

Use the short and long dual simple roots \(\alpha,\beta\) of
Theorem~\ref{thm:g2}. Name the two parabolics by the dominant
root \(\gamma\) on the dual side, with
\[
  \theta=3\alpha+2\beta\quad\text{(long)},\qquad
  \theta'=2\alpha+\beta\quad\text{(short)}.
\]
The dual Levi is \(Z_D(\gamma^\vee)\). Use normalized induction
of an everywhere spherical unitary cuspidal representation
\(\pi\) of its corresponding \(\GL_2\), twisted by
\(|\det|^s\). Absorb the imaginary part of the exponent into
\(\pi\) and choose the positive representative. Write \(\rho\)
for its rank-two system and \(\omega=\det\rho\). We explain
below why the parameter at a pole admits this arithmetic
realization even for initially arbitrary unitary degree twists.

\begin{theorem}[Maximal-Levi residues of \(G_2\)]\label{thm:g2res}
Up to association and reparametrization by unitary degree twist,
the complete list of spherical residues with maximal-Levi
cuspidal support is
\begin{equation}\label{eq:g2res}
\begin{array}{c|c|l}
 \gamma &s&\text{condition}\\ \hline
 \theta &1/2& \omega=1,\quad L(X,\Sym^3\rho,1/2)\ne0\\
 \theta'&1/2& \omega=1,\quad L(X,\rho,1/2)\ne0\\
 \theta &1  & \rho\text{ is the standard system of an }S_3
                         \text{ quotient}.
\end{array}
\end{equation}
Each entry gives a simple pole and exactly one ordinary
hyperspecial discrete line, entirely residual. Its Hecke
character determines the row and the inducing system.
The last row is parametrized by connected non-Galois
\'etale cubic covers of \(X\) up to isomorphism.
\end{theorem}

\begin{proof}
\emph{Root data and normalization.}
The coroots are
\(\theta^\vee=\alpha^\vee+2\beta^\vee\) and
\((\theta')^\vee=2\alpha^\vee+3\beta^\vee\).
The degrees of \(a\alpha+b\beta\) are respectively \(b\)
and \(a\). The derived Levi root is respectively \(\alpha\)
and \(\beta\). Its coroot and the primitive central cocharacter
\(\gamma^\vee\) generate a sublattice of index two, and
their half-sum is integral. Thus the Levi is
\((\SL_2\times\Gm)/\mu_2=\GL_2\), with \(\gamma^\vee(z)\)
acting as \(zI\) on the standard two-space \(V\). On the
original Levi the determinant character is dual to this
central cocharacter, with sign chosen by the parabolic.

For \(\theta\) the four roots of degree one have derived
weights \(-3,-1,1,3\). For \(\theta'\) the roots of degree
one are \(\alpha,\alpha+\beta\) and those of degree three
are \(3\alpha+\beta,3\alpha+2\beta\). Each pair has derived
weights \(-1,1\). The unique degree-two root in each case
has derived weight zero. Since \(zI\) acts by \(z^j\) in
degree \(j\), the graded dual radicals are
\[
\begin{array}{c|ccc}
 &1&2&3\\ \hline
 \theta&\Sym^3 V\otimes\det^{-1}&\det&0\\
 \theta'&V&\det&V\otimes\det .
\end{array}
\]
With \(c(M,z)=L(X,M,z)/L(X,M,z+1)\) as above, this gives the
spherical relative intertwining scalars up to units
\begin{align}
 c_\theta(s)&=c(\Sym^3\rho\otimes\omega^{-1},s)c(\omega,2s),
       \label{eq:g2long}\\
 c_{\theta'}(s)&=c(\rho,s)c(\omega,2s)c(\rho\otimes\omega,3s).
       \label{eq:g2short}
\end{align}
Indeed a weight of degree \(j\) and unitary eigenvalue \(u\)
supplies the simple-root factor
\((1-q_v^{-1}z)/(1-z)\) at \(z=u q_v^{-js}\).
Multiplication over the radical roots and then over the places
gives the formulas.

\emph{Positive poles.}
After a unitary degree twist making the central character
finite, Laurent Lafforgue's theorem \cite{LL} gives a pure
irreducible rank-two system. Its algebraic closure of monodromy
is reductive, so the displayed polynomial representations
and determinant twists are semisimple. For a pure weight-zero
system \(M\), the cohomological formula and weights
\cite{Weil} give at real \(z>0\) a possible pole of \(L(X,M,z)\)
only at one. Its order is the multiplicity of the trivial
constituent: \(H^2\) is the degree-two twist of geometric
coinvariants, and the zeros from \(H^1\) have real part \(1/2\).
Every denominator in \eqref{eq:g2long}--\eqref{eq:g2short}
is a unit there.

To restore an arbitrary unitary phase \(u\) on degree one,
the eigenvalues in a degree-\(j\) factor are multiplied by
\(u^j\). A pole at positive real \(s\) requires \(js=1\)
and \(u^j\) times a normalized degree-two eigenvalue equal
to one. That eigenvalue is algebraic and an \(\ell\)-adic
unit. Hence \(u\) is also algebraic and an \(\ell\)-adic
unit, so it defines a continuous arithmetic character under
our coefficient identification. This justifies applying the
trivial-constituent test to the restored system at every
candidate pole.

The degree-two factor has a simple pole just when
\(s=1/2\) and \(\omega=1\). At this point the degree-one
numerator is regular and cancels the pole exactly at a
central zero. The degree-three factor is a unit. Neither
\(\rho\) nor \(\rho\otimes\omega\) has an invariant line,
so this exhausts the short-root poles.

\emph{The twisted cubic.}
The remaining possibility is \(s=1\) on the long ray.
It requires a nonzero fixed vector in
\(\Sym^3 V\otimes\det^{-1}\). For the binary cubic model
of this representation see \cite{GGS}. A repeated factor
would single out an invariant line, contradicting
irreducibility. For three distinct factors the projective
stabilizer permutes the three lines arbitrarily and faithfully.
Each permutation lifts uniquely to a linear transformation
fixing the twisted cubic, since a scalar \(zI\) acts by \(z\).
The stabilizer is therefore \(S_3\). All its proper subgroups
are cyclic, so an irreducible image must be the full group in
its standard representation. Conversely, for that representation
\[
    \Sym^3 V=\mathbf1\oplus\mathrm{sgn}\oplus V,
                  \qquad\det V=\mathrm{sgn}.
\]
Thus the invariant dimension after twisting is one. The other
factor at \(s=1\) is a unit, giving a simple pole. An \(S_3\)
quotient acts transitively on three letters, and all its
index-three subgroups are conjugate. Conversely a connected
non-Galois cubic cover has precisely this monodromy. This
proves the asserted indexing.

\emph{From poles to discrete lines.}
The relative Weyl element \(w_0w_{0,M}\) reverses the central
exponent and fixes the derived coroot line. On the inducing
cuspidal datum the constant term is the flat section plus
its intertwining image. At a listed pole the latter has
nonzero residue and is the only surviving term. Its normalized
exponent is \(-s<0\). Nonassociate cuspidal constant terms
vanish by cuspidality of \(\pi\). Thus the square-integrability
criterion gives a nonzero residual vector. Conversely the
rank-one residue theorem and constant-term criterion
\cite[Chs.~II--V and Appendix~II]{MW} exclude a spherical
residue at a regular point. Exponent zero does not meet the
strict square-integrability inequality. Since the inducing
spherical space is a line and the pole is simple, the residue
depends only on the value of the section and gives one line
for these data.

\emph{Exhaustion at a Hecke character.}
Hyperspecial projection commutes with residues. The Hecke
eigencharacter of a residue is the specialization of that of
the inducing family, since on any finite jet the Hecke
operators have this specialization on the diagonal. For a
complex Satake point take the absolute values of its torus
characters and then the unique dominant representative.
Temperedness of the unitary general linear cusp gives the
positive part \(q_v^{s\gamma^\vee}\). The two dominant walls
are different rays, so this recovers \(\gamma\) and \(s\)
separately. After fixing this positive part the remaining
Weyl group is exactly that of the Levi. The two unitary
eigenvalues are therefore recovered with their scalar phase.
In passing from \(q_v^{-s}\) to the positive representative
one dualizes the unitary two-space, which is self-dual in all
three rows. Strong multiplicity one recovers the global datum.

To exclude a torus contribution use the seven-dimensional
representation, of weights \(0,\pm\alpha,\pm(\alpha+\beta)\)
and \(\pm(2\alpha+\beta)\). Its degree-one weights are
\(\alpha+\beta,2\alpha+\beta\) on the long ray and
\(\alpha,\alpha+\beta\) on the short ray. In either case
they give the standard Levi two-space. For toral data a single
Weyl element makes the real degree exponents dominant at all
places, since absolute values of unramified global characters
factor through degree. Dividing these two weights by \(q_v^s\)
would then give two global unitary characters with the local
polynomials of \(\rho\). They are finite on the degree-zero
class group, and evaluation at a positive-degree place shows
their degree phases are algebraic \(\ell\)-adic units. Class
field theory and Chebotarev would split \(\rho\), a contradiction.

Finally a cusp with the same positive part would have to be
one of the two cases of Theorem~\ref{thm:g2}. This excludes
\(s=1\) outright. At \(s=1/2\) the same Weyl stabilizer
calculation forces the same rank-two system, and the required
central zero is absent in both listed rows. Thus no cusp or
second residual copy contributes.
\end{proof}

\begin{corollary}[Two root families]\label{cor:g2disc}
Let \(\rho\) be irreducible, everywhere lisse of rank two
and determinant one. Put \(V_\theta=\Sym^3\rho\) and
\(V_{\theta'}=\rho\). The ordinary hyperspecial type of
either root specialization in Theorem~\ref{thm:g2} has
exactly one discrete line, with
\[
  (m_{\rm cusp},m_{\rm res})=
  \begin{cases}
     (1,0)& L(X,V_\gamma,1/2)=0,\\
     (0,1)& L(X,V_\gamma,1/2)\ne0.
  \end{cases}
\]
\end{corollary}

\begin{proof}
The positive part and the two degree-one weights used above
recover the root and \(\rho\) whether or not a pole occurs.
Thus Theorem~\ref{thm:g2} counts the entire ordinary cuspidal
space. The torus exclusion applies in both cases. The only
remaining contribution is the corresponding residue of
Theorem~\ref{thm:g2res}.
\end{proof}

\paragraph{The subregular enhancement.}
The third row of \eqref{eq:g2res} also gives an explicit
enhancement. Grade by \(2\theta^\vee\), of weighted diagram
\((0,2)\). Degree two is now the twisted cubic module.
A cubic \(e\) with three distinct factors has finite stabilizer
in the degree-zero Levi, so
\([-,e]:\frd_0\to\frd_2\) is an isomorphism between spaces
of dimension four. By the Killing pairing,
\([e,-]:\frd_{-2}\to\frd_0\) is an isomorphism as well.
Hence there is a unique \(f\) with \([e,f]=d(2\theta^\vee)(1)\).
These elements form an \(\mathfrak{sl}_2\)-triple, fixed by
the \(S_3\) stabilizer. Integration in characteristic zero
gives the commuting Arthur factor. The orbit is subregular:
the adjoint weights are even, so the kernel of raising has
dimension \(\dim\frd_0=4\), two more than the rank.
There is no degree-minus-one space. Thus the vanishing of the
cuspidal contribution also follows from the even grading,
whereas the Eisenstein calculation supplies its discrete line.

\begin{example}[Three discrete lines from one cubic cover]\label{ex:g2three}
Use the genus-one cubic cover of Example~\ref{ex:genusonecover}.
Write \(\tau_0\) for the trace-zero permutation system,
\(\iota(F)=i\), and \(\tau=\tau_0\otimes\iota\).
Before twisting, \(\tau_0\) gives the subregular residue at
\(s=1\). After twisting, the two roots give different answers.
Both \(\tau\) and its constant quadratic twist have zero
cohomology, while
\[
       \Sym^3\tau=\iota^{-1}\oplus\iota\oplus(\tau\otimes\iota^2).
\]
The curve \(X\) is isogenous to \(Y\) over \(\F_5\), so the
normalized Frobenius eigenvalues on its first cohomology are
\(i,-i\), once each. The two constant summands each give one
central zero. Consequently
\[
 \operatorname{ord}_{s=1/2}L(X,\Sym^3\tau,s)=2,
             \qquad L(X,\tau,s)=1.
\]
The long-root line is cuspidal and the short-root line residual.
All three ordinary characters are distinct by their positive
parts. The same three conclusions hold over every odd constant
extension: Frobenius still inverts the cubic deck group and
the normalized eigenvalues and twisting scalars are raised
to the same odd power.
\end{example}

\section{Residual supports and exceptional contact parabolics}\label{sec:supports}

\subsection{The root hyperplanes containing residual supports}
\label{sec:adjointsupport}

In higher rank a competing cuspidal datum may itself be
non-tempered. The positive Satake part then includes both
the real induction exponent and a contribution from the cusp.
The adjoint representation separates them under a fixed-space
hypothesis. We only use the forward Langlands parameter on a
split Levi.

Let \(G\) be split semisimple and let the prescribed ordinary
type be that of a semisimple arithmetic parameter
\[
  \sigma(\delta)=\rho(\delta)\lambda(q^{\deg\delta/2}),
  \qquad 0\ne\lambda\in X_*(D),\qquad
  \rho\text{ pure of weight zero in }L=Z_D(\lambda).
\]
Here \(X_*(D)\) denotes cocharacters, with conjugation understood.
Write \(\frd^\sigma\) for the invariant space of
\(\Ad\circ\sigma\). Use a complex realization of the
coefficient field as in Lemma~\ref{lem:weights}. Fix a
maximal torus of \(L\) and a positive definite Weyl-invariant
rational form on its real cocharacter space. For any Levi
\(M\) containing the torus put
\(\mathfrak a_M=X_*(Z(M)^\circ)\otimes_\Z\mathbf R\).
We take the sign of a real unramified exponent so its
Satake contribution is \(q_v^\nu\).

\begin{proposition}[Residual supports from the adjoint fixed space]
\label{prop:adjointsupport}
Assume
\begin{equation}\label{eq:minadj}
              \frd^\sigma=\Lie Z(L)^\circ .
\end{equation}
Every proper cuspidal support giving a spherical residue of
this ordinary type has, up to conjugacy, a dual Levi \(M\)
containing \(L\). The complete list of candidates is obtained
as follows.
\begin{enumerate}
\item In \(\mathfrak a_L\) intersect any collection of the
hyperplanes of nonzero restricted roots of \(D\), including
the empty collection. For a nonzero intersection take \(M\)
to be the centralizer of the corresponding subtorus.
\item Compute
\begin{equation}\label{eq:supportprojection}
       \nu_M=\operatorname{proj}_{\mathfrak a_M}(\lambda/2).
\end{equation}
Discard zero projections. At the remaining exponents test
the unitary cuspidal space on the inducing Levi with ordinary
classes in \(M\) represented by
\begin{equation}\label{eq:inducingclasses}
        \rho(F_v)^{\rm ss}\,q_v^{\,\lambda/2-\nu_M}.
\end{equation}
Here the unitary degree phase is absorbed in the cuspidal datum.
\end{enumerate}
For \(\dim\frd^\sigma=1\) condition \eqref{eq:minadj} holds
automatically. Then \(L\) is maximal, the sole candidate is
\(M=L\), and its prescribed classes are pure.
\end{proposition}

The criterion is intrinsic to the ordinary type. Indeed purity
excludes invariant vectors in nonzero grades, so
\eqref{eq:minadj} says exactly that
\((\Lie L_{\rm der})^\rho=0\). The proof below also transports
the fixed space to every matching label. The list specifies
which inducing spaces and exponents to examine. Nonzero
residues require a further pole calculation.

\begin{proof}
\emph{The parameter of a specialized induction.}
Write \(L'\subset D\) for a competing dual Levi. First twist
the unitary cuspidal datum so it is trivial on a central degree
lattice. This is possible because the split connected centre
of the inducing group maps isogenously to its abelianization.
On a basis of a central lattice the required unitary phases
can thus be solved for after taking roots. Apply the split
reductive parameter theorem of V.~Lafforgue
\cite[Theorems~0.1 and 11.11]{VL} with that lattice. Choose any
simultaneous summand with the given spherical character.
It supplies a continuous semisimple unramified parameter
\(\eta:\pi_1(X)\to L'\).

Restoring the twist and including the induction exponent
multiplies the local classes by \(z^{\deg v}\) for one
\(z\in Z(L')^\circ(\mathbf C)\). We justify regarding this
as an arithmetic twist. At one closed point \(v\), put the
semisimple part of \(\eta(F_v)\) into a maximal torus of
\(L'\), also maximal in \(D\). Every torus character on this
point is an \(\ell\)-adic unit by compactness, as is every
character on a torus representative of \(\sigma(F_v)^{\rm ss}\).
Indeed this follows first for the weights of a faithful
representation and then for their integral span. The two
specialized points agree up to the Weyl group of \(D\).
Taking character values in their ratio shows that
\(z^{\deg v}\), hence \(z\), has unit coordinates under the
coefficient identification. Its finitely many coordinates
belong to a finite coefficient extension. The powers of \(z\)
therefore extend continuously from \(\Z\) to
\(\widehat{\Z}\). Thus
\(\sigma'(\delta)=z^{\deg\delta}\eta(\delta)\) is an arithmetic
parameter with image in \(L'\). Its closure is reductive since
the joint closure in the product of the original monodromy
group with the central torus has unipotent radical projecting
trivially to both factors.

\emph{Transport of the grading.}
The two adjoint representations are semisimple. Equality of
the specialized Satake classes and Chebotarev give a linear
intertwiner
\[
              A:(\frd,\Ad\sigma)\ \isom\
                           (\frd,\Ad\sigma').
\]
Conjugate \(\sigma'\) and \(L'\) together in \(D\) to make
the semisimple parts at one Frobenius \(F_u\) equal. For each
integer \(j\), the \(\lambda\)-weight space \(\frd_j\) is
precisely the sum of the generalized eigenspaces of
\(\Ad\sigma(F_u)\) with absolute eigenvalue \(q_u^{j/2}\).
This uses purity of \(\rho\) and commutation with \(\lambda\).
The same sums for \(\Ad\sigma'(F_u)\) are the very same
subspaces, since only the semisimple part determines them.
Consequently \(A\) preserves every \(\frd_j\). As
\(\Ad\sigma\) preserves the grading, so does \(\Ad\sigma'\).
Thus \(\sigma'\) centralizes \(\lambda\): commutation in the
adjoint group lifts because a cocharacter commutator taking
values in the finite centre is constant. This step does not
require \(A\) to preserve Lie brackets.

The same grade comparison works at every other place, since
\(A\) intertwines the full actions on the graded spaces.
In particular \(\sigma'\) takes values in \(L\), and
\[
  \Lie Z(L)^\circ\subseteq\frd^{\sigma'},\qquad
  \dim\frd^{\sigma'}=\dim\frd^\sigma=\dim Z(L)^\circ .
\]
Thus equality holds in the inclusion. Since \(\sigma'\)
also takes values in \(L'\), its fixed space contains
\(\Lie Z(L')^\circ\). In characteristic zero inclusion of
the Lie algebras of these tori implies inclusion of the tori:
the intersection is smooth and has the full dimension of
the smaller torus. Taking centralizers now gives
\(L\subseteq L'\). Write \(M=L'\) in this position.

\emph{Projection of the exponent.}
At each place put the semisimple value of \(\sigma'\) in the
chosen torus by \(L\)-conjugation. On \(\frd_j\) every
eigenvalue has absolute value \(q_v^{j/2}\). In particular
the absolute value on every root \(\alpha\) is
\(q_v^{\langle\alpha,\lambda\rangle/2}\). The roots span the
rational character space since \(D\) is semisimple, so the
total absolute cocharacter is \(\lambda/2\). The Weyl element
matching it to the prescribed representative belongs to
\(W_L\), the stabilizer of \(\lambda\). Consequently the
specialized classes already agree in \(L\), hence in \(M\).

The unitary cusp before real induction has unitary central
character. Its absolute cocharacter therefore pairs trivially
with every character of \(M\), by Satake compatibility on
the split centre. Equivalently it lies in the span of the
\(M\)-coroots, precisely the orthogonal complement of
\(\mathfrak a_M\). The real twist lies in \(\mathfrak a_M\).
Projecting their sum gives \eqref{eq:supportprojection},
and removing this twist gives \eqref{eq:inducingclasses}.

\emph{Finiteness.}
The centre space of \(M\supseteq L\) is cut out inside
\(\mathfrak a_L\) by the roots of \(M\). Conversely, the
centralizer of a subtorus given by such an intersection has
as roots precisely the roots vanishing on that intersection.
Its connected centre recovers the intersection. The zero
space corresponds to \(D\) itself. A proper support with
\(\nu_M=0\) has only zero real cuspidal exponents under Weyl
translation, excluded by strict square integrability
\cite[Chs.~II--V]{MW}. Finally \(\lambda\ne0\) supplies a
central line in \(L\). If the fixed dimension is one this
is the full centre direction and the only nonzero intersection.
\end{proof}

\paragraph{A rank-two calculation.}
Take \(G=\mathrm{PGL}_3\), \(D=\SL_3\), \(\rho=1\) and
\(\lambda=(2,0,-2)\). The grading Levi is the diagonal torus
and \eqref{eq:minadj} holds. Besides the full Cartan plane,
the nonzero intersections are the three lines obtained by
equating two coordinates. In the order \(12,23,13\), the
projections of \((1,0,-1)\) are
\[
  (1/2,1/2,-1),\qquad (1,-1/2,-1/2),\qquad (0,0,0).
\]
The third is excluded by square integrability. Subtracting
either of the first two projections leaves exponents
\(1/2,-1/2\) on the paired coordinates. A unitary cuspidal
input on the corresponding \(\GL_2\) is tempered by
\cite{LL}, so neither space contributes. Only toral support
remains. In this example the trivial automorphic representation
indeed has the prescribed Satake classes and is square integrable.

The same fixed-space hypothesis has an operator consequence.
For any semisimple label with the same good classes, the
grading argument above identifies the Lie algebra of its
centralizer with \(\Lie Z(L)^\circ\) after conjugation.
Paper II \cite[Theorem~7.1 and Corollary~7.2]{ISGII} uses
this to prove reducedness of the excursion action over those classes
at arbitrary finite level. That conclusion concerns the cusp
space and uses no residual multiplicity computation.

\subsection{Contact parabolics through \texorpdfstring{\(E_8\)}{E8}}
\label{sec:contact}

Let \(D\) be simple and \(\theta\) its highest long root.
Assume \(L=Z_D(\theta^\vee)\) is a maximal Levi with
one-dimensional connected centre. Use the root homomorphism
\(\phi\) and the system \(\rho\) of
Corollary~\ref{cor:longroot}. Put
\[
 t=t_{\theta,\rho},\qquad
       b=L(X,V_{\rm H}\circ\rho,1/2),\qquad
       V_{\rm H}=\frd_{-1}.
\]
Thus \(t\) is the ordinary type of the diagonal specialization
\eqref{eq:arthur}. Write \(M\) for the inducing Levi on the
group side, with dual \(L\), and \(C_M(\rho)\) for its
hyperspecial cuspidal multiplicity space with the ordinary
\(L\)-classes of \(\rho\), including the central character.
Set \(d_M=\dim C_M(\rho)\). Under the geometric hypotheses
we compute this number in Corollary~\ref{cor:contactcount}.

\begin{theorem}[Contact residue]\label{thm:contact}
The spherical residual multiplicity at \(t\) is
\[
                       m_{\rm res}(t)=d_M\,\mathbf1_{b\ne0}.
\]
For \(b\ne0\) the residue at \(s=1/2\) in the
\(\theta^\vee\) direction identifies \(C_M(\rho)\) with the
entire residual space at \(t\), after fixing the section and
measure normalizations. Under Section~\ref{sec:inputs} for
\(G\), the ordinary cusp space is nonzero exactly for \(b=0\).
In that case every matching simultaneous label contributes
one line.
\end{theorem}

\begin{proof}
\emph{The fixed line.}
In the grading by \(\theta^\vee\), the degree-two line is
\(\frd_\theta\). Its \(L\)-character is nontrivial on the
connected centre. Its nonzero vector has stabilizer
\(Z_D(\phi)\) inside \(L\), since the opposite vector is
determined by the triple relations. Thus
\(\Lie Z_D(\phi)=\Lie L_{\rm der}\). The finite common
centralizer hypothesis gives
\((\Lie L_{\rm der})^\rho=0\). Purity excludes invariants
in nonzero degrees of the diagonal specialization. It follows
that \(\frd^\sigma=\Lie Z(L)^\circ\), of dimension one.
Proposition~\ref{prop:adjointsupport} exhausts all proper
cuspidal inducing supports, including any putative non-tempered
ones.

\emph{The map on copies.}
The root reflection \(s_\theta\) reverses the central line
and fixes the perpendicular roots. Its representative in
the dual root \(\SL_2\) commutes with \(\rho\). Hence the
reflected ordinary datum is the same up to the natural Weyl
identification. The degree-one and degree-minus-one systems
are identified by the root action, and the degree-two line
is trivial on \(\rho\). The spherical intertwining factor in
the normalization of \eqref{eq:g2long} is therefore
\[
      c(s)=\frac{L(X,V_{\rm H}\circ\rho,s)}
                   {L(X,V_{\rm H}\circ\rho,s+1)}
             \frac{\zeta_X(2s)}{\zeta_X(2s+1)}
\]
up to a common nonzero measure factor.

To track multiplicities, on each irreducible inducing
representation use the spherical section of value the chosen
spherical vector at the identity. In the convergence chamber
the intertwining integral takes translates of this vector
in the inducing representation followed by Weyl transport.
It commutes with each embedding of that representation into
the cuspidal functions, with the embedding transported by
the same Weyl element. The local spherical calculation on
the restricted tensor product is scalar, and depends only
on the prescribed local classes. Thus on the full spherical
multiplicity space the constant term is the identity section
plus \(c(s)\) times the reflected section with its invertible
Weyl transport. This identity continues meromorphically.

The denominators are units at \(1/2\), the first numerator is
regular by purity, and the zeta numerator has a simple pole.
If \(b=0\) the rank-one constant-term criterion excludes a
residue. Otherwise the constant term of the residue recovers
the transported input times a nonzero scalar, proving
injectivity on all copies. More explicitly, writing \(R\)
for the residue map, \(w_*\) for Weyl transport and \(a\)
for the nonzero scalar residue, we have
\[
  \operatorname{CT}^{\rm cusp}_{P,-1/2}\,R=a\,w_*,
  \qquad
  R^{-1}\big|_{\im R}
     =a^{-1}w_*^{-1}\operatorname{CT}^{\rm cusp}_{P,-1/2}.
\]
Here \(P\) is the inducing parabolic and the constant term is
projected to its normalized reflected exponent and cuspidal
datum. The only normalized exponent is
negative, so the image is square integrable. The simple pole
makes every spherical residue factor through evaluation of
the inducing section at the point. The cuspidal-support
decomposition \cite[Chs.~II--V]{MW} and the preceding
exhaustion now give surjectivity.

\emph{Cuspidal labels.}
By Theorem~\ref{thm:arthur}, a cusp at \(t\) has an enhancement.
The positive part fixes its cocharacter up to conjugacy.
After this conjugation its raising vector lies in the same
one-dimensional root space, and central scaling identifies
the two triples. Removing the positive part gives equality
of local classes in \(L\), hence the same \(L\)-function on
\(V_{\rm H}\). Corollary~\ref{cor:longroot} therefore gives
the same test on every matching label. For \(b=0\) the
prescribed label itself supplies a line.
\end{proof}

\begin{corollary}[The same labels on the two sides]\label{cor:contactcount}
Under Section~\ref{sec:inputs} for \(G\), let
\(\mathcal P_L\) be the set of \(L\)-conjugacy classes of
semisimple arithmetic systems with the ordinary \(L\)-classes
of \(\rho\). Then
\[
  1\le |\mathcal P_L|=d_M,\qquad
  (m_{\rm cusp}(t),m_{\rm res}(t))=
     |\mathcal P_L|\big(\mathbf1_{b=0},\mathbf1_{b\ne0}\big).
\]
In particular the total discrete multiplicity is obtained from
the pure Levi parameters even on the cuspidal side.
\end{corollary}

\begin{proof}
The four hypotheses pass to \(M\). For the form, the Lie
algebra of a Levi is the zero weight space for a defining
cocharacter and pairs perfectly with itself. Its Levis are
Levis of \(G\). A semisimple centralizer in \(M\) is the
centralizer of this cocharacter inside the corresponding
Levi centralizer in \(G\), hence a Levi in \(M\) by the root
description in a common torus. For the rational nilpotent
condition, start with a parabolic of \(G\) carrying the
nilpotent in its radical Lie algebra. In the projective variety of parabolics
of that type the condition that the radical Lie algebra
contain the given element is closed by the tautological
subbundle. The limit under the defining cocharacter exists
over the ground field, retains the condition and is fixed
by that cocharacter. The limit parabolic contains the torus
by self-normalization. Its intersection with \(M\) is a
parabolic of \(M\) with radical the intersection of radicals,
as seen in a common maximal torus. Chevalley restriction is
already part of the hypotheses.

Every \(\rho'\in\mathcal P_L\) is pure, and
\((\Lie L_{\rm der})^{\rho'}=0\) by equality of adjoint
characters and Chebotarev. The central character is fixed
by the given classes. Proposition~\ref{prop:centre} and
Corollary~\ref{cor:exclude} give one Levi line per label.
The ordinary count of Theorem~\ref{thm:ordinary} applies with
that specialization. In particular \(\rho\) itself contributes.

The character on the raising line is trivial on \(\rho'\),
since its Frobenius values are all one. Thus \(\rho'\)
centralizes the root triple. Multiplication by
\(\theta^\vee(q^{\deg/2})\) gives distinct simultaneous
\(D\)-labels: any conjugator must preserve the common
absolute grading, hence belongs to \(L\). Conversely the
grading argument in Theorem~\ref{thm:contact} recovers such
a label from every matching cusp. Each has the same boundary
test. This gives the first entry of the pair, and the second
is Theorem~\ref{thm:contact}.
\end{proof}

For the five exceptional diagrams in Section~\ref{sec:longroot}
the test systems have ranks \(4,14,20,32,56\), respectively.
The residual formula uses the ordinary multiplicity on the
Levi. No multiplicity-one assertion for the exceptional Levi
is needed. In type \(G_2\) the long-root row of
Theorem~\ref{thm:g2res} is recovered with \(d_M=1\) by the
rank-two correspondence. On the cuspidal side all the matching
labels satisfy the reducedness criterion of Paper II
\cite[Corollary~7.2]{ISGII}, even when the ordinary type
contains several global labels.

\section{Conditional comparison with the Arthur-graded trace}\label{sec:graded}

Taking the Hecke-finite part and taking an associated graded
space need not commute. We compute their difference at a
prescribed elliptic enhancement and realize it by a connecting
map at any one place.

\subsection{Comparison input}
This section assumes the announced Arthur-graded results of
Raskin \cite[Theorems E, F, G, J, Lemma K, Theorems L and M,
(4.6.1) and Corollary~3.3.3]{Raskin}, with their excursion
compatibility and the finite restriction of excursion algebras
in \cite[\S5.2.2]{Raskin}. Theorem~\ref{thm:reverse} does not
use this additional input. For the locally finite associated
graded formulation see also \cite[Conjecture~3.6.5 and
Remark~3.6.6]{GLR}.

Write \(\mathcal F_{\le e},\mathcal F_{<e}\subset\Hcal\)
for the terms attached to the closure and the boundary of the
nilpotent orbit of \(e\in\frd\). Use the intersection filtration
on \(C\). In Raskin's terminology the fake discrete series in
grade \(e\) is
\[
  \mathcal D_e^{\rm fake}=
       \big(\mathcal F_{\le e}/\mathcal F_{<e}\big)_{\rm Hf},
\]
where \({\rm Hf}\) means finite-dimensional orbit under the
spherical Hecke algebra. We compare this space to the image of
\[
 \gr_e C=(C\cap\mathcal F_{\le e})/(C\cap\mathcal F_{<e})
             \hookrightarrow\mathcal D_e^{\rm fake}.
\]
The arrow is injective by the definition of the filtration and
lands in the indicated subspace by finite dimensionality of \(C\).

Fix a pure elliptic enhancement \((\rho,\phi)\) of \(\sigma\)
and take its raising element \(e\). Set
\(H_e=Z_D(\phi(\SL_2))\). The announced formula identifies
\(\gr_e\Hcal\) with sections of the Clifford line
\(\mathcal L_e\) on the arithmetic stack of \(H_e\)-systems.
The primed component restriction is vacuous here by
\cite[Theorem~1.4]{Full}. The excursion algebra acts by the
diagonal specialization \eqref{eq:arthur}. The line has trivial
automorphism character in the unramified setting by
\cite[Lemma K and Acknowledgments]{Raskin} and the product
formula used in Theorem~\ref{thm:central}.

\begin{lemma}[Isolated enhanced point]\label{lem:fake}
The generalized simultaneous \(\sigma\)-part of the fake discrete
series is a single eigenline \(F_\sigma\) in grade \(e\).
\end{lemma}

\begin{proof}
The Lie algebra of \(Z_{H_e}(\rho)\) is zero by ellipticity.
On the geometric invariants of \(\Lie H_e\) for the adjoint
\(\rho\)-system, Frobenius acts semisimply through the
diagonalizable quotient of the arithmetic closure by the
geometric closure. Hence both invariants and coinvariants
of \(F-1\) there vanish. In geometric cohomological degrees
one and two the weights are one and two, so \(F-1\) is
invertible, even with Jordan blocks. The arithmetic tangent
\[
 \operatorname{fib}\big(F-1:\RH(X_{\overline{\F}_q},
      \operatorname{Ad}_{H_e}\rho)\longrightarrow
      \RH(X_{\overline{\F}_q},\operatorname{Ad}_{H_e}\rho)\big)[1]
\]
vanishes. Thus the slice at this closed orbit has trivial
formal deformation space, by square-zero lifting. Its stabilizer
is finite. The invariant completion argument of
\eqref{eq:invcomp} gives completed local ring \(k\) on the
arithmetic quotient. Faithful flatness gives local ring \(k\)
already before completion. On the finite-type quotient of the
framed component this closed point is therefore also open:
a finite generating list for its maximal ideal vanishes on a
neighbourhood after localization. Its idempotent cuts out a
line of sections by Theorem M. The line has the prescribed
excursion character and is Hecke-finite.

We detail the upper bound because uniqueness of an enhancement
by itself does not bound the number of copies. On the relevant
components the announced Theorems L and M give a reduced ring
of enhanced functions and a projective module of rank one
on the positive locus. The enhanced span of a finite-dimensional
generalized excursion block is finite dimensional by the finite
restriction in \cite[\S5.2.2]{Raskin}. In a projective module
over a reduced affine ring such a finite span is supported on
isolated reduced points. Indeed embed the projective module as
a summand of a free one. Each coordinate of a vector killed by
a power of a maximal ideal vanishes away from the point. If
nonzero it is nonzero at that point by reducedness, making the
point open, and its maximal ideal kills the coordinate itself.
This argument applies componentwise, and the rank-one condition
bounds the contribution of each point by one.

Every such point is elliptic. Otherwise a nontrivial torus in
the enhanced stabilizer would vary its matching by a cocharacter,
contradicting isolation as in \cite[\S5.2.2]{Raskin}.
For example, the characteristic polynomial in a faithful
representation varies on a degree-one lift since its eigenvalues
are multiplied by the cocharacter weights. The resulting
enhancement is pure by the finite-centre argument of
Theorem~\ref{thm:arthur}. Uniqueness there fixes the grade and
the point: after fixing \(\phi\), conjugacies between enhanced
pairs belong to \(H_e\). This exhausts the generalized block.
\end{proof}

\subsection{Connecting map at a single place}

\begin{theorem}[Cuspidal image and obstruction]\label{thm:graded}
Under the comparison input above, for any closed point \(u\)
let \(T=H_u\) be the extremal operator of
Proposition~\ref{prop:extreme} and let \(\lambda=h_u(\sigma)\).
There is an exact sequence at the first two nonzero terms
\begin{equation}\label{eq:connecting}
 0\longrightarrow \gr_e C_\sigma
    \longrightarrow F_\sigma
    \xrightarrow{\ \partial_{u,\sigma}\ }
       \mathcal F_{<e}/(T-\lambda)\mathcal F_{<e}.
\end{equation}
For a lift \(v\in\mathcal F_{\le e}\) of \(\bar v\in F_\sigma\)
the last map is \(\bar v\mapsto[(T-\lambda)v]\). In particular,
\[
 \begin{split}
 \rk(\gr_e C_\sigma\longrightarrow F_\sigma)
      &=\prod_{D_0}\mathbf1_{L(X,K_{D_0},1/2)=0},\\
 \rk\partial_{u,\sigma}
      &=1-\prod_{D_0}\mathbf1_{L(X,K_{D_0},1/2)=0}.
 \end{split}
\]
If one boundary value is nonzero, every lift of a nonzero
graded vector generates a free \(k[T]\)-module of rank one
at every such place.
\end{theorem}

\begin{proof}
Apply the two-term complex \([T-\lambda]\) to the short exact
filtration sequence. Its connecting homomorphism is the displayed
map, independent of the lift since changing it adds an element
of \((T-\lambda)\mathcal F_{<e}\). The class vanishes exactly
when the graded vector has a lift killed by \(T-\lambda\).
Every such lift is cuspidal by Proposition~\ref{prop:extreme}.
It may have several simultaneous components. The finite cusp
space has scalar excursion blocks, so a polynomial in excursions
projects onto the prescribed character and preserves the
filtration. Applying it to the lift leaves the graded vector
unchanged. Conversely every element in the source is represented
by a cusp of the indicated character and hence has zero
obstruction. This proves exactness.

By the grade compatibility in
\cite[Corollary~3.3.3]{Raskin}, a nonzero \(C_\sigma\) contributes
in grade \(e\). Theorem~\ref{thm:reverse} and
Lemma~\ref{lem:fake} now give the two ranks. If a lift were
annihilated by any nonzero polynomial in \(T\), its class in
\(\Hcal/C\) would vanish by Proposition~\ref{prop:extreme}.
On the finite cusp space \(T\) is semisimple, so projection
to its \(\lambda\)-eigenspace would give an eigenlift, a
contradiction. This proves the freeness assertion.
\end{proof}

This also computes the defect simultaneously for all the missing
labels in any fixed grade with the same \(T\)-eigenvalue.
Indeed on their direct sum a relation between the obstruction
classes gives an eigenlift of the corresponding linear combination.
Projecting on the cusp space to each simultaneous character
separately forces every coefficient to vanish. Thus those classes
are independent even when the ordinary eigenvalue does not
distinguish the labels.

For the genus-\(19\) example of Section~\ref{sec:nonab}, the
strings of lengths \(1,2,3,4\) give one graded line filled by
the cusp on split \(\mathrm{SO}_{15}\). Deleting length one
gives one graded line on split \(\mathrm{SO}_{13}\), with
one-dimensional cokernel and a nonzero obstruction at every
place. The comparison uses no identification of these graded
lines with residual \(L^2\)-representations. Such an identification
in general is a separate issue \cite[Conjecture~3.4.1]{Raskin}.

\contentsgroup{Covers and constant fields}

\section{Occurrence over constant fields and Galois covers}\label{sec:tower}

Three questions about restriction have different starting hypotheses.
Throughout, \(m_n\) counts the simultaneous cuspidal block.
We specify separately when a statement counts residues as well.
\[
\begin{array}{lll}
 \text{Starting datum}&\text{Question}&\text{Test}\\ \hline
 \sigma\text{ arbitrary}&\text{which degrees occur?}&
   \text{three spectra (Theorem~\ref{thm:tower})}\\
 \text{elliptic enhancement}&\text{which tests change?}&
   \text{old divisors (Theorem~\ref{thm:fixedboundary})}\\
 m_1=1&\text{when is the cusp lost?}&
   \text{Weyl action (Theorem~\ref{thm:weylperiods})}
\end{array}
\]
For a cusp already present, the old central zeros persist.
This reduces survival to ellipticity. Section~\ref{sec:classification}
classifies the resulting patterns. If a base enhancement exists but the label is absent,
new zeros can appear. Without a base enhancement even the
raising space can first acquire the required dimension upstairs
(Corollary~\ref{cor:window}).

Fix the original parameter and put \(X_n=X\otimes_{\F_q}\F_{q^n}\).
Write \(\sigma_n\) for restriction to the subgroup \(\Pi_n\)
of degrees divisible by \(n\), and \(m_n\) for its simultaneous
spherical cuspidal multiplicity on \(X_n\). We use the compatible
square roots \((q^{1/2})^n\). The geometric curve and the geometric
coefficient system are fixed throughout.

\subsection{Three spectra}
Choose a degree-one lift \(F\) of geometric Frobenius, set
\(a=\sigma(F)\), and let \(H\) be the full geometric centralizer in \(D\)
with Lie algebra
\(\frh\). Keep \(H\) inside \(D\) for the calculation on
endomorphisms, and divide its arithmetic fixed subgroup by
\(Z(D)^\circ\) for the relative centralizer. Choose any faithful representation
\(D\hookrightarrow\GL(V)\). Let \(F_1\) be the original
cohomological Frobenius on \(H^1(X_{\overline{\F}_q},\Ad\sigma)\).
Define \(N_\sigma\) as the least common multiple of the orders
of all root-of-unity eigenvalues of the following three operators:
\begin{equation}\label{eq:towerspec}
     \Ad(a)|_{\End V},\qquad
     q^{-1}\Ad(a)|_{\frh},\qquad F_1 .
\end{equation}
Use one for the empty least common multiple. The first operator
acts by conjugation. Keeping the ambient endomorphisms detects
the components of centralizers as well as their Lie algebras.

\begin{theorem}[Constant-field tower]\label{thm:tower}
For every \(n\ge1\),
\[
             \boxed{\quad m_n=m_{\gcd(n,N_\sigma)} .\quad}
\]
The two degrees give the same polynomial realization
\eqref{eq:detline} inside the same covariant tensors whenever
the dimension test holds. The natural density of occurring
degrees is
\[
           \frac1{N_\sigma}
           \sum_{\substack{b\mid N_\sigma\\m_b=1}}
                       \varphi(N_\sigma/b).
\]
If \(n\mid m\) and \((Z_n,E_n)=(Z_m,E_m)\) as subobjects,
then \(m_n=1\) implies \(m_m=1\).
\end{theorem}

\begin{proof}
With a common choice of Tate value line, the three objects are
\[
 \begin{aligned}
 Z_n&=(H\cap Z_D(a^n))/Z(D)^\circ,\\
 E_n&=\ker\big((q^{-1}\Ad(a))^n-1\mid\frh\big),\\
 U_n&=\ker(F_1^n-1).
 \end{aligned}
\]
The first follows from the degree exact sequence, the second
from \eqref{eq:opposite}. For the first intersect \(H\) in
\(\End V\) with the fixed space of the first operator in
\eqref{eq:towerspec} raised to the \(n\)-th power.

For any matrix \(B\) in characteristic zero the kernel of \(B^n-1\)
is the direct sum of the ordinary eigenspaces for eigenvalues of
order dividing \(n\). Indeed \(T^n-1\) has simple roots, so on
the corresponding primary space it is \(B-\lambda\) times an
invertible operator. Thus all three subobjects, with their actions,
are unchanged on replacing \(n\) by \(\gcd(n,N_\sigma)\).
The orbit map \(L_e\) is the same. Apply Theorem~\ref{thm:det},
including its zero case. This identifies the polynomial spaces.
The excursions at each level have the scalar values of the
respective restricted parameter. Counting residues with a given
greatest common divisor gives the density.

For persistence, restrict the enhancement at degree \(n\) to
degree \(m\). Its common centralizer remains the same finite
stabilizer \(Z_{e_*}\), since \(Z\) and \(E\) agree. The boundary
divisors are unchanged, and their raising kernels restrict as
Weil systems. On each kernel's first cohomology the new normalized
Frobenius is the \((m/n)\)-th power of the old one. A fixed
vector persists, giving all the boundary zeros of
Theorem~\ref{thm:central}.

These zeros suffice, since all the systems remain unramified
on the full projective curve.
\end{proof}

The modulus in \eqref{eq:towerspec} need not be minimal. The
persistence assertion allows \(U_n\) to grow. Loss of a line
requires a change of the centralizer or the resonance space.

\subsection{Restriction and boundary divisors}\label{sec:restriction}

Passing to a cover can enlarge the raising space. We first
explain why one can still test every new boundary divisor on
the old space, even when several divisors have the same
intersection with it.

\begin{lemma}[Restriction of relative invariants]\label{lem:fixedorbit}
Let a connected reductive group \(A\) act linearly on \(V\)
with a dense orbit through \(v\). Let a finite group \(\Gamma\)
act compatibly on \(A,V\), fixing \(v\). Let \(P\) be a rational
relative invariant, regular and nonzero on the orbit, with
\(P(ax)=\chi(a)P(x)\) for a \(\Gamma\)-invariant character
\(\chi\) of \(A\). If its restriction to \(V^\Gamma\) extends
to a polynomial there, then \(P\) is a polynomial on \(V\).
\end{lemma}

\begin{proof}
Put \(A_0=(A^\Gamma)^\circ\). In the representation
\(V\oplus k_{\chi^{-1}}\) consider \(w=(v,1)\). On its fixed
subspace the polynomial \(P(x)t\), using the given extension,
is \(A_0\)-invariant, vanishes at zero and is nonzero at \(w\).
Indeed the transformation law holds on the dense open
intersection of \(V^\Gamma\) with the orbit. Thus \(A_0\)
cannot drive \(w\) to zero.

Suppose \(w\) were unstable for \(A\). Choose an invariant
norm on cocharacters also preserved by \(\Gamma\), by summing
the translates of a Weyl-invariant rational quadratic form.
Kempf's theorem \cite[Theorem~6]{Kempf} gives a canonical
parabolic and a single orbit of primitive optimal cocharacters
under it. This orbit is a torsor under its unipotent radical:
the centralizer of any such cocharacter is a Levi complement.
The torsor is \(\Gamma\)-stable and has a fixed point.
Indeed the first cohomology of a finite group acting on a
unipotent group in characteristic zero is trivial, by successively
averaging on the vector quotients of its lower central series.
The fixed cocharacter takes values in \(A_0\), a contradiction.

Consequently an \(A\)-invariant polynomial vanishing at zero
is nonzero at \(w\), by separation of the orbit closure from
zero. Take a term \(Q(x)t^m\) nonzero there. The term of degree
zero in \(t\) vanishes identically since \(k[V]^A=k\). Thus
\(m>0\), and \(Q\) has character \(\chi^m\). On the dense orbit
it is a nonzero constant times \(P^m\). Integral closedness of
\(k[V]\) proves the claim.
\end{proof}

Let \(f:Y\to X\) be a connected finite \'etale Galois cover,
allowing an extension of constants. View \(Y\) over its full
constant field \(\F_{q^n}\) and use the square root
\((q^{1/2})^n\). Fix a pure elliptic enhancement
\((\rho,\phi)\) on \(X\). Write \(m_Y\) for the multiplicity
of the restricted simultaneous parameter. A subscript \(Y\)
on a group or space indicates the calculation after restriction.

\begin{theorem}[Boundary tests on a Galois cover]\label{thm:fixedboundary}
In every dual type one has
\[
 m_Y=\mathbf1_{\text{restricted enhancement elliptic}}\,
           \prod_{D_0}\mathbf1_{L(Y,f^*K_{D_0},1/2)=0},
\]
where the product uses only the boundary divisors on \(X\).
In particular, if \(m_1=1\), then \(m_Y=1\) if and only if
the restricted enhancement is elliptic.
\end{theorem}

\begin{proof}
The diagonal grading is unchanged. With
\(\mathfrak k_Y=\Lie Z_D(\rho|_{\Pi_Y})\), purity identifies
\(\frz_Y,E_Y\) with its weight-zero and weight-two spaces.
Raising maps the former onto the latter with kernel the
trivial strings. Thus \(d_Y-s_Y\) is the dimension of the
common Lie centralizer. If ellipticity fails, no other
enhancement can supply a cusp by Theorem~\ref{thm:arthur}.
For a reductive group take the common Lie centralizer modulo
\(\Lie T_c\) and use the central character furnished by the
restricted parameter.

Assume ellipticity. The group \(\Gamma=\Pi/\Pi_Y\) acts on
\(A=Z_Y^\circ\) and \(V=E_Y\) through conjugation by \(\rho\).
Indeed \(A\) centralizes both the restricted pure system and
the grading, and \(V=(\frd_2)^{\rho|_{\Pi_Y}}\). Its fixed
space is \(E\), and the connected fixed group is \(Z^\circ\),
as is seen on Lie algebras. The raising element \(e_*\) is
fixed and belongs to both open orbits.

The intersection of the upstairs open orbit with \(E\)
is exactly the downstairs open orbit. One inclusion follows
by translating \(e_*\) by \(Z^\circ\). For the other, an
upstairs open point has zero Lie stabilizer, hence so does
the same point downstairs. In particular \(J_Y|_E\) is
nonzero with zero set precisely \(J=0\).

For a generic point \(e_0\) of an old divisor the fixed-space
calculation of Theorem~\ref{thm:central} gives
\[
  \Delta_Y(e_0)=0
       \quad\Longleftrightarrow\quad L(Y,f^*K_{D_0},1/2)=0 .
\]
This calculation uses the raising map at any point, without
a codimension condition upstairs. Consequently the tests in
the product are necessary.

Conversely, if they hold, \(\Delta_Y|_E\) vanishes on the
zero set of \(J_Y|_E\). For some integer \(a\ge1\),
\[
                P=\Delta_Y^a/J_Y
\]
therefore restricts to a polynomial on \(E\). Its character
under \(A\) is \(\Gamma\)-invariant. For \(J_Y\) this follows
from equivariance of the infinitesimal action. For \(\Delta_Y\)
the pointwise character is \((\det U_Y^\vee)^2\).
Compute \(U_Y\) instead on the full base change
\(Y\times_{\F_q}\overline{\F}_q\), taking \(F\)-fixed
vectors in the direct sum over its \(n\) components.
Projection to one component identifies these with the
\(F^n\)-fixed vectors there. On that component \(A\) acts
on the restricted adjoint coefficients. Transport this action
to the other components by \(F\), which is consistent since
the action commutes with the matching for \(F^n\). Deck
transformations commute with \(F\) and transport this action
by conjugation by the original parameter, as one sees on a
lift of the base point. On \(A\) this is conjugation by
\(\rho\), since the grading centralizes \(A\). Thus the action
on \(U_Y\) is isomorphic to each conjugate action.

Lemma~\ref{lem:fixedorbit} now gives \(J_Y\mid\Delta_Y^a\)
on \(E_Y\). Since \(J_Y\) is reduced, every upstairs boundary
divisor passes its test. This proves sufficiency. Finally,
pullback of a normalized fixed class from \(X\) to a geometric
component of \(Y\) is injective by trace, and the matching
there is the \(n\)-th power of the original one. Thus all
old zeros persist if the original label occurs.
\end{proof}

\subsection{Weyl primes and all extension degrees}

\begin{theorem}[Ellipticity periods]\label{thm:weylperiods}
Let \((\rho,\phi)\) be a pure elliptic enhancement at the base.
Form the connected geometric common centralizer
\[
        S=Z_D(\rho(\Pi_{\geom}),\phi)^\circ
\]
modulo the connected centre of \(D\) in the reductive case.
It is a torus. Conjugation by \(\rho(F)\) acts on it by
\(w\) of order dividing \(|W_D|\). Let \(\mathcal E\) be
the set of orders of eigenvalues on \(\Lie S\). For each
base boundary divisor let \(\mathcal R_{D_0}\) be the orders
of the root-of-unity eigenvalues of normalized Frobenius on
\(H^1(X_{\overline{\F}_q},K_{D_0})\). Then
\[
 m_n=
 \mathbf1_{\text{no member of }\mathcal E\text{ divides }n}
 \prod_{D_0}
 \mathbf1_{\text{some member of }\mathcal R_{D_0}\text{ divides }n}.
\]
In particular, for \(m_1=1\) the product is always one,
\(m_n=m_{\gcd(n,\operatorname{ord}w)}\), and the density is
\[
    \sum_{I\subseteq\mathcal E}
        \frac{(-1)^{|I|}}{\operatorname{lcm}(I)}
    \ \ge\ \prod_{p\mid |W_D|}(1-1/p),
       \qquad \operatorname{lcm}(\varnothing)=1.
\]
At any occurring degree \(b\), every relative extension of
degree prime to \(|W_D|\) preserves occurrence.
\end{theorem}

\begin{proof}
The connected centralizer is reductive. The matching acts
semisimply on its Lie algebra through the diagonalizable
quotient of arithmetic by geometric monodromy as in
Section~\ref{sec:germ}. Its fixed Lie algebra is zero by
ellipticity. A nontrivial semisimple derived group would have
a stable Borel and maximal torus by \cite[Theorem~7.5]{Steinberg}.
The sum of simple coroots in any orbit would give a nonzero
fixed vector. Hence \(S\) is a torus.

For a torus in \(D\), its normalizer acts through a subquotient
of \(W_D\). Extend it to a maximal torus, and conjugate the
translate of that maximal torus back inside the connected
centralizer of the smaller torus. This changes no action on
the smaller one. The order bound passes to the quotient by
the connected centre. At degree \(n\) the common Lie centralizer
is \((\Lie S)^{w^n}\). Thus every member of \(\mathcal E\)
exceeds one and divides the Weyl order. Theorem~\ref{thm:fixedboundary}
and the ordinary eigenspace calculation in
Theorem~\ref{thm:tower} give the displayed test. Inclusion and
exclusion give the density, since all degrees prime to the
Weyl order survive. Apply the result over the degree-\(b\)
field for the last assertion.
\end{proof}

For the two non-tempered \(G_2\) families the complementary
group is \(\SL_2\). Thus \(S\) has rank at most one, and in
positive rank \(w\) acts by inversion. An initially occurring
root label survives either in every degree or precisely in
the odd degrees.

\begin{corollary}[All loss periods for split \(G_2\)]\label{cor:g2periods}
In characteristic greater than three every initially occurring
label for split \(G_2\) either persists forever or has
\[
           m_n=\mathbf1_{a\nmid n},\qquad a\in\{2,3,6\}.
\]
All three finite thresholds occur for tempered labels on
genus-one curves. In particular a cusp can survive every
prime-power extension and disappear in degree six.
\end{corollary}

\begin{proof}
The torus \(S\) of Theorem~\ref{thm:weylperiods} has rank
at most two. In rank one the action is inversion. In rank
two this is a maximal torus and the acting Weyl element
has no fixed vector. In the dihedral Weyl group it must
therefore be a nonidentity rotation. Both eigenvalues have
the same order, equal to two, three or six.

For the order-six case take the elliptic curve
\(B:y^2=x^3+1\) over \(\F_5\). Its arithmetic Frobenius
polynomial \(T^2+5\) has roots \(3,4\) modulo seven.
Quotient by the order-seven eigensubgroup for \(3\).
On the resulting curve the geometric group has quotient
\(C_7\) on which geometric Frobenius acts by \(3^{-1}\).
The rational origin splits the degree sequence.

In the notation of Theorem~\ref{thm:g2} choose \(t\) in
the dual torus with
\((\alpha(t),\beta(t))=(\zeta_7,\zeta_7^3)\).
The six positive roots give exponents \(1,3,4,5,6,2\)
modulo seven. Hence the connected centralizer is the
maximal torus. The rotation \(w=s_\alpha s_\beta\)
sends \(t\) to \(t^3\): on the simple-root basis the
columns of \(w\) are \((2,1)^t,(-3,-1)^t\), and evaluation
uses \(w^{-1}\). Any normalizer lift \(s\) satisfies
\(s^6=1\), since \(s^6\) belongs to the fixed torus and
\(\det(1-w)=1\). Send the geometric generator to \(t\)
and geometric Frobenius to \(s^{-1}\). The parameter has
finite image, and its centralizer Lie algebra at degree
\(n\) is the fixed space of \(w^n\) on the Cartan.
Thus Corollary~\ref{cor:exclude} gives multiplicity one
exactly when \(6\nmid n\).

For the eigenvalue \(4=3^4\bmod7\) take the other quotient
and send geometric Frobenius to \(s^{-4}\), giving threshold
three. For threshold two take an elliptic curve over a finite
extension of \(\F_5\) with rational two-torsion. Identify
the geometric quotient from multiplication by two with the
full two-torsion of the dual torus and send Frobenius to
\(s^3\). Inversion fixes this subgroup. No root is divisible
by two in the root lattice, so its connected centralizer is
again the torus. This gives exactly the odd degrees.
\end{proof}

\begin{theorem}[Sharp density in projective type A]\label{thm:typedensity}
For split \(\SL_m\), \(m\ge2\), an occurring label has
\[
   m_n=\mathbf1_{\gcd(n,b)=1}\quad\text{for some }b\mid m .
\]
The minimum density over curves and fields satisfying
Section~\ref{sec:inputs} is \(\varphi(m)/m\). It is attained
in genus one. Thus there is no positive lower bound uniform
even over split simple groups.
\end{theorem}

\begin{proof}
By Corollary~\ref{cor:projective} the Arthur factor is
trivial. Take the inverse image of the geometric monodromy
closure in \(\GL_m\) and decompose its standard representation
into isotypic summands. A lift of Frobenius permutes them.
The whole action is irreducible: the algebraic inverse image
of the arithmetic closure is reductive, and a proper invariant
summand would give a projective centralizing torus. Thus the
summands form one cycle, of length \(b\mid m\). On one
summand the \(b\)-th power of the lift is an intertwiner
on the simple factor times a matrix on its multiplicity
space. An eigenline of the latter and its translates force
multiplicity one by irreducibility. This argument uses
matrix lifts of elements only.

At degree \(n\) the permutation has \(\gcd(n,b)\) cycles.
The geometric fixed Lie algebra in \(\mathfrak{pgl}_m\)
is the space of block scalars modulo scalars, by Schur's
lemma applied to traceless representatives. Its fixed
dimension after the permutation is \(\gcd(n,b)-1\).
This proves the formula. Its density is
\(\varphi(b)/b\ge\varphi(m)/m\).

For equality choose a prime \(p>m+3\) congruent to
\(-1\bmod3\). Over \(\F_p\) the elliptic curve
\(B:y^2=x^3+1\) has \(p+1\) points since cubing is
bijective. Its arithmetic Frobenius over \(\F_{p^2}\)
is multiplication by \(-p\), by the Frobenius polynomial.
Set \(M=|(-p)^m-1|\). The order of \(-p\) modulo \(M\)
is exactly \(m\), by comparison of absolute values for
smaller positive powers. Quotient \(B\) by a cyclic subgroup
of order \(M\), stable under this scalar Frobenius. The
geometric deck group has a faithful character with a
Frobenius orbit of length \(m\). On the sum of those character
lines let a Frobenius lift act by cyclic permutation, using
the rational origin and the geometric Frobenius convention.
This gives a finite arithmetic representation with irreducible
full action. Its projectivization has \(b=m\) and finite
centralizer, hence occurs by Corollary~\ref{cor:exclude}.
The group hypotheses hold as in Corollary~\ref{cor:genusone}.
Taking \(m\) to be the product of the first several primes
and using divergence of the reciprocal prime sum finishes
the proof.
\end{proof}

\section{Persistence on finite covers}\label{sec:covers}
The odd-degree argument for classical groups uses cyclic
restriction. It gives the first step for the Galois result.
For a general finite separable cover the constituents need
not form a single orbit. We replace transitivity by a bound
for each constituent in Lemma~\ref{lem:eachquotient}.

\subsection{Odd-degree persistence for classical groups}

For a symplectic or special orthogonal dual group the unchanged
centralizer hypothesis in Theorem~\ref{thm:tower} can be dropped
at every odd relative degree. The centralizer itself can change.

\begin{theorem}[Odd extensions]\label{thm:odd}
Suppose \(D\) is symplectic or special orthogonal and \(\sigma\)
has a pure elliptic enhancement. For odd \(n\) its restriction is
again elliptic as an enhancement. Apply Theorem~\ref{thm:strings}
to the original string list, replacing
\(t_{ip}\) by
\[
 t_{ip}(n)=\dim\ker(A_{ip}^{\,n}-1),\qquad
 A_{ip}=q^{-1/2}F\mid H^1(X_{\overline{\F}_q},R_i\otimes T_p).
\]
This gives \(m_n\). In particular
if \(m_b=1\) and \(n/b\) is an odd positive integer, then \(m_n=1\).
\end{theorem}

\begin{proof}
A simple Weil factor restricts to a multiplicity-free orbit of
simples under the cyclic quotient \(\Pi/\Pi_n\). Indeed the
restricted closure has finite index in the reductive closure,
so restriction is semisimple. The isotypic components form a
single orbit by simplicity. In the stabilizer of one component,
choose an intertwiner on the simple factor for a lift of a
generator of the cyclic stabilizer quotient. The remaining
action of the lift is a single invertible matrix on the
multiplicity space. An eigenline gives a submodule for that
stabilizer. Taking all translates and using simplicity shows
that the multiplicity space is a line.

The orbit has odd size. Duality on the constituents of a
self-dual system is an involution commuting with a transitive
odd cycle, hence fixes every constituent. Each inherits the
original form type. Distinct self-dual systems cannot share
a constituent on restriction. Otherwise the cyclic quotient
acts on their nonzero intertwining space, and an eigenline
identifies the systems up to a character \(\omega\) of this
quotient. Self-duality makes \(\omega^2\) a self-twist. Its
powers include \(\omega\), contradicting distinctness.
Consequently the refined strings remain distinct with their
prescribed types, which proves ellipticity.

For each pair \(i,p\), \(t_{ip}(n)\) is the sum of the fixed
dimensions for the refined pairs. The dimensions are constant
under simultaneous permutation by the original Frobenius,
which commutes with \(A_{ip}^{\,n}\). If the sum is positive,
transitivity on either factor gives every constituent a partner
on the other side. Thus the positive tests are exactly the tests
on the original list with the displayed integers.

Each refined opposite-type tensor is symplectic and lisse on
the projective curve, so its root number is one by the proof of
Theorem~\ref{thm:central}.
Every old fixed vector persists, so a positive test stays
positive. Applying the same argument over the degree-\(b\)
field gives the last assertion.
\end{proof}

\subsection{Coprime-degree Galois covers}

\begin{theorem}[Galois covers of coprime degree]\label{thm:etale}
Every occurring label persists on every connected finite
\'etale Galois cover of degree prime to \(|W_D|\).
For symplectic and special orthogonal dual groups odd degree
suffices.
\end{theorem}

\begin{proof}
For a torus the relative groups are trivial. Otherwise the
Weyl order is even. By the odd order theorem \cite{FT} the
Galois group in either assertion is solvable. A composition
series reduces the assertion to cyclic covers of prime degree,
allowing intermediate changes of the constant field.

Let \(B\) be the connected common centralizer of the restricted
pure system and the triple, modulo the connected centre.
The generator acts by a finite-order automorphism of \(B\),
and its fixed Lie algebra is zero by the original ellipticity.
The stable Borel argument of Theorem~\ref{thm:weylperiods}
makes \(B\) a torus. Before quotienting, its connected
preimage is also a torus, normalized by a pure value lifting
the generator. The action on \(B\) thus has order dividing
both \(|W_D|\) and the cover degree. In the coprime case this
forces \(B=1\). Apply Theorem~\ref{thm:fixedboundary}.

For either classical family the cyclic restriction argument
in Theorem~\ref{thm:odd} uses only normality, cyclicity and
oddness to preserve ellipticity of the string list. Thus
Theorem~\ref{thm:fixedboundary} applies at each step of any
odd-degree Galois tower.
\end{proof}

\subsection{Finite separable covers}\label{sec:sepcovers}

Let \(f:Y\to X\) be finite separable with \(Y\) smooth,
projective and connected. Write \(\F_{q^b}\) for its full
constant field and use the square root \((q^{1/2})^b\).
For a curve \(Z'\) over its full field \(\F_{q_{Z'}}\) put
\[
 t_{Z'}(M)=\dim H^1(Z'_{\overline{\F}_{q_{Z'}}},M)^{
                                  q_{Z'}^{-1/2}F_{Z'}=1}.
\]
Ramification of the map is allowed. All coefficient systems
on the curves are lisse.

\begin{lemma}[A bound for each constituent]\label{lem:eachquotient}
Let \(A,B\) be irreducible pure weight-zero systems on \(X\).
Let \(S\) occur with multiplicity \(a_S\) in \(f^*A\) and
write \(f^*B=\bigoplus_U U^{\oplus b_U}\) in simple systems.
Then
\begin{equation}\label{eq:constituentbound}
         a_S\,t_X(A\otimes B)\ \le\
                   \sum_U b_U\,t_Y(S\otimes U).
\end{equation}
\end{lemma}

\begin{proof}
Delete the branch values and their inverse images. On the
remaining curves restriction is along a finite-index subgroup
of the fundamental group. A simple system stays simple upon
deleting finitely many points by surjectivity on fundamental
groups. Restriction to a finite-index normal subgroup is
semisimple: the translates of a simple submodule span the
original simple module. Passing to the normal core and
averaging a projection over the finite quotient proves
semisimplicity for arbitrary finite-index restriction.
The induced representation of \(S\) is likewise semisimple,
since on the core it is a direct sum of conjugates of
semisimple restrictions.

By adjunction
\(\Hom(A,f_*S)=\Hom(f^*A,S)\) on these opens. Thus a basis
of the right side exhibits \(A^{\oplus a_S}\) as a direct
summand of \(f_*S\). The splitting extends across the deleted
points. Indeed \(f_*S\) there is the ordinary open direct
image of its restriction. On a strict henselian trait the
generic sheets form one inertia orbit for each geometric
point above the closed point. The stabilizer of a sheet acts
trivially on the corresponding coefficient fibre because
\(S\) is lisse on \(Y\). The invariant stalk is therefore
the direct sum of the closed fibres. This argument also
applies to wild inertia. Since \(A\) itself extends by
invariants, applying open direct image to the two splitting
maps preserves their identity composite.

Tensor by \(B\) and use the projection formula. Finite
pushforward has no higher direct images and commutes with
base change \cite[Tag 03QN]{Stacks}, first at finite
coefficient depth and then by passage to the lisse system.
We obtain a Frobenius-equivariant split injection of
\(a_S\) copies of the geometric first cohomology for
\(A\otimes B\) into the cohomology for \(S\otimes f^*B\)
on the full geometric inverse image. Normalized Frobenius
cycles its \(b\) components. Projection to one component
identifies the fixed space with that of the \(b\)-th power
there. Decomposing \(f^*B\) proves \eqref{eq:constituentbound}.
\end{proof}

\begin{theorem}[Classical persistence on finite covers]\label{thm:sepclassical}
Let the dual group be symplectic or special orthogonal.
For an initially occurring simultaneous label with enhancement
\((\rho,\phi)\), the multiplicity on \(Y\) is one exactly
when \((f^*\rho,\phi)\) is elliptic, and zero otherwise.
\end{theorem}

\begin{proof}
The pullback is semisimple by the finite-index argument and
remains pure after the same normalization. The grading is
unchanged. In the graded Lie algebra of \(Z_D(f^*\rho)\),
raising maps grade zero onto grade two with kernel the
trivial triple summands. Thus \(d_Y-s_Y\) equals the
dimension of the common Lie centralizer. A positive
difference excludes every elliptic enhancement of the
restricted diagonal by Theorem~\ref{thm:arthur}.

Assume ellipticity. At each length the restricted strings
are distinct, self-dual and of the required form type by
\eqref{eq:strings}. For each longer string \(A\boxtimes S_j\)
on \(X\) choose a predecessor \(B\boxtimes S_{j-1}\) with
\(t_X(A\otimes B)>0\). For \emph{each} simple descendant
\(S\) of \(A\), Lemma~\ref{lem:eachquotient} supplies a
descendant \(U\) of \(B\) with \(t_Y(S\otimes U)>0\).
Thus every longer string still has a predecessor, proving
occurrence by Theorem~\ref{thm:strings}. This also proves
the assertion for non-Galois maps, where deck transformations
need not permute the constituents transitively.
\end{proof}

\begin{example}[A non-Galois cubic cover]\label{ex:oddcover}
The Galois condition in Theorem~\ref{thm:etale} cannot
simply be omitted. On the base of the cubic cover of
Example~\ref{ex:genusonecover} take the standard rank-two
system \(R\) of \(S_3\) and \(\varepsilon=\det R\).
Then \(R\oplus\varepsilon\) defines an orthogonal
determinant-one parameter for the dual of split \(\SL_2\).
It has finite centralizer and gives a tempered cusp by
Corollary~\ref{cor:exclude}. The group of the covering
curve maps to a sheet stabilizer of order two. On it the
parameter becomes
\(\mathbf1\oplus\varepsilon\oplus\varepsilon\), with a
positive-dimensional centralizer. Thus an \'etale cover
of degree three destroys the cusp although the Weyl order
is two.
\end{example}

\begin{theorem}[Discrete loss for both \(G_2\) roots]\label{thm:sepg2}
In characteristic greater than three take an initially
occurring non-tempered label of split \(G_2\) with complementary
rank-two system \(\rho\) as in Theorem~\ref{thm:g2}.
On every connected finite separable cover the full ordinary
hyperspecial multiplicities of its restricted type satisfy
\[
  \big(m_{\rm cusp}(Y),m_{\rm res}(Y)\big)
      =\big(\mathbf1_{f^*\rho\ {\rm irreducible}},0\big).
\]
\end{theorem}

\begin{proof}
When \(f^*\rho\) is irreducible the original central zero
of the test system \(\rho\) or \(\Sym^3\rho\) persists.
Indeed pullback to a geometric component is injective by
trace after pullback, which multiplies by its nonzero degree,
and the matching there is the corresponding Frobenius power.
Apply Corollary~\ref{cor:g2disc} on \(Y\).

Otherwise \(f^*\rho=\chi\oplus\chi^{-1}\), allowing equal
characters. The diagonal specialization is toral and the
restricted enhancement has a positive-dimensional common
centralizer. The grade-zero minus grade-two argument of
Theorem~\ref{thm:sepclassical}, which uses only the triple,
excludes the simultaneous cusp. Equality of ordinary data
would identify the semisimple seven-dimensional systems
by Chebotarev, hence the \(G_2\)-labels by the strong fusion
argument of Corollary~\ref{cor:strong}. This excludes every
competing cusp.

For a maximal-Levi support every entry of
Theorem~\ref{thm:g2res} has an irreducible rank-two system
in the degree-one weights of the seven-dimensional
representation, up to a degree twist. The toral target
is a sum of characters. Equality of the semisimple standard
systems is impossible. This leaves only the split torus.

For toral data absorb the unitary phases into the inducing
characters and take the dominant real exponent. Equality
of Satake classes fixes it to be \(\gamma^\vee/2\), where
\(\gamma\) is the original Arthur root. Each spherical
Weyl term has factors
\[
  \frac{L(Y,\eta_\delta,\langle\delta,s\rangle)}
       {L(Y,\eta_\delta,\langle\delta,s\rangle+1)}
\]
for inverted positive dual roots \(\delta\) and unitary
characters \(\eta_\delta\). At zero the two possible poles
cancel. At positive real argument the only possible pole
is at one, by purity, with a nonzero denominator.
Consequently a polar normal through this point must be
a root of grade two. The simple-root grades are
\((0,1)\) or \((1,0)\), and the list in
Theorem~\ref{thm:g2} gives just one such positive root,
\(3\alpha+2\beta\) or \(2\alpha+\beta\), respectively.
The normals have rank at most one in a two-dimensional
induction space. The full-rank necessity in the cuspidal
residue decomposition \cite[Chs.~III--V]{MW} excludes
a discrete residue. This exhausts the proper supports.
\end{proof}

\section{Classical strings throughout the tower}\label{sec:classicaltower}
An initially occurring classical label has at most one loss
threshold, a power of two. We construct examples with arbitrarily
late loss, prove the necessity of this form, and then determine
what happens to the discrete space for short strings.

\subsection{Loss after an arbitrarily long initial interval}

\begin{theorem}[Delayed loss]\label{thm:delayed}
For each \(k_0\ge1\) put \(d_0=2^{k_0-1}\).
There exist a smooth projective geometrically connected curve
over a finite field and an everywhere unramified parameter for
split \(\mathrm{SO}_{2d_0+3}\) whose full ordinary spherical
cuspidal multiplicity at degree \(n\) is
\[
                          \mathbf1_{\,2^{k_0}\nmid n}.
\]
For \(k_0=1\) the example is the sextic quotient of
Section~\ref{sec:sextic}.
\end{theorem}

\begin{proof}
Choose an odd prime \(q>d_0+2\), taking \(q=5\) for \(d_0=1\),
and set \(Q=q^{d_0}\). Choose an odd prime \(p\mid Q+1\).
For \(d_0>1\) this is possible since \(Q+1>2\) is \(2\bmod8\).
The order of \(q\) modulo \(p\) is \(2d_0\), since it divides
this power of two and does not divide \(d_0\).
On \(Y:x^{Q+1}+y^{Q+1}+z^{Q+1}=0\) over \(\F_q\) take the free
action of \(\mu_p\) with weights \(1,-1,0\). For each nonidentity
element the three coordinate points are the only fixed points of
the plane, and all lie off \(Y\). The quotient \(X\) has genus
\[
                       g=1+\frac{Q(Q-1)/2-1}{p}>1 .
\]
The norm count of Corollary~\ref{cor:hermitian}, now over
\(\F_{Q^2}\), gives \(F^{2d_0}=-Q\,\id\) on \(H^1(Y_{\bar{\F}_q},k)\).

Choose a nontrivial character of the geometric deck group.
Its \(2d_0\) Frobenius conjugates are distinct, and translation by
\(d_0\) on their cyclic indices takes each to its inverse. Form
\(\tau_0\) on their sum by letting a Frobenius lift cyclically
shift their basis vectors \(v_j\). This is an arithmetic
representation: the lift gives a section of the procyclic quotient,
and the character permutation gives the required conjugation law.
Equivalently it is the corresponding orbit summand in the
permutation system of the cover. Indeed on a geometric fibre
Frobenius acts by an affine map on \(\F_p\) with linear part of
order \(2d_0\). It has a fixed origin after translation, so its
\(2d_0\)-th power acts trivially there. Thus for each character
line the cohomology over \(\F_{q^{2d_0}}\) is the corresponding
summand of the cover cohomology. It has dimension \(2g-2\)
by the Euler characteristic and nontriviality of the character.

Twist \(\tau_0\) by the constant character with value \(c\)
on \(F\), where \(c^{2d_0}=-1\), obtaining \(\tau\).
In the cyclic basis the form
\[
      \langle v_j,v_{j+d_0}\rangle=c^{-2j},\qquad
      \langle v_j,v_i\rangle=0\quad(i\ne j+d_0\bmod 2d_0)
\]
is alternating, perfect and invariant under both the deck
characters and \(Fv_j=cv_{j+1}\). Put
\[
 \sigma=\chi\oplus\tau\oplus\chi^{-1}\quad\text{in }\mathrm{Sp}_{2d_0+2},
                       \qquad\chi(F)=q^{-1/2}.
\]
The hypotheses hold by Appendix~\ref{sec:grouphyp}.
On \(H^1(X_{\overline{\F}_q},\chi\tau)\) the matching \(A\)
permutes the character spaces cyclically and satisfies
\[
                     A^{2d_0}=q^{-d_0}c^{2d_0}(-Q)=1 .
\]

Put \(b=\gcd(n,2d_0)\). The shift by \(n\) gives \(b\) cycles.
Their arithmetic representations are irreducible and pairwise
distinct by transitivity and disjointness of their geometric
characters. At every degree the resonance space is one-dimensional:
the geometric centralizer Lie algebra is \(\mathfrak{sl}_2\) on
the constant pair plus a torus on the other lines. The latter
has finite-order matching, and just one root line on the former
has multiplier \(q^n\).

If \(b\mid d_0\), inversion preserves each cycle, making each
constituent symplectic. Thus \(Z_n=\Gm\times\mu_2^b\).
Purity leaves only \(\chi\tau\) for the first-cohomology fixed
space. Each cycle contributes \(2g-2\) dimensions: projection
onto one character space identifies the fixed vectors with
that space since \((A^n)^{2d_0/b}=1\). The dimension is positive
and even on every sign factor. The rank-one toral test gives
one line.

Otherwise inversion exchanges distinct cycles, so a torus scaling
a dual pair enlarges the connected centralizer. Now
\(\dim Z_n>1=\dim E_n\), giving zero. Since \(2d_0=2^{k_0}\),
this second case occurs precisely at multiples of \(2^{k_0}\).
Corollary~\ref{cor:symplectic} passes the answer to the ordinary
spherical type.
\end{proof}

\begin{corollary}[Prescribed onset and loss]\label{cor:window}
Given any odd \(M\ge1\) and \(k_0\ge1\), one can realize the
ordinary hyperspecial multiplicity function
\[
              m_n=\mathbf1_{\,M\mid n,\ 2^{k_0}\nmid n}
              \qquad(n\ge1).
\]
Its density is \((1-2^{-k_0})/M\).
\end{corollary}

\begin{proof}
Keep the middle system of Theorem~\ref{thm:delayed} and replace
\(\chi,\chi^{-1}\) by \(\chi\omega,(\chi\omega)^{-1}\) with
\(\omega\) a constant character of exact order \(M\). The
only possible raising line now has eigenvalue
\(q\omega(F)^{-2}\). At degree \(n\) resonance therefore vanishes
unless \(M\mid 2n\), equivalently \(M\mid n\). The centralizer
always contains the torus of the constant pair, so the multiplicity
is zero in the excluded degrees. When \(M\mid n\) the twist
disappears and Theorem~\ref{thm:delayed} applies. Coprimality
gives the density.
\end{proof}

\subsection{One sharp threshold for a classical cusp}\label{sec:dyadic}

There is a stronger classification when the initial simultaneous
label occurs. For this statement the standard dimension refers
to the dual group. The distinction between an ordinary type and
a simultaneous label in even orthogonal dimension is as in
Section~\ref{sec:ordinary}.

\begin{theorem}[Dyadic loss]\label{thm:dyadic}
Suppose \(D=\mathrm{Sp}(V)\) or \(\mathrm{SO}(V)\) and \(m_1=1\).
Let \(\Phi=(\rho,\phi)\) be the elliptic enhancement.
At every degree \(n\), \(m_n=1\) if and only if the restriction
of \(\Phi\) is elliptic. Either all \(m_n=1\), or for one
integer \(k_0\ge1\)
\[
       m_n=\mathbf1_{\,2^{k_0}\nmid n}\quad(n\ge1),\qquad
       2^{k_0}\le\dim V .
\]
When \(\phi\) is nontrivial, \(2^{k_0}+2\le\dim V\).
Both bounds are attained for every \(k_0\). The natural
density of occurring degrees is \(1\) or \(1-2^{-k_0}\),
hence at least \(1/2\).
\end{theorem}

\begin{proof}
\emph{Which enhancement to test.}
Write \(\mathfrak k=\Lie Z_D(\rho|_{\Pi_n})\), graded by the
original diagonal. The weight argument of Corollary~\ref{cor:roots}
uses only purity of the corrected system and identifies
\(\frz_n,E_n\) with \(\mathfrak k_0,\mathfrak k_2\).
Raising from weight zero onto weight two is surjective in each
\(\llg\)-module. Its kernel consists of the trivial strings.
Consequently
\[
  \dim Z_n-\dim E_n
     =\dim\Lie Z_D(\rho|_{\Pi_n},\phi).
\]
Thus failure of ellipticity for this restriction excludes every
elliptic enhancement of \(\sigma_n\).

Write the original strings individually as \(P_i\boxtimes S_{a_i}\).
The cyclic restriction argument in Theorem~\ref{thm:odd}, up to
the point where oddness is used, gives a multiplicity-free orbit
of simple descendants of each \(P_i\). Ellipticity means exactly
that the descendants have the required self-duality and form
type and that there are no repeated strings. Indeed a dual pair
gives a general linear factor, while a repeated self-dual simple
gives a positive-dimensional isometry group. A self-dual
descendant occurring once inherits its parent's form.

Suppose ellipticity persists. For each string of length \(a_i>1\)
choose a predecessor witnessing the base occurrence. A nonzero
fixed cohomology class for this pair stays fixed under the
\(n\)-th power. Its projections onto the refined pairs cannot
all vanish. Original Frobenius permutes the descendants of the
longer string transitively and transports a nonzero projection
to a nonzero projection. Thus every descendant has a predecessor.
Theorem~\ref{thm:strings} proves persistence without any parity
restriction on \(n\).

\emph{Splitting within a string.}
Let \(t_i\) be the size of the constant-character self-twist
group of \(P_i\). Determinants show each self-twist has order
dividing \(\dim P_i\). The group is \(\mu_{t_i}\) in the
coordinate given by a degree-one lift, so \(t_i\mid\dim P_i\).
The number of descendants at degree \(n\) is
\[
 b_i(n)=\dim\End_{\Pi_n}(P_i)=\gcd(n,t_i).
\]
The first equality uses multiplicity freeness. For the second,
decompose the intertwining space under \(\Pi/\Pi_n\). The
nonzero character spaces are the self-twist lines of orders
dividing \(n\), each of dimension one by Schur's lemma.

At degree \(t_i\) the \(t_i\) constituents form one cycle.
Duality commutes with rotation and is an involution, so its
displacement is zero or, for even \(t_i\), the half-turn \(t_i/2\).
Pass to \(\operatorname{lcm}(t_i,n)\). The formula for \(b_i\)
shows there is no further splitting. The degree-\(n\) constituents
group these descendants into orbits of rotation by \(n\), so
duality acts by the same displacement modulo \(b_i(n)\).
In the half-turn case self-duality fails exactly for
\(2^{v_2(t_i)}\mid n\). In the zero case it never fails.

\emph{Collision between strings.}
Two distinct strings of equal length overlap upon restriction
precisely when \(P_j\simeq P_i\otimes\eta\) for a constant
character with \(\eta^n=1\), by the same intertwining-space
calculation. If overlap is possible the set of twisting
characters is a coset \(\eta\mu_{t_i}\).
Self-duality gives \(\eta^2\in\mu_{t_i}\), and distinctness
gives \(\eta\notin\mu_{t_i}\). The coset is therefore the set
of \(t_i\)-th roots of \(-1\). It meets \(\mu_n\) exactly when
\(2^{1+v_2(t_i)}\mid n\).

The smallest threshold in these two lists controls the union
of all failures. The empty list gives persistence forever.
Each individual threshold is at most \(\dim P_i\), and each
collision threshold at most \(2\dim P_i\). Thus the affected
Weil factors together have dimension at least \(2^{k_0}\).
If their common string length is at least two, they use at
least \(2^{k_0+1}\) dimensions. If it is one and \(\phi\)
is nontrivial, another string uses at least two more dimensions.
This proves both bounds.

For sharpness take the middle system \(\tau\) of
Theorem~\ref{thm:delayed} alone, with dual group
\(\mathrm{Sp}_{2d_0}\). It is pure and irreducible at the base.
The same cycle calculation gives finite centralizer exactly
when \(2^{k_0}\nmid n\). Purity makes the resonance zero, so
Corollary~\ref{cor:exclude} gives the claimed pattern in
dimension \(2^{k_0}\). Restoring the length-two string gives
Theorem~\ref{thm:delayed} in dimension \(2^{k_0}+2\).
\end{proof}

In particular one ellipticity test at the largest power of two
at most \(\dim V\) certifies persistence if it succeeds.
Otherwise binary search on the powers of two finds the first
loss. The hypothesis \(m_1=1\) is essential, as the prescribed
onsets of Corollary~\ref{cor:window} show.

\subsection{Onset without initial occurrence}

\begin{corollary}[All degrees from a base enhancement]\label{cor:allwindows}
Suppose only that the base label admits a pure elliptic
enhancement, allowing \(m_1=0\). Form the same list of splitting
and collision thresholds as in Theorem~\ref{thm:dyadic}, and
let \(B\) be its minimum, with \(B=\infty\) for the empty list.
For each pair \(i,p\) in \eqref{eq:strings} let \(D_{ip}\)
be the root-of-unity orders in the spectrum of \(A_{ip}\) in
Theorem~\ref{thm:odd}. A degree \(n\) occurs exactly when
\(B\nmid n\) and for every original string of length \(a>1\)
there is an original string of length \(a-1\) whose corresponding
set \(D_{ip}\) contains a divisor of \(n\). Here \(\infty\)
divides no positive integer.
\end{corollary}

\begin{proof}
The threshold calculation tests ellipticity without using
occurrence at the base. While ellipticity holds, nonzero
fixed cohomology for an original pair at level \(n\) is
equivalent to a positive pair among its descendants, by taking
the direct sum. Frobenius transitivity then supplies a partner
for every descendant on either side. Conversely any refined
predecessor contributes to the original pair. By
Theorem~\ref{thm:tower}'s eigenspace calculation the positive
test for that pair is exactly divisibility by some member of
\(D_{ip}\). Apply Theorem~\ref{thm:strings}.
\end{proof}

\subsection{Discrete multiplicity at and beyond the threshold}
First consider the examples of Theorem~\ref{thm:delayed}.

\begin{corollary}[Discrete loss in the Hermitian tower]\label{cor:discloss}
In Theorem~\ref{thm:delayed} the ordinary hyperspecial
\emph{discrete} multiplicity is also
\(\mathbf1_{\,2^{k_0}\nmid n}\). The residual multiplicity
vanishes at every degree.
\end{corollary}

\begin{proof}
Before loss the line is cuspidal and exhausts the discrete
type by Theorem~\ref{thm:height}. At multiples of \(2^{k_0}\)
the middle system splits into distinct dual pairs. Apply
Proposition~\ref{prop:wall} with \(R=\mathbf1\), or directly
Proposition~\ref{prop:nonself}.
\end{proof}

\begin{corollary}[Inducing blocks throughout the tower]\label{cor:supporttower}
For \eqref{eq:shortstrings} let \(D_i\) be the union over \(p\)
of the orders of the root-of-unity eigenvalues of \(A_{ip}\)
in Theorem~\ref{thm:odd}. At every degree \(n\) where the
restricted enhancement is elliptic the discrete multiplicity
is one. Its inducing general linear blocks, before the common
twist by \(1/2\), are exactly all constituents of
\[
           \bigoplus_{\{i:\ \text{no }a\in D_i
                      \text{ divides }n\}} R_i|_{\Pi_n}.
\]
An empty sum means a cusp. Along divisibility among these
degrees the total dimension of the inducing blocks can only
decrease.
\end{corollary}

\begin{proof}
A central zero against the restricted \(T\) occurs for the
original index \(i\) exactly when some \(A_{ip}^n\) has a
fixed vector. Frobenius permutes the constituents of the
restricted \(R_i\) transitively and preserves the whole
restricted \(T\). Thus a zero for one constituent gives a
zero for each of them. Theorem~\ref{thm:height} now gives the
list, and a divisor of \(n\) remains a divisor of every multiple.
\end{proof}

\begin{theorem}[Discrete loss for strings of length at most two]
\label{thm:shortloss}
In the two families of Theorem~\ref{thm:height} assume the
initial label in \eqref{eq:shortstrings} occurs cuspidally.
For every \(n\ge1\) the ordinary hyperspecial multiplicities
of the restricted type satisfy
\[
  (m_{\rm cusp}(n),m_{\rm res}(n))=(m_n,0).
\]
Thus the full discrete line persists forever or disappears
at precisely the multiples of the dyadic threshold of
Theorem~\ref{thm:dyadic}.
\end{theorem}

\begin{proof}
While the restriction is elliptic the assertion follows from
Theorems~\ref{thm:dyadic} and~\ref{thm:height}. Suppose it has
lost ellipticity. The cusp is absent. A non-self-dual pure
descendant excludes the whole discrete space by
Proposition~\ref{prop:nonself}. Assume henceforth that all
descendants are self-dual. Each inherits its original form
type since restriction of an individual irreducible is
multiplicity free. Hence some string occurs at least twice.

\emph{How many copies can coincide?}
At a fixed length any two original irreducibles with a common
descendant differ by a character of the cyclic group
\(\Pi/\Pi_n\), by the intertwining-space argument of
Theorem~\ref{thm:dyadic}. Fix one of them, \(P\).
Modulo its self-twists the characters giving self-dual
twists of \(P\) are precisely the two-torsion of a cyclic
group. There are at most two. The initial strings at that
length were distinct, so each collision is double.

\emph{Zero exponents.}
In any proposed proper support take the dominant real
representative, with all phases in the unitary data as in
Theorem~\ref{thm:height}. The general linear coordinates
are \(1/2\) and \(0\). A zero coordinate cannot occur in
a discrete residue. Indeed every pair factor involving
it has argument \(0\) or \(1/2\), and its self-square has
argument zero. At zero the two possible poles in \(c(M,z)\)
cancel. At \(1/2\) the denominator is a unit. The interaction
with a length-one string also has argument zero. Against
a length-two string of the core the two factors telescope
to \(L(X_n,M,s-1/2)/L(X_n,M,s+3/2)\) with \(s=0\),
regular by weights. Thus every polar normal misses that
coordinate, excluding full residual rank by the residue
criterion of Theorem~\ref{thm:height}.
Consequently the entire weight-zero system must lie in the
classical cuspidal core. A collision of length-one strings
is impossible there by ellipticity of that core.

\emph{Zeros on each descendant.}
Fix an original length-two string and a length-one
predecessor giving a central zero. A nonzero normalized
fixed class stays fixed under the \(n\)-th power. Some
projection onto a pair of descendants is nonzero.
The original Frobenius commutes with its \(n\)-th power
and permutes the descendants of the longer factor
transitively. Hence each such descendant \(R\) has a
predecessor \(T'\) in the core with
\[
                  \operatorname{ord}_{s=1/2}
                    L(X_n,R\otimes T',s)\ge2 .
\]
Indeed the tensor is symplectic, so the positive order is
even by \eqref{eq:parity} and the unramified sign formula.
This propagation uses no ellipticity after restriction.

\emph{The collided pair.}
Choose a doubled \(R\boxtimes S_2\). The core retains at
most one copy. On reversing any inducing \(R\)-block the
spherical scalar includes its self-square and all interactions
with the core, in particular the preceding zero. These factors
occur together by the root calculation of
Theorem~\ref{thm:height}. If the block is not reversed,
none of these coordinate factors occurs.

If the core retains one copy there is one inducing variable
\(s\) for \(R\). Its self-square has at most a simple pole.
The matching core string contributes
\[
       \frac{L(X_n,R\otimes R,s-1/2)}
            {L(X_n,R\otimes R,s+3/2)}
\]
with a simple pole at \(1/2\) by irreducibility. The
predecessor zero cancels both. No other inducing block has
type \(R\), so no polar normal reads \(s\).

If the core retains neither copy there are two inducing
variables \(s_1,s_2\) for \(R\). The predecessor zero
cancels each self-square pole separately. Their difference
factor is regular at zero. The only possible polar divisor
involving either variable is \(s_1+s_2=1\), whose normal
annihilates \((1,-1)\). Distinct self-dual types supply
no pair poles at argument one. Thus in both cases all
spherical Weyl terms miss a common direction. The polar
normals fail the necessary full-rank condition, excluding
every proper support.
\end{proof}

\subsection{Rank-one residues under extension}

\begin{corollary}[Tower of rank-one residues]\label{cor:restower}
Take an irreducible rank-two system \(\rho\) of determinant
one as in Corollary~\ref{cor:g2disc}. Consider the following
three ordinary types attached to it, with the indicated test
system \(M\):
\[
\begin{array}{c|ccc}
 &\mathrm{SO}_5\ \text{of Corollary~\ref{thm:residual}}
 &G_2\ \text{short}&G_2\ \text{long}\\ \hline
 M&\rho&\rho&\Sym^3\rho .
\end{array}
\]
Put \(A_M=q^{-1/2}F\) on \(H^1(X_{\overline{\F}_q},M)\).
Let \(\mathcal R_M\) consist of the orders of its root-of-unity
eigenvalues, retaining only those minimal for divisibility.
At every degree \(n\) where \(\rho|_{\Pi_n}\) is irreducible,
each type has one discrete line. The line is cuspidal precisely
when some \(a\in\mathcal R_M\) divides \(n\), and residual
otherwise. In particular the short-root and \(\mathrm{SO}_5\)
lines change together. The degrees under consideration are
either all degrees or exactly the odd degrees.
\end{corollary}

\begin{proof}
Restriction to the geometric group is semisimple by normality
in the reductive arithmetic closure. If it is irreducible,
every restriction in question is irreducible. Otherwise it
consists of two distinct characters exchanged by Frobenius:
a scalar geometric action would make a Frobenius eigenline
arithmetic. Thus irreducibility holds exactly in odd degrees
in this case. Apply Corollaries~\ref{thm:residual}
and~\ref{cor:g2disc} on the restricted curve. The central zero
is equivalent to \(\ker(A_M^n-1)\ne0\), which is precisely the
divisibility condition, including \(\mathcal R_M=\varnothing\).
\end{proof}

At the remaining degrees both \(G_2\) ordinary discrete
spaces are zero. Indeed the reducible case in the proof of
Theorem~\ref{thm:sepg2} uses only the toral specialization,
regardless of the initial central value. For \(\mathrm{SO}_5\)
the same conclusion follows from Proposition~\ref{prop:wall}.

For the subregular row of Theorem~\ref{thm:g2res}, the geometric
image in \(S_3\) is either \(S_3\) or \(A_3\), since the quotient
is cyclic. In the first case the maximal-Levi residue persists
in every degree. In the second it persists exactly in odd
degrees. At even degrees the inducing system splits into
characters, and the degree-one weight calculation in the proof
of Theorem~\ref{thm:g2res} excludes any replacement by cuspidal
maximal-Levi data. This last assertion concerns only that
cuspidal support.

\section{Classification and sharp bounds in the tower}
\label{sec:classification}

We prove Theorem~\ref{thm:allpatterns}. Throughout this
section \(m_1=1\). We allow the compatible central character
to vary with the parameter. Write \(T\subset D\) for a
maximal torus, \(W=W_D\), and
\[
 V_D=X_*(T)_\Q/X_*(Z(D)^\circ)_\Q .
\]
An element preserving a subspace is called elliptic on it
if it has no nonzero fixed vector there. For a root flat
\(A\subset V_D\) and \(w\in W\) elliptic on \(A\), put
\[
             \mathcal S(A,w)=\{n\ge1:\ker(1-w^n|_A)=0\}.
\]
The three spectra of Theorem~\ref{thm:tower} can also handle
onset from \(m_1=0\). Here we classify the survival sets
of cusps already present.

\subsection{Which geometric tori can occur?}

For an enhancement let \(S_0\) be the connected common
centralizer of the geometric pure image and the Arthur
factor, before quotienting by the connected centre.
Theorem~\ref{thm:weylperiods} makes \(S_0\) a torus:
its derived group maps trivially into the torus quotient
and cannot lie nontrivially in the central torus.
Conjugate \(S_0\) into \(T\) and put \(L=Z_D(S_0)\).
Both images lie in \(L\), so \(Z(L)^\circ\subseteq S_0\).
The opposite inclusion follows from the definition of \(L\).
Thus the rational cocharacters of \(S_0\) modulo the centre
form exactly the flat cut out by the roots of \(L\).
A pure Frobenius value normalizes \(S_0\). Conjugating its
translate of \(T\) back by \(L\) gives a Weyl representative
with unchanged action on \(S_0\). Theorem~\ref{thm:weylperiods}
gives ellipticity on the flat and the required survival set.

\begin{lemma}[Finite realization in the normalizer]\label{lem:flatgroup}
There is a finite subgroup \(K\subset N_D(T)\) surjecting
onto \(W\) with the following property. For every root flat
\(A\), let \(S_0\subseteq T\) correspond to the full inverse
image of \(A\) in \(X_*(T)_\Q\) and put \(L=Z_D(S_0)\).
The inverse image \(H_A\) of \(W_L\) in \(K\) satisfies
\(Z_D(H_A)^\circ=S_0\). Every lift in \(K\) of a Weyl
element preserving \(A\) normalizes \(H_A\).
\end{lemma}

\begin{proof}
Choose representatives \(n_u\) with \(n_1=1\) and write
\(c(u,v)=n_un_vn_{uv}^{-1}\in T\), using additive notation
inside \(T\). For \(b(u)=\sum_{v\in W}c(u,v)\) the cocycle
identity gives
\[
         |W|c(u,v)=b(u)+u b(v)-b(uv).
\]
Choose \(b'(u)\) with \(|W|b'(u)=b(u)\), taking \(b'(1)=0\).
Multiply \(n_u\) on the left by \(-b'(u)\). The new
multiplication errors belong to \(T[|W|]\). For a sufficiently
large multiple \(M\) of \(|W|\), no root is divisible by
\(M\) in the character lattice. The union of the corrected
cosets modulo \(T[M]\) is a finite subgroup \(K\).
The fixed Lie algebra of \(T[M]\) is precisely \(\Lie T\).
Taking further invariants by \(W_L\) cuts this down to
\(\Lie S_0\), since the roots vanishing on the flat cut
it out. All lifts of \(W_L\) centralize \(S_0\). Finally
preserving \(A\) permutes these vanishing roots and hence
normalizes \(W_L\), proving the last assertion.
\end{proof}

\subsection{One curve for all patterns}

\begin{proposition}[Simultaneous realization]\label{prop:allflats}
Fix an admissible characteristic. On one smooth projective
geometrically connected curve over a finite field of that
characteristic there are finite-image tempered cuspidal
labels realizing all the sets \(\mathcal S(A,w)\).
\end{proposition}

\begin{proof}
For each of the finitely many pairs take a copy of \(K\)
in Lemma~\ref{lem:flatgroup}, its subgroup \(H_A\), and a
lift \(a\in K\) of \(w\). Denote the products by
\(\mathcal K,\mathcal H\) and the tuple of lifts by \(a_*\).
Then \(a_*\) normalizes \(\mathcal H\).

\emph{Free action on a curve.}
Over the algebraic closure of the finite field take the
projective space of a large direct sum of regular
representations of the abstract group \(\mathcal K\).
The nonfree locus has codimension at least two: for each
nonidentity element its fixed points are the projectivized
eigenspaces, whose codimensions grow with the number of
copies. The finite projective quotient exists by taking
the graded ring of invariants. Its free open is smooth
because the map there is a torsor under a constant finite
\'etale group \cite[Tag 07S7]{Stacks}. This argument also
works when the characteristic divides \(|\mathcal K|\).

The image of the excluded set still has codimension at least
two. In a very ample embedding of the quotient cut by general
hyperplanes down to a smooth curve avoiding that set, by
Bertini on the smooth open and dimension. Its preimage \(Z'\)
is smooth and connected. Indeed the pulled-back hyperplanes
are hypersurfaces of positive degree in projective space,
and finiteness gives the expected codimension. The Koszul
resolution of this positive-dimensional complete intersection
gives \(H^0(Z',\mathcal O)=\overline{\F}_q\) by projective
space cohomology. Thus \(\mathcal K\) acts freely on one
smooth projective connected curve.

\emph{Prescribing Frobenius.}
Descend the curve and all the automorphisms to a finite field.
Twist the descent for geometric Frobenius by \(a_*\), using
a cyclic constant extension of degree divisible by its order.
This descends the map \(Z'\to Z'/\mathcal H\), since \(a_*\)
normalizes \(\mathcal H\). On the geometric deck group
Frobenius now acts by \(\Ad(a_*)\). Call the descended
base curve \(X\).

Identify a geometric fibre with \(\mathcal H\) with the deck
group acting on the left. Geometric monodromy commutes with
that action and is transitive by connectedness, so is the
full group of right translations. Label right translation
by \(h^{-1}\) by \(h\). A Frobenius lift acts on the fibre by
\[
           z\longmapsto a_*za_*^{-1}b,\qquad b\in\mathcal H.
\]
Modify the lift by geometric monodromy to make \(b=1\).
It now induces \(\Ad(a_*)\) on the labelled right translations.
The lift gives a continuous splitting of the profinite
degree sequence by the universal property of \(\widehat\Z\).
Project geometric monodromy to \(H_A\) and send this lift
to \(a\). This yields a continuous finite-image parameter
for each pair. The geometric centralizer has identity
component \(S_0\) and the relative arithmetic centralizer
is finite by ellipticity on \(A\). Finite image gives purity
and zero resonance. Corollary~\ref{cor:exclude} supplies an
actual cusp, and application of the same criterion after
restriction gives precisely \(\mathcal S(A,w)\).
\end{proof}

\subsection{Extending an action on a flat}

\begin{lemma}\label{lem:extendflat}
For each pair \((A,w)\) there is an elliptic element \(v\)
on \(V_D\) agreeing with \(w\) on \(A\). In particular
\(\mathcal S(V_D,v)\subseteq\mathcal S(A,w)\).
\end{lemma}

\begin{proof}
Use a Weyl-invariant inner product and put \(B=A^\perp\).
The reflection normals of \(W_L\) span \(B\). In every
positive exterior power of \(B\), a tensor fixed by a
reflection has zero contraction with its normal. Hence the
positive exterior powers have no \(W_L\)-invariants. Since
\(w\) preserves \(B\), the exterior trace identity gives
\[
  \frac1{|W_L|}\sum_{u\in W_L}\det(1-wu\mid B)
   =\sum_{j\ge0}(-1)^j\tr\left(
      \bigwedge^j w\cdot\operatorname{Av}_{W_L}
                      \ \middle|\ \bigwedge^j B\right)=1 .
\]
Choose a nonzero summand on the left. Then \(v=wu\) works,
since \(u\) fixes \(A\) pointwise. Any fixed vector on \(A\)
for a power of \(w\) is still fixed by that power of \(v\).
\end{proof}

\subsection{Realizing full Weyl actions in genus one}
\label{sec:genusrealize}

Appendix~\ref{sec:spread} allows us to choose the characteristic
arbitrarily large for each fixed split root datum.

\begin{proposition}[A common elliptic curve]\label{prop:genusrealize}
For fixed \(D\) all sets \(\mathcal S(V_D,w)\) with \(w\)
elliptic on \(V_D\) occur on a single elliptic curve, using
finite-image tempered parameters. One multiplication cover
of that curve suffices for all their geometric images.
\end{proposition}

\begin{proof}
Choose an admissible prime \(p>3\) congruent to \(-1\bmod3\).
As in Theorem~\ref{thm:typedensity}, arithmetic Frobenius
on \(B:y^2=x^3+1\) over \(\F_{p^{2j}}\) is multiplication
by \(c=(-p)^j\). Work on the full dual torus, including
its centre. The kernel \(K_c\) of the isogeny
\([c]-w^{-1}:T\to T\) has order prime to \(p\), since the
determinant on the character lattice reduces to a unit
modulo \(p\).

For all large \(j\) the kernel contains a regular element
\(t\). Indeed the order of the restriction of a root
\(\alpha\) to \(K_c\) is the smallest positive \(b\) with
\[
           b\alpha=([c]-w^{-1})^*\lambda,\qquad
                            \lambda\in X^*(T).
\]
In a Weyl-invariant norm the right side has length at least
\((|c|-1)\|\lambda\|\). The shortest nonzero lattice length
is positive. Thus the proportion killed by any given root
is \(O(|c|^{-1})\), and summing over the roots proves the
claim. Finiteness of \(W\) permits one \(j\) for all \(w\).

Let \(N\) be the order of \(t\). Use the multiplication
cover \([N]:B\to B\), mapping the geometric quotient
\(B[N]\) onto \(\langle t\rangle\) by a coordinate in a
basis. Send geometric Frobenius at the origin to a finite
lift of \(w\) from Lemma~\ref{lem:flatgroup}. The relation
\(w^{-1}(t)=t^c\) gives precisely the inverse scalar action
required for geometric Frobenius. The connected geometric
centralizer is \(T\) since \(t\) is regular. Thus the
fixed-space test gives the stated pattern. Taking the least
common multiple of the orders \(N\) gives a common cover.
\end{proof}

\subsection{Sharp densities, including products}

For a set of primes \(P_0\) write
\(U(P_0)=\{n\ge1:p\nmid n\text{ for all }p\in P_0\}\).
The following rule includes central quotients of products.

\begin{theorem}[Product rule]\label{thm:densityproduct}
For each irreducible dual factor choose one entry in its row.
\[
\begin{array}{c|l}
 \text{Type}&\text{Choices}\\ \hline
 A_{m-1}&\{p:p\mid m\}\\
 B_s,C_s,D_s&\{2\}\\
 G_2,F_4&\{2\}\ \text{or}\ \{3\}\\
 E_6,E_7&\{2,3\}\\
 E_8&\{2,3\}\ \text{or}\ \{5\}
\end{array}
\]
Let \(P_0\) be the union of the chosen sets. Every survival
set contains \(U(P_0)\) for some choice. Every \(U(P_0)\)
so obtained is realized exactly on the elliptic curve of
Proposition~\ref{prop:genusrealize}. The minimum density is
\[
                   \min_{P_0}\ \prod_{p\in P_0}(1-1/p).
\]
For a torus the empty product gives one.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:extendflat} we need only consider elements
elliptic on the full reflection space. This space is the
direct sum for the irreducible factors, independently of
isogeny. Their survival sets intersect. Since
\(U(P_1)\cap U(P_2)=U(P_1\cup P_2)\), it suffices to prove
the rows individually.

\emph{Classical and rank-two factors.}
An elliptic permutation in type \(A_{m-1}\) is an \(m\)-cycle
on the coordinates. Its eigenvalues on the reflection space
are all nontrivial \(m\)-th roots of unity. In types \(B,C,D\)
an elliptic signed permutation has only negative cycles.
A cycle of length \(b\) contributes \(X^b+1\), so every odd
degree survives. Negative singletons in \(B,C\), and two
negative cycles of lengths \(1,s-1\) in \(D_s\), give
exactly the odd degrees. In \(G_2\) take the rotations
of Corollary~\ref{cor:g2periods}.

\emph{An integral restriction on odd orders.}
Let \(u\) be an elliptic lattice isometry, and suppose the
symmetric form is unimodular at an odd prime \(p_0\).
On the local lattice \(P'\) the finite quotient
\(P'/(1-u)P'\) has the pairing
\[
          (x,y)\longmapsto
          \big((1-u)^{-1}x,y\big)\pmod{\Z_{p_0}} .
\]
Changing the second lift uses
\((1-u^{-1})(1-u)^{-1}=-u^{-1}\). The inverse and its
adjoint sum to the identity, so the pairing is alternating
as \(p_0\) is odd. It is perfect by unimodularity.
A generator of maximal order and a dual partner split off
a hyperbolic plane of square order. Induction shows that
\(v_{p_0}(\det(1-u))\) is even.

A cyclotomic factor \(\Phi_d\), \(d>1\), costs
\(\varphi(d)\) dimensions. Its value at one is \(p_0\)
for a power of \(p_0\) and one for any other \(d\) that
is not a prime power, by evaluating
\((X^d-1)/(X-1)\) recursively. In type \(F_4\) use the
lattice generated by \(\Z^4\) and the half-sum of the
coordinate vectors, with twice the dot product. Its
determinant is four. The only possible odd orders greater
than one of cost at most four are three and five. Five
cannot occur by the parity test at five. Three must occur
twice if at all, using the full rank. Otherwise all orders
are even. The negative identity is a product of coordinate
reflections. A Coxeter element has polynomial \(X^4-X^2+1\),
by multiplying the simple reflections along the chain with
Cartan off-diagonal pairs \((-1,-1),(-1,-2),(-1,-1)\).
Its fourth power gives the choice \(\{3\}\).

\emph{The three \(E\) types.}
The simple-root Gram determinants for \(E_6,E_7,E_8\) are
\(3,2,1\), respectively. The only orders \(d>1\) coprime
to six with \(\varphi(d)\le8\) are five and seven. The
parity test excludes seven, since two copies cost twelve.
Five requires two copies, hence fills rank eight and gives
precisely \(U(\{5\})\). In all other cases every order
is divisible by two or three, so all degrees coprime to six
survive.

For attainment use the full-rank subsystems
\[
 E_6\supset A_5+A_1,\qquad E_7\supset A_5+A_2,\qquad
 E_8\supset E_6+A_2,\qquad E_8\supset A_4+A_4 .
\]
Indeed the extended diagrams have arms of lengths
\((2,2,2),(1,3,3),(1,2,5)\) from the branch
\cite[Chs.~IV--VI]{Bourbaki}. Delete, respectively, the
first vertex of a length-two arm, the first of a
length-three arm, and the third or the first of the
length-five arm, counting outwards. The remaining roots
are independent since every coefficient in the unique
affine dependence is nonzero. Coxeter cycles on the \(A\)
factors give the required actions. The \(A_5\) cycle forces
coprimality to six and the other factors in those examples
preserve those degrees. The two \(A_4\) cycles force
coprimality to five.
\end{proof}

This proves the density assertion in
Theorem~\ref{thm:allpatterns}. For example the separate minima
for \(G_2\) and \(F_4\) are both \(1/2\), but for their
product the minimum is \(1/3\), attained by using the two
different primes.

\subsection{How far must one test?}

\begin{theorem}[Sharp initial interval]\label{thm:sharpwindows}
For semisimple rank at most \(R\ge1\) and \(m_1=1\), the
least \(B(R)\) for which \(m_1,\ldots,m_{B(R)}\) determine
all multiplicities is
\[
  B(R)=
  \begin{cases}
     2 & R=1,\\
     6 & 2\le R\le3,\\
     12 & 4\le R\le7,\\
     30 & 8\le R\le15,\\
     2^{1+\lfloor\log_2 R\rfloor}& R\ge16 .
  \end{cases}
\]
The bound is unchanged for rank exactly \(R\), or if the
only question is whether the label persists forever.
\end{theorem}

\begin{proof}
The lost degrees are the multiples of eigenvalue orders
on the flat. Only the orders minimal for divisibility matter.
Every flat decomposes over the irreducible factors and
the Weyl action respects this decomposition. Forming a union
of loss sets can only discard minimal orders. We bound them
in each factor, working on the flat itself.

\emph{Classical flats.}
In type \(A_{m-1}\), equalities of coordinates partition
them into blocks. On the block variables there is one
weighted sum relation. The normalizer permutes blocks of
equal size. Its fixed dimension is the number of cycles
minus one. Thus an elliptic action on a nonzero flat
requires a single cycle of length \(b\mid m\). The minimal
orders are the prime divisors of \(b\), at most \(m\).

In the signed permutation types the coordinate equations
are signed equalities or vanishings. Each connected set of
equalities leaves one variable up to signs, unless a
vanishing or an inconsistent cycle forces zero. A Weyl
element stabilizing the flat therefore induces a signed
permutation of the free variables. All cycles are negative
by ellipticity. Write a cycle length as \(b=2^j u\) with
\(u\) odd. Every root of \(X^b+1\) has order divisible by
\(2^{j+1}\) and this order occurs. Thus the classical bound
is \(2^{1+\lfloor\log_2 R\rfloor}\), which also dominates
\(R+1\). In type \(B_R\) take the coordinate flat of dimension
\(b=2^{\lfloor\log_2 R\rfloor}\) and a single negative cycle
on it. Its polynomial is \(\Phi_{2b}\), so loss occurs
exactly at multiples of \(2b\).

\emph{Exceptional flats.}
An eigenvalue order \(d>1\) has \(\varphi(d)\le\dim A\).
Through rank eight the complete list from the prime-power
formula is
\[
        2,3,4,5,6,7,8,9,10,12,14,15,16,18,20,24,30 .
\]
The largest possibilities in ranks two and four are six
and twelve. For ranks six and seven we must exclude fourteen
and eighteen as minimal orders.

In \(E_6\) either would require the full space and
characteristic polynomial \(\Phi_{14}\) or \(\Phi_{18}\).
Then \(\det(1-w)=1\). But the weight lattice modulo the
root lattice has order three, and every simple reflection
acts trivially on this quotient. Hence \(1-w\) cannot be
surjective on the weight lattice.

In \(E_7\) either factor on a seven-dimensional flat would
leave a rational eigenvalue \(-1\), making the even order
redundant. A six-dimensional flat is a root hyperplane
\(\alpha^\perp\). After multiplying by the reflection in
\(\alpha\) if necessary, the same restriction is realized
by an element fixing \(\alpha\). Its stabilizer is generated
by perpendicular root reflections, by moving \(\alpha\)
into the closed dominant chamber. The perpendicular system
is \(D_6\). Indeed in the standard \(E_8\) realization take
\(E_7\) perpendicular to \(e_7-e_8\) and choose
\(\alpha=e_7+e_8\) by root transitivity. Perpendicularity
to both leaves exactly the roots \(\pm e_i\pm e_j\) on
the first six coordinates. The negative-cycle argument
excludes both minimal orders.

\emph{Attainment.}
The rotation in \(G_2\) and the Coxeter element in \(F_4\)
give orders six and twelve alone. In \(E_8\) the Coxeter
element has polynomial
\[
             X^8+X^7-X^5-X^4-X^3+X+1=\Phi_{30}(X).
\]
For a direct computation let \(U\) be upper triangular with
diagonal one and entries \(-1\) on upper edges in a chosen
ordering of the finite diagram with arms \((1,2,4)\).
The product of simple reflections in that order is
\(-U^{-1}U^t\): computing coordinates from last to first
gives \(Uy=-U^t x\) for the output \(y\) on input \(x\).
Expansion of \(\det(XU+U^t)\) at a leaf gives \(X+1\)
times the determinant after deleting that leaf minus \(X\)
times the one after deleting it and its neighbour. Iterating
with the empty determinant equal to one gives the polynomial
displayed above. Proposition~\ref{prop:genusrealize} therefore gives
a tempered genus-one example with \(m_n=\mathbf1_{30\nmid n}\).

Take the maximum of the available exceptional and classical
bounds. For exact rank one may add \(A_1\) factors with zero
flat to an exceptional example. The extremal flat and the
zero flat for the same group occur on a common curve by
Proposition~\ref{prop:allflats}. The two sequences agree
through \(B(R)-1\), then only the first loses occurrence.
Conversely retain from the first \(B(R)\) degrees just
the losses minimal for divisibility. Their multiples recover
the entire loss set. This proves both optimality assertions.
\end{proof}

\appendix
\section{Admissible characteristics}\label{sec:checks}
We verify the four geometric hypotheses of
Section~\ref{sec:geoinput} for the small characteristics in the
examples. The same argument for nilpotents gives the last step
of the general large-characteristic verification.

\subsection{Split odd special orthogonal groups}\label{sec:grouphyp}
We verify the assumptions in Section~\ref{sec:inputs} at once for
split \(\mathrm{SO}_{2n+1}\) in odd characteristic \(p>n\).
The trace form in the standard representation is nondegenerate on
the skew-adjoint Lie algebra, by its orthogonal splitting from the
self-adjoint part of the full matrix algebra. On a Levi centre
the general linear blocks of sizes \(j\) give diagonal coefficients
\(2j\), all nonzero. On the diagonal Cartan of the odd orthogonal
factor the invariant ring for signed permutations is generated by
the elementary symmetric polynomials in the squared coordinates.
These are signed characteristic coefficients. Together with the
ordinary characteristic coefficients on the general linear factors
this gives surjectivity of restriction for each Levi. Regular
semisimple elements are dense, giving injectivity.

For a semisimple Lie element, opposite nonzero eigenspaces pair
perfectly, and the zero eigenspace is nondegenerate. Commuting with
the eigenprojections and preserving the pairings gives the general
linear groups on the pairs and the special orthogonal group on the
zero space, as group schemes. This is a Levi. Finally, for a nonzero
nilpotent skew-adjoint endomorphism \(A\) over any extension field
take the largest \(j\) with \(A^j\ne0\). Its image is killed by
\(A\) and is isotropic since \(A^{2j}=0\). Choose a rational line
in it and repeat on the perpendicular quotient. The resulting
isotropic flag is preserved, with zero action on each successive
graded piece and on the final perpendicular quotient. The action
on the dual pieces is zero as well. This puts \(A\) in the Lie
algebra of the unipotent radical of the rational flag stabilizer.
The zero element requires no flag. In particular these arguments
apply to \(n=2,\ p=5\).

\subsection{Split \texorpdfstring{\(G_2\)}{G2}}\label{sec:g2hyp}

\begin{lemma}
Split \(G_2\) satisfies Section~\ref{sec:inputs} in every
characteristic \(p>3\), including \(p=5\).
\end{lemma}

\begin{proof}
Work over the algebraic closure of the finite field. Use Cartan
coordinates \(x+y+z=0\) in which the short roots are
\(\pm x,\pm y,\pm z\) and the long roots are the differences.
The Weyl group permutes the coordinates and changes all signs
together. The Killing form on the Cartan has quadratic form
\(8(x^2+y^2+z^2)\), by summing the root squares. It is
nondegenerate since \(p>3\). Invariance and
\([e_\alpha,e_{-\alpha}]=h_\alpha\) then give a nonzero pairing
of opposite root lines. The centre of a proper nontoral Levi
is the fixed line of a reflection, hence nondegenerate as well.

Cartan invariants are generated by \(xy+yz+zx\) and \((xyz)^2\),
by symmetric polynomials and the common sign. Both lift by the
characteristic polynomial in the seven-dimensional Weyl module
of highest short root. Its weights are zero and the six short
roots, by the Weyl character formula, so that polynomial is
\(t(t^2-x^2)(t^2-y^2)(t^2-z^2)\). The coefficient of \(t^5\)
is twice the first generator and that of \(t\) is minus the
second. For a rank-one derived Levi use its central coordinate
and the quadratic invariant on \(\mathfrak{sl}_2\).
Regular semisimple density gives injectivity.

For a nonzero Cartan element at most one pair of opposite
roots vanishes. Its Weyl stabilizer is trivial or generated by
the corresponding reflection: the nonidentity rotations have
no fixed nonzero vector for \(p>3\). The torus and vanishing
root groups therefore give a Levi inside the centralizer with
the whole centralizer Lie algebra. This gives smoothness and
the identity component. Any further component would have a
representative normalizing the torus, by conjugacy of maximal
tori in that Levi, contrary to the Weyl stabilizer calculation.
The zero element has centralizer \(G\).

We give the descent for nilpotents over an arbitrary extension
field \(K\), which can be imperfect. Write \(\mathfrak g=\Lie G\).
The adjoint embedding into \(\End(\mathfrak g)\) has an
equivariant linear retraction by the nondegenerate Killing
form. For any \(v\in\mathfrak g\), this gives
\[
    [\End(\mathfrak g),v]\cap\mathfrak g=[\mathfrak g,v]
\]
by projecting a commutator. Intersect the ambient general linear
orbit of \(v\) with \(\mathfrak g\). Over an algebraic closure
its tangent space at \(v\) is the left side, since matrix
centralizers are smooth. The differential of the \(G\)-orbit
map already fills it. Thus the intersection is smooth there,
the \(G\)-orbit is open in it, and the orbit map is separable:
the tangent dimension bounds the local dimension above and
the differential rank bounds the orbit dimension below.

For nilpotent \(v\) the ambient orbit is defined over the
algebraically closed constant field by its Jordan type. The
open orbit therefore contains a constant point \(v_0\), by
density of constant points after field extension. The transporter
from \(v_0\) to \(v\) is smooth and nonempty, hence has a point
\(g\) over \(K^{\rm sep}\). For \(v_0\ne0\) take its optimal
instability parabolic \(P_0\) over the constants
\cite[Theorem~6]{Kempf}. Indeed \(v_0\) lies in a Borel Lie
algebra by properness of the incidence projection and density
of regular semisimple elements. Nilpotence makes its Cartan
part zero by the root eigenvalues. Thus it is unstable.
An optimal cocharacter puts it in \(\Lie R_u(P_0)\), and
uniqueness makes \(P_0\) stable under its stabilizer.
Consequently \(gP_0g^{-1}\) is Galois invariant over the
separable closure, descends to \(K\), and its unipotent radical
has \(v\) in its Lie algebra. For \(v=0\) take \(G\).
\end{proof}

\subsection{A fixed split root datum in large characteristic}\label{sec:spread}

We spell out why admissible primes are available for each
fixed split root datum. In characteristic zero take the trace
form of a faithful representation. On the real span of
cocharacters it is positive definite, hence nondegenerate
on every Levi centre. Spread the representation and form
over a localization of \(\Z\) and exclude the finitely many
primes of degeneracy, including the centres of all standard
Levis. For Chevalley restriction on each Levi, first invert
the Weyl order. The polynomial Weyl invariants commute with
reduction by averaging. Lift a finite generating set in
characteristic zero by Chevalley restriction and clear the
finitely many denominators. This gives surjectivity after
reduction, and regular semisimple density gives injectivity.

For a Cartan element the possible vanishing root sets and
Weyl stabilizers are unchanged in sufficiently large
characteristic: preserve the ranks of all systems of linear
equations drawn from the roots and the rows of \(w-1\).
Over an infinite field these ranks determine which equations
can vanish simultaneously while the others do not. In
characteristic zero the vanishing subsystem is a Levi
subsystem and the stabilizer its Weyl group, by using a
generic rational point of the same flat. The torus and
vanishing root groups therefore give a Levi with the full
centralizer Lie algebra also after reduction. This proves
smoothness and equality of identity components. Conjugacy
of maximal tori and the Weyl stabilizer exclude additional
components. Finally the trace form gives the equivariant
retraction from the ambient endomorphisms used in
Appendix~\ref{sec:g2hyp}. The orbit-intersection and
transporter argument there applies verbatim to nilpotent
matrices in this faithful representation. A nilpotent in
a Borel has zero Cartan part since the representation
weights span the character lattice. The same optimal
parabolic descent thus works over every extension field.

\end{document}